\documentclass[a4paper,reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb,amsmath,amsthm,amsfonts,mathtools,mathrsfs}
\usepackage{enumitem,needspace,xcolor,longtable,booktabs,array}
\usepackage[a4paper,margin=1.25in]{geometry}
\usepackage[colorlinks=true,linkcolor=red,citecolor=black,urlcolor=blue]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathcal H}
\newcommand{\DD}{\mathcal D}
\newcommand{\RR}{\mathcal R}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Newt}{\operatorname{Newt}}
\newcommand{\fdeg}{\operatorname{fdeg}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\eps}{\varepsilon}

\newcommand{\leL}{\leq_{\mathcal L}}
\newcommand{\leR}{\leq_{\mathcal R}}
\newcommand{\leLR}{\leq_{\mathcal{LR}}}
\newcommand{\simL}{\sim_{\mathcal L}}
\newcommand{\simR}{\sim_{\mathcal R}}
\newcommand{\simLR}{\sim_{\mathcal{LR}}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\setlist[enumerate]{label=(\roman*),leftmargin=2.2em}
\title[Lusztig's conjectures for affine Weyl groups]
{A proof of Lusztig's conjectures for extended affine Weyl groups}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 13, 2026}
\hypersetup{pdftitle={A proof of Lusztig's conjectures for extended affine Weyl groups},
pdfauthor={Qiyue Tang},pdfsubject={Lusztig's properties P1--P15 for positive integer weights}}
\begin{document}
\begin{abstract}
We prove Lusztig's conjectures P1--P15 for extended affine Weyl groups
with positive integer-valued weight functions.
\end{abstract}
\maketitle

\section{Introduction}

Kazhdan and Lusztig introduced the canonical basis of a Hecke algebra
and the associated left, right, and two-sided cells in \cite{KL}.
Their construction connects multiplication in the Hecke algebra with
representations of Coxeter groups. Lusztig extended the cell
construction to unequal parameters in \cite{LusztigLeft}, where the
parameters are specified by a weight function on the simple
reflections. The present paper proves properties P1--P15 of
\cite[\S14.2]{Lusztig} for all extended affine Weyl groups with positive
integer weights.

The affine theory developed through Lusztig's papers
\cite{LusztigCellsI,LusztigCellsII,LusztigCellsIV}.
The $a$-function bounds the degrees of the canonical structure
constants. Extracting their leading coefficients gives the asymptotic
algebra $J$, introduced in \cite{LusztigCellsII}. In the equal-parameter
affine setting, the two-sided cells are related to unipotent classes
in the corresponding complex reductive group, and their $a$-values
are the dimensions of Springer fibers \cite{LusztigCellsIV}.
That paper also establishes a finite-parabolic intersection property:
under its semisimple simply connected group hypothesis, each two-sided
cell contains an element of a finite standard parabolic subgroup.
These results relate the infinite affine cell decomposition to finite
Weyl groups and to the geometry of unipotent classes.

Lusztig's monograph \cite{Lusztig} formulates P1--P15 for unequal
parameters. They govern the $a$-function, distinguished involutions,
leading structure constants, and the original cell preorders.
P12 compares the $a$-function with its parabolic counterpart.
P15 asserts that left and right multiplication on an $a$-level commute
with independent parameters. In the equal-parameter case these
properties follow from positivity, as explained in
\cite[\S15]{Lusztig}. Canonical structure constants can have negative
coefficients for unequal parameters, and that argument does not
extend to arbitrary weights.

Let $(X,R_0,Y,R_0^\vee,F_0)$ be a based reduced root datum.
Thus $X,Y$ are free abelian groups in perfect duality, $R_0\subset X$
and $R_0^\vee\subset Y$ are the roots and corresponding coroots,
and $F_0$ is a set of simple roots, with positive system $R_0^+$.
Put
\[
 W_0=W(R_0),\qquad W_{\mathrm{aff}}=\Z R_0\rtimes W_0,
 \qquad W_{\mathrm{ext}}=X\rtimes W_0.
\]
Let $S_{\mathrm{aff}}$ be the affine simple reflections and $\Omega$
the length-zero subgroup, so that
$W_{\mathrm{ext}}=\Omega\ltimes W_{\mathrm{aff}}$.
Let $L:S_{\mathrm{aff}}\longrightarrow\Z_{>0}$ be a weight function
invariant under $\Omega$. Its extension to $W_{\mathrm{aff}}$ is
additive on length-additive products, and
$L(\omega w)=L(w)$ for $\omega\in\Omega$.

\begin{theorem}\label{thm:main}
Lusztig's properties P1--P15 hold for the Hecke algebra of
$W_{\mathrm{ext}}$ with the weight function $L$.
\end{theorem}

The theorem includes parameter walls, arbitrary rank, products of
affine root systems, and root data with a central torus. Taking
$X=\Z R_0$ gives the nonextended affine Weyl group. Rescaling the
variable gives the corresponding assertion on every positive rational
weight ray. The definitions and the extended-group conventions for
P1--P15 are recorded in Section~\ref{sec:criterion}.

\subsection{Earlier results}

Work on unequal parameters has used finite cell representations,
geometric parameters, and tempered representations of affine
Hecke algebras. In finite type $B_n$,
Bonnaf\'e and Iancu described the left cells and their representations
in the asymptotic parameter region by a generalized
Robinson--Schensted correspondence \cite{BI}. Geck and Iancu computed
the $a$-function there using leading matrix coefficients and proved
most of the P-properties \cite{GI}. Geck subsequently obtained the
full set of properties in this region and for finite $F_4$ with
arbitrary positive weights \cite{Geck}. These finite results provide
cell filtrations and balanced matrix representations for the
parabolic algebras used below.

For affine groups, Lusztig treats equal parameters, the quasisplit
geometric setting, and infinite dihedral groups in
\cite[\S\S15--17]{Lusztig}. Xie proves the P-properties on the lowest
generalized two-sided cell of an extended affine Weyl group and
describes its based ring \cite{XieLowest}. Guilhot and Parkinson prove
P1--P15 for arbitrary positive weights in $\widetilde G_2$ and
$\widetilde C_2$ \cite{GPg2,GPc2}. Their proofs combine balanced cell
representations with an asymptotic Plancherel formula. Together with
the infinite dihedral case, these results settle affine root rank at
most two. The finite $B_n$ theorem for all positive integer weights
and the nonextended affine $B/C$ argument are given in
\cite{TangBC}. We use its finite theorem in the precise form stated
in Section~\ref{sec:bc}, and give the affine attainment argument
here, including every specified constituent at a singular parameter.

The Plancherel approach also describes the asymptotic algebra in
settings where the P-properties are already known. Dawydiak studies
its denominators and its realization in the Schwartz algebra in the
equal-parameter Iwahori setting \cite{Dawydiak}. Chapelier-Laget,
Guilhot, Little, and Parkinson construct balanced cell modules, an
asymptotic Plancherel formula, and a relative Satake isomorphism in
affine type $A$ \cite{CLGP}. These works concern the structure of
$J$ as well as its relation to tempered representations.

\subsection{The proof}

We first construct a Laurent polynomial Fourier algebra from the
positive Plancherel formula. Its integral orthonormal basis is indexed
by the original group elements. A finite-support inverse identifies
its algebraic image, and an integral analytic iteration produces its
spectral coordinate projections. We then prove that finite parabolic
representations of the same spectral degree generate each level.
Relative canonical induction identifies these levels with the
original Kazhdan--Lusztig filtration and proves the full two-parameter
identity P15. Finally, integral Galois packets determine the signed
units and recover distinguished elements from the original trace.

The representation-theoretic requirement is finite parabolic
attainment: each irreducible tempered constituent must contain a
finite parabolic type whose Schur degree equals its Plancherel
family degree. In affine $B/C$ this follows from canonical finite
types and a two-endpoint splitting argument. In affine $F_4$ we
deform a prescribed constituent through its unitary central phase
to an essential elliptic endpoint. Exact finite character
calculations then separate the full central-character blocks from
the span of strictly smaller-degree types. The separation uses all
five finite facets and includes colliding blocks on parameter walls.
Products and length-zero extensions complete the proof.

The analytic inputs are the Plancherel, induction, and reduction
theorems \cite{Opdam,DO,OS,Solleveld}, the scaling and discrete-series
classification \cite{CO}, and the Dirac central-character theorem
\cite{COT}. Their required forms are stated at the points of use.
Section~\ref{sec:certificates} specifies the exact finite data,
algorithms, and identities used for $F_4$; the supplement contains
the data and reproducible verifiers.

\section{Conventions and the finite-attainment criterion}\label{sec:criterion}

\subsection{The original basis}

Let $(W,S)$ be an affine Weyl Coxeter system, let $\ell$ be its
length function, and let $L$ be a positive integer weight.
Length-zero extensions are treated in Section~\ref{sec:extension}.
Put $\A=\Z[v,v^{-1}]$, and let $\HH$ be the associated Hecke algebra
over $\A$. Its normalized standard basis $(N_w)_{w\in W}$ satisfies
\[
 N_xN_y=N_{xy}\quad\text{if }\ell(xy)=\ell(x)+\ell(y),\qquad
 (N_s-v^{L(s)})(N_s+v^{-L(s)})=0.
\]
The bar involution sends $v$ to $v^{-1}$ and
$N_w$ to $N_{w^{-1}}^{-1}$. The canonical basis is characterized by
\[
 \overline{C_w}=C_w,\qquad
 C_w=N_w+\sum_{y<w}p_{y,w}N_y,\qquad
 p_{y,w}\in v^{-1}\Z[v^{-1}].
\]
Here $<$ denotes the Bruhat order. Write
\[
 C_xC_y=\sum_z h_{x,y,z}C_z,\qquad
 a(z)=\max_{x,y}\deg_v h_{x,y,z}.
\]
Boundedness for affine groups is available from
\cite[\S13.4]{Lusztig}; the maximum is finite.
For $I\subseteq S$, put $W_I=\langle I\rangle$ and
$\HH_I=\operatorname{span}_{\A}\{N_w:w\in W_I\}$, and let $a_I$
be its $a$-function. Set
$\tau(N_w)=\delta_{w,1}$ and $N_w^*=N_{w^{-1}}$.
On a positive numerical specialization, $*$ conjugates complex
scalars and fixes $v$; it is distinct from the bar involution.
For $\tau(C_w)\ne0$ write
\[
 \tau(C_w)=n_wv^{-\Delta(w)}
       +\text{terms of smaller degree},\qquad n_w\ne0,
\]
and set $\Delta(w)=+\infty$ if the trace is zero.
Let
\[
 \DD=\{w:a(w)=\Delta(w)\},\qquad
 \gamma_{x,y,z}=[v^{a(z)}]h_{x,y,z^{-1}}.
\]
The identity $a(z)=a(z^{-1})$ follows from the standard anti-involution.
The relations $\leL,\leR,\leLR$ are the preorders generated by
nonzero coefficients of left, right, and two-sided canonical
multiplication, respectively.
Write $\simL,\simR,\simLR$ for their associated equivalence relations.

\subsection{The fifteen properties}

For reference, we record the assertions in these conventions.
The list is the one in \cite[\S14.2]{Lusztig}; for a length-zero
extension we use the zero-trace convention just specified.
\begin{enumerate}[label=\textup{P\arabic*.},leftmargin=3em]
\item $a(w)\leq\Delta(w)$.
\item $d\in\DD$ and $\gamma_{x,y,d}\ne0$ imply $x=y^{-1}$.
\item For every $y$ there is a unique $d\in\DD$ with
      $\gamma_{y^{-1},y,d}\ne0$.
\item $x\leLR y$ implies $a(x)\geq a(y)$.
\item If $\gamma_{y^{-1},y,d}\ne0$ and $d\in\DD$, then
      $\gamma_{y^{-1},y,d}=n_d\in\{1,-1\}$.
\item Every $d\in\DD$ is an involution.
\item $\gamma_{x,y,z}=\gamma_{y,z,x}$.
\item $\gamma_{x,y,z}\ne0$ implies
      $x\simL y^{-1}$, $y\simL z^{-1}$, and $z\simL x^{-1}$.
\item $x\leL y$ and $a(x)=a(y)$ imply $x\simL y$.
\item $x\leR y$ and $a(x)=a(y)$ imply $x\simR y$.
\item $x\leLR y$ and $a(x)=a(y)$ imply $x\simLR y$.
\item For $I\subseteq S$ and $w\in W_I$, $a_I(w)=a_W(w)$.
\item Each left cell $\Gamma$ contains one element $d\in\DD$,
      and $\gamma_{x^{-1},x,d}\ne0$ for every $x\in\Gamma$.
\item $w\simLR w^{-1}$.
\item If $a(w)=a(y)$, then, for independent $u,v$,
 \begin{equation}\label{eq:P15}
 \sum_z h_{w,x',z}(u)h_{x,z,y}(v)
  =\sum_z h_{x,w,z}(v)h_{z,x',y}(u).
 \end{equation}
\end{enumerate}
All sums in \eqref{eq:P15} are finite. Once P4 is known, its contributing
intermediate indices have the same $a$-value as $w$ and $y$.

\subsection{Spectral degrees and finite types}

For $v>1$, write $\HH_v$ for the numerical specialization of $\HH$.
The trace and $*$ make it a Hilbert algebra.
Choose a compact parabolic-induction family
$\pi_{\alpha,v,z}$, with $z$ on a compact torus $T_{\alpha,u}$,
and include the finite association factors in its Plancherel measure.
Write
\begin{equation}\label{eq:measuredegree}
 d\mu_{\alpha,v}(z)
   =v^{-2A_\alpha}m_{\alpha,v}(z)\,dz,\qquad
 m_{\alpha,v}\longrightarrow m_{\alpha,0}\ne0.
\end{equation}
The degree $A_\alpha$ is constant on this family. The normalization
of \eqref{eq:measuredegree} is always relative to the trace $\tau$.

If $W_I$ is finite and $\sigma$ is a simple finite Hecke type,
let $s_{I,\sigma}(v)$ be its Schur element for $\tau|_{\HH_I}$, and set
\begin{equation}\label{eq:schurdegree}
 A_I(\sigma)=\tfrac12\deg_v^{\max}s_{I,\sigma}(v).
\end{equation}
This is the highest half-degree. For rank one the trivial type has
$A=L(s)$ and the sign type has $A=0$. These conventions agree with
the positive canonical basis used throughout.

\begin{definition}\label{def:attainment}
Finite parabolic attainment means the following assertion.
For every compact tempered family $\alpha$, every unitary $z$,
and every irreducible constituent $\rho$ of $\pi_{\alpha,v,z}$,
there are a finite standard parabolic $W_I$ and a simple type
$\sigma$ such that
\[
 \Hom_{\HH_I}(\sigma,\rho)\ne0,\qquad A_I(\sigma)=A_\alpha.
\]
The assertion is along the fixed positive parameter ray.
\end{definition}

\begin{theorem}[Finite-attainment criterion]\label{thm:transfer}
Let $W$ be an irreducible affine Weyl group with a positive integer weight.
Assume P1--P15 for its finite standard parabolic subgroups and
finite parabolic attainment. Then P1--P15 hold for $W$.
\end{theorem}

Sections~\ref{sec:fourier}--\ref{sec:signed} prove the criterion by
constructing the original filtration and its independent-parameter
commutation from the spectral algebra.


\section{The integral asymptotic Fourier algebra}\label{sec:fourier}

In this section $W$ is an irreducible affine Weyl group. We fix the
positive integral weight throughout; all limits are along this one ray.
We construct a $\Z$-algebra on a basis indexed by $W$ from the
positive Plancherel formula.

\subsection{Bernstein notation}

Use the root-lattice datum $(X,R_0,Y,R_0^\vee,F_0)$, with
$X=\Z R_0$, $Y=\Hom(X,\Z)$, and $W=X\rtimes W_0$.
Write $\langle x,y\rangle$ for its perfect pairing and $t_x$ for
translation by $x$. The dominant cone is
\[
 X^+=\{x\in X:\langle x,\alpha^\vee\rangle\geq0
                         \text{ for all }\alpha\in F_0\}.
\]
For $x=x_+-x_-$ with $x_\pm\in X^+$, set
$\theta_x=N_{t_{x_+}}N_{t_{x_-}}^{-1}$.
The Bernstein presentation gives independence of this choice,
$\theta_x\theta_y=\theta_{x+y}$, and the center
$\A[X]^{W_0}$ \cite[Theorem 2.3 and Corollary 2.4]{OS}.
Put $T=\Hom(X,\C^\times)$ and $T_u=\Hom(X,S^1)$;
$\C[T]=\C[X]$ is its Laurent coordinate algebra.
For $R\in Y\otimes\Q$, the character $v^{2R}$ is defined by
$x(v^{2R})=v^{2\langle x,R\rangle}$.
For $P\subseteq F_0$, put $R_P=R_0\cap\Z P$ and let $R_P^\vee$
be its coroot system. Write $W_P=W(R_P)$ and let $W^P$ be the
minimal representatives of $W_0/W_P$. The semisimple Levi lattice is
$X_P=X/(X\cap(\R R_P^\vee)^\perp)$, and $T^P\subseteq T$ is the
connected unramified torus trivial on $P$.
The notation $\Tr$ means ordinary matrix trace, a dagger means
conjugate transpose, and
$\|M\|_{\mathrm{HS}}^2=\Tr(MM^\dagger)$.
For a Laurent polynomial, $\CT$ denotes its constant term and
$\Newt$ the convex hull of its exponent support. We write
$r_+=\max(r,0)$ for $r\in\R$.

\subsection{Compact families and their leading coefficients}

Choose one compact torus of induction data from each association class.
We index the resulting finite list by $\alpha$. Its data consist of a
semisimple Levi discrete series $\delta_\alpha$, a complex unramified
torus $T_\alpha$, and a finite association group $G_\alpha$.
Let $T_{\alpha,u}$ be its compact form, with Haar measure of mass one.
The compact induced space has a Hermitian form independent of the
unitary induction variable. Normalized intertwiners implement the
association action. These statements and the exact Plancherel
isomorphism are the compact-induction and Fourier theorems of
\cite[Propositions 4.19--4.20, Theorem 4.43 and Corollary 4.45]{Opdam};
unitary stabilizers are described in \cite{DO}.

\begin{lemma}[Algebraic compact models on a fixed ray]
\label{lem:algebraic-compact-models}
Fix the positive integral weight and let $v>1$ vary on this ray.
On a common tail $v>V$, all semisimple Levi discrete series admit
simultaneous matrix models over one finite extension $E/\Q(v)$.
The field may be realized as algebraic function germs at positive
infinity and chosen stable under complex conjugation. The models
have positive invariant Hermitian forms over $E$ and algebraic
orthonormalizing changes of basis. Their compact induced forms and
these changes of basis are independent of the unramified variable
$z$. For every fixed $w$, the induced matrices of $N_w$ belong to
$\Mat(E[T_\alpha])$ for the corresponding inducing torus.

The finite association groupoid is constant on this tail. Its
inducing-module isometries can be chosen over a finite enlargement
of $E$, independently of $z$. With these choices, the Bernstein
normalized induced intertwiners are rational in $z$, algebraic in
$v$, and have only the standard Bernstein torus denominators.
After substitution of the inducing weights, their factors are,
up to invertible monomials,
$1-\epsilon v^b z^\beta$, where $\epsilon$ is a root of unity and
$b\in\Q$. One finite ramification gives convergent Puiseux
expansions for all scalar algebraic coefficients used in these
constructions.
\end{lemma}

\begin{proof}
The finite collection of generic residual points specializes onto
all residual points, also at exceptional parameters. Its unitary
parts are torsion, and its real logarithmic parts are rational
linear functions of the logarithmic parameters
\cite[Theorem 2.47, Proposition 2.52, Corollary 2.54,
Propositions 2.56 and 2.63]{OS}. After restriction to the chosen ray,
all these candidates are therefore torsion monomials in rational
powers of $v$. Include every such candidate for every semisimple
Levi, identifying repeated central orbits on this ray.

Restrict the Hecke algebra to the ray before taking its generic
central quotients. The Bernstein presentation makes each such
quotient $B$ finite-dimensional over a finite extension of $\Q(v)$
\cite[Theorem 2.3 and Corollary 2.4]{OS}. Let $J$ be its Jacobson
radical. Over a further finite extension its semisimple quotient is split:
\[
 B/J\simeq\prod_j\operatorname{Mat}_{d_j}(E),\qquad J^m=0.
\]
Spread $B$, a basis of $J$, the quotient map and its matrix units
over a coefficient curve with function field $E$. Inverting
finitely many nonzero scalar functions makes the modules free and
gives an exact sequence with nilpotent kernel and quotient
$\prod_j\operatorname{Mat}_{d_j}(R)$ over the resulting ring $R$.
Indeed, this requires only clearing the finitely many denominators
and nonzero determinants in the multiplication table and these
linear maps. In every remaining complex fiber the kernel is
nilpotent and the quotient is semisimple, so that kernel is exactly
the Jacobson radical. The displayed matrix models consequently
remain simple and exhaust all simple modules in every such fiber.
This step applies to the generic algebra of the fixed ray, even
when that ray is contained in a parameter wall.

Every generalized Bernstein weight in these models belongs to the
specified residual central orbit. After a further localization,
the distinct weights and their multiplicities are constant: use
the generalized spectral projectors of a linear combination of
Bernstein generators separating the finitely many joint weights.
Each weight has the form $\lambda_v(x)=\zeta(x)v^{b(x)}$ for
$x\in X_P$, where $\zeta$ is torsion and $b:X_P\to\Q$ is additive.
Casselman's strict inequalities are therefore independent
of $v>1$. Retaining exactly the models satisfying them gives all
Levi discrete series at every point of a common tail
\cite[Theorem 2.25]{OS}.

Realize the coefficient field in complex algebraic germs along the
positive ray. Adjoin $i$ and the conjugates of its finitely many
generators. Then conjugation is an involution fixing $v$, its fixed
field $F$ consists of real-valued algebraic germs, and $E=F(i)$.
For each model the equations
\[
 \delta(h)^\dagger H=H\delta(h^*),\qquad H^\dagger=H,
\]
for a finite generating set form a finite linear system over $F$.
At every retained real specialization the module is irreducible
and unitarizable \cite[Corollary 2.23]{Opdam}; hence its invariant
Hermitian forms have real dimension one by Schur's lemma. After
excluding the finitely many rank-changing specializations, the
generic system likewise has dimension one. Choose a nonzero
algebraic solution $H$. Its specializations are nonzero real
multiples of positive forms, hence definite; continuity fixes the
sign on a smaller tail. Choose the positive sign. Cholesky
factorization then uses only positive square roots of algebraic
pivots. Adjoining these finitely many real algebraic germs gives
an algebraic orthonormalizing matrix.

For the family induced from $(P,\delta)$, let $V_\delta$ be the
space of $\delta$. In the compact realization
$\operatorname{span}\{N_w:w\in W^P\}\otimes V_\delta$, the induced form is the product
of this form with $\tau(x^*y)$, independently of the unitary
induction variable \cite[Proposition 4.19]{Opdam}. The Bernstein
twist multiplies $\theta_x$ by the Laurent character $z(x)$.
Finite coset induction therefore gives Laurent polynomial
matrices, and the change of basis just constructed is independent
of $z$.

There are finitely many association arrows, including the finite
torsion twists $K_P=T_P\cap T^P$, where $T_P$ is the
subtorus with tangent space $\C R_P^\vee$. For every possible pair of models the
inducing-module intertwining equations are algebraic linear
equations independent of $z$; their ranks are constant after
another finite localization. Their nonzero solutions are
isomorphisms by irreducibility. In orthonormalized models such a
solution $D$ satisfies $D^\dagger D=cI$ with $c$ a positive real
algebraic function. Replacing $D$ by $c^{-1/2}D$ gives the required
isometry, still independent of $z$. This also makes the finite
association groupoid constant on the tail; see
\cite[(3.3)--(3.8)]{DO} for its action on inducing data.

For a Weyl association arrow $n$, let $\iota^0_n$ be its
normalized Bernstein intertwining element
\cite[(4.5)--(4.6)]{Opdam}. Use the constructed isometries in
\cite[Definition 4.32]{Opdam}:
$h\otimes u\mapsto h\iota^0_{n^{-1}}\otimes D(u)$.
Theorem 4.33(i) there, and its formula (4.74), give rationality
and the root-binomial denominators evaluated at the inducing
weights. Substitution gives precisely the stated factors; formal
half-root factors are paired into genuine character binomials
as in \cite[Remark 3.1]{Opdam}. Generalized weight spaces can increase the
powers of these factors but introduce no new factors, as follows
by taking the determinant of the corresponding commuting
Bernstein operator. Theorem 4.33(ii) and Corollary 4.34 give
unitarity and regularity near the compact torus. The inducing isometries contribute only scalar denominators in $v$.

All field enlargements and localizations are finite. Nonzero
algebraic functions have only finitely many finite zeros and poles,
and algebraic functions have only finitely many branch points.
Thus one tail avoids every excluded specialization.
Newton--Puiseux theory at the chosen place over infinity gives
convergent expansions after one common finite ramification.
Finitely many algebra generators and association arrows determine
all the matrices, so the same field and ramification suffice for
every fixed $w$.
\end{proof}

For a fixed $w$, the matrix $\pi_{\alpha,v,z}(N_w)$ has Laurent
polynomial entries in $z$, with support independent of $v$. Balancing
the Hermitian form conjugates by a matrix independent of $z$, so it
preserves this assertion. The root product for the Plancherel measure
gives
\begin{equation}\label{eq:fourier-measure}
 d\mu_{\alpha,v}(z)=v^{-2A_\alpha}m_{\alpha,v}(z)\,dz,\qquad
 m_{\alpha,v}\longrightarrow m_{\alpha,0}
\end{equation}
uniformly on $T_{\alpha,u}$, where $m_{\alpha,0}$ is a nonzero
nonnegative Laurent polynomial. The association constants are included
in $m_{\alpha,v}$.

After substitution of a residual character, every nonconstant
factor of the prime root product is a binomial
$1-\epsilon v^b z^\beta$. For $b\ne0$, division by its leading
power of $v$ gives a Laurent unit uniformly on the compact torus.
For $b=0$, one has $|\epsilon|=1$. Negative multiplicities of these
stationary divisors cancel, since the exact density is regular on
the unitary torus. Their compact points are Zariski dense, so this
cancellation is an algebraic identity. The remaining stationary
product is Laurent polynomial. The residual scalar in the density
is constant along the fixed ray by \cite[Theorem 5.6]{Opdam}.
This proves the stated uniformity. Section~\ref{sec:signed}
factors the limiting relative density more precisely.

We record the degree calculation, including the nonreduced case.
Put $q(s)=v^{2L(s)}$. Label the affine coroots by
$q_{wa}=q_a$ and $q_{a+1}=q(s_a)$ for a simple affine coroot $a$.
For $\beta^\vee\in2Y$, set
$q_{\beta^\vee/2}=q_{1+\beta^\vee}/q_{\beta^\vee}$, and put
\[
 R_{\mathrm{nr}}=R_0\cup\{2\beta:\beta^\vee\in2Y\},\qquad
 R_1=\{\alpha\in R_{\mathrm{nr}}:2\alpha\notin R_{\mathrm{nr}}\}.
\]
These are the root labels of \cite[\S2.3]{Opdam}.
For $\alpha\in R_1$ set $q_{2\alpha^\vee}=1$ if
$\alpha/2\notin R_0$. On a residual coset $\mathcal L$ the prime
product is
\begin{equation}\label{eq:general-prime-product}
 \mathscr M_{\mathcal L}(t)=q(w_0)
 \frac{\prod_{\alpha\in R_1}'(\alpha(t)-1)}
 {\prod_{\alpha\in R_1}'
      (q_{\alpha^\vee}^{1/2}\alpha(t)^{1/2}+1)
  \prod_{\alpha\in R_1}'
      (q_{\alpha^\vee}^{1/2}q_{2\alpha^\vee}
                                  \alpha(t)^{1/2}-1)}.
\end{equation}
Here $w_0$ is the longest element of $W_0$, both root signs occur,
and a prime deletes factors identically zero on $\mathcal L$;
see \cite[(3.47)]{Opdam}. If a half root is not a character,
its two formal factors combine into a genuine character binomial
\cite[Remark 3.1]{Opdam}.

Write
$q_{\alpha^\vee}^{1/2}=v^{u_\alpha}$,
$q_{2\alpha^\vee}=v^{b_\alpha}$,
$t=szv^{2R}$ with $sz$ unitary, and
$r_\alpha=\langle\alpha,R\rangle$.
Set $d_0=\deg_v q(w_0)$. The generic degree of a nonzero binomial
with exponent $c$ is $c_+$. Therefore
\begin{equation}\label{eq:general-spectral-degree}
 -2A_R=d_0+\sum_{\alpha\in R_1}
 \bigl((2r_\alpha)_+-(u_\alpha+r_\alpha)_+
                 -(u_\alpha+b_\alpha+r_\alpha)_+\bigr).
\end{equation}
Every deleted factor has exponent zero, so its contribution to this
sum is zero. Formula \cite[(4.96)]{Opdam} relates the actual induced
measure to \eqref{eq:general-prime-product}, and its residual scalar
has degree zero by the cited base-change theorem. Hence
\eqref{eq:general-spectral-degree} is the degree of
\eqref{eq:fourier-measure}. It is rational and depends only on the
real exponent orbit. On a parameter wall the same calculation uses
the residual families occurring on that wall.

\begin{lemma}\label{lem:leading-matrices}
For every $\alpha,w$ the limit
\[
 c_{\alpha,w}(z)=
    \lim_{v\to\infty}v^{-A_\alpha}\pi_{\alpha,v,z}(N_w)
\]
exists uniformly on $T_{\alpha,u}$ and is a Laurent polynomial
matrix. Replacing $N_w$ by $C_w$ gives the same limit.
Moreover,
\begin{equation}\label{eq:leading-orthogonality}
 \sum_\alpha\int_{T_{\alpha,u}}
       \Tr(c_{\alpha,x}c_{\alpha,y}^*)m_{\alpha,0}\,dz
       =\delta_{x,y}.
\end{equation}
\end{lemma}

\begin{proof}
Exact Plancherel and the orthonormal standard basis give
\[
 1=\tau(N_wN_w^*)=
   \sum_\alpha\int
       \norm{\pi_{\alpha,v,z}(N_w)}_{\mathrm{HS}}^2
       v^{-2A_\alpha}m_{\alpha,v}(z)\,dz.
\]
If a matrix entry had Puiseux degree larger than $A_\alpha$, its
nonzero leading Laurent coefficient would be bounded away from zero
on some compact open subset where $m_{\alpha,0}>0$. The displayed
positive integral would then be unbounded. Thus every entry has
degree at most $A_\alpha$. There are only finitely many Laurent
coefficients for this fixed $w$, so their limits give uniform
convergence.

For each $y<w$, the product of $p_{y,w}$ with
$v^{-A_\alpha}\pi_\alpha(N_y)$ tends uniformly to zero. The
finite triangular expansion of $C_w$ therefore gives the same
limit. Finally apply exact Plancherel to $N_xN_y^*$ and pass to the
limit. Uniform convergence of the matrices and densities justifies
this passage and proves \eqref{eq:leading-orthogonality}.
\end{proof}

Use the Bernstein normalized intertwiners
$U_{\alpha,g,v}(z)$ of Lemma~\ref{lem:algebraic-compact-models}.
They have uniform
Laurent invertible limits $U_{\alpha,g,0}(z)$. Indeed their possible
torus denominators are Bernstein binomials. On a stationary unitary
divisor, unitarity makes each apparent pole removable. Its unitary
points are Zariski dense in the divisor; hence the numerator is
divisible by that binomial. Algebraicity in $v$ makes the divisibility
an identity before the limit is taken. After these factors are
cancelled, the normalized nonstationary denominators have invertible
monomial limits. Unitarity excludes a positive Puiseux degree. The
same reasoning applies to the inverse intertwiner, proving
invertibility of the Laurent limit. Scalar projective factors cancel
in conjugation, so the limiting conjugation maps define an ordinary
finite group action.

Let $d_\alpha$ be the dimension of the compact induced space. Set
\begin{equation}\label{eq:fourier-laurent-algebra}
 \Bcal_\alpha=
 \bigl(\Mat_{d_\alpha}(\C[T_\alpha])\bigr)^{G_\alpha},
 \qquad
 \Bcal=\bigoplus_\alpha\Bcal_\alpha,
\end{equation}
where the action combines its affine monomial action on the torus
with conjugation by $U_{\alpha,g,0}$. The involution is matrix
adjunction on the compact torus. In particular it preserves Laurent
matrices. Let
\[
 \mathscr H_0=
 \bigoplus_\alpha
 L^2\bigl(T_{\alpha,u},m_{\alpha,0}\,dz;
                 \Mat_{d_\alpha}(\C)\bigr)^{G_\alpha}.
\]
Lemma~\ref{lem:leading-matrices} defines an isometry
$\mathcal F_0:\ell^2(W)\longrightarrow\mathscr H_0$ by
$\mathcal F_0(N_w)=(c_{\alpha,w})_\alpha$.

\subsection{Finite Bernstein expansions}

We prove that $\mathcal F_0$ maps finitely supported vectors onto
$\Bcal$, by first proving Hilbert surjectivity and then finite
support of the algebraic inverse.

A finite collection of lattice charts covers $W$:
\begin{equation}\label{eq:lattice-charts}
 w=w(s,m),\qquad m\in\N^{r_s}.
\end{equation}
Here $s$ records two finite Weyl group factors, a rational simplicial
cone in $X^+$, and a bounded lattice offset. To obtain these charts,
subdivide each face of $X^+$ into rational simplicial cones and use
integral generators of their rays. Their span has finite index in
the lattice of the face, leaving finitely many fundamental
parallelepiped offsets. Relative interiors are handled with
coefficients in $(0,1]$ in the offset, followed by nonnegative
integer multiples. Faces of smaller dimension are included.

In each chart, for every family, the exact normalized matrix has a
finite expansion
\begin{equation}\label{eq:bernstein-expansion}
 v^{-A_\alpha}\pi_{\alpha,v,z}(N_{w(s,m)})
   =\sum_j R_j(v,z)P_j(m)\epsilon_j(m)
                       v^{\kappa_j(m)}z^{\nu_j(m)}.
\end{equation}
In this formula $P_j$ is polynomial, $\epsilon_j$ is a unitary
character of the lattice, $\nu_j$ is an integral linear frequency
map, and $\kappa_j$ is a rational linear form nonpositive on
$\R_{\geq0}^{r_s}$. The matrices $R_j$ are rational in $z$ and
algebraic in $v$; fixed offsets and fixed powers of $v$ have been
absorbed into them. Each coefficient in their Puiseux expansions
can have poles only on divisors
\begin{equation}\label{eq:unitary-divisors}
 1-\omega z^\beta=0,\qquad |\omega|=1,\quad
       \beta\ \text{a primitive torus character}.
\end{equation}

We give the details underlying these assertions. The facetwise
Bernstein expansion \cite[(2.25)]{Opdam} writes
$N_{u t_x u'}$ as a finite sum of fixed left and right finite
factors around $\theta_x$, with coefficients unchanged as $x$
varies in one dominant face. On a simultaneous generalized
Bernstein weight space the commuting unipotent parts have commuting
nilpotent logarithms. Therefore their powers are a polynomial of
bounded degree in the lattice coordinates, multiplied by the
weight character; compare \cite[(2.28)--(2.29)]{Opdam}.
All weights are torsion monomials times a real power of $v$ and
an unramified character.

For each lattice generator, use the Hermite
interpolation projectors for its distinct eigenvalues; multiply
these commuting projectors to obtain the joint generalized-weight
projectors. Their denominators are powers of differences of
monomial eigenvalues. Expanding at $v=\infty$, a denominator with
unequal real exponents has a monomial leading term. Equal
exponents give precisely the binomials
\eqref{eq:unitary-divisors}, after primitive factorization.
Taking logarithms of the unipotent parts is a finite polynomial
operation and introduces no additional torus poles.

Temperedness gives $\kappa_j\leq0$ by the Bernstein-weight
Casselman criterion. The strict version for the inducing discrete
series gives the stronger statement
\begin{equation}\label{eq:no-flat-frequency}
 m\in\R_{\geq0}^{r_s},\quad
 \kappa_j(m)=0,\quad\nu_j(m)=0
       \quad\Longrightarrow\quad m=0.
\end{equation}
To check it, write an induced weight as $u(rz)$, where $u$ is
a minimal representative for the relevant finite parabolic coset
and $r$ is a weight of the inducing discrete series. If $x$ is
dominant, then $u^{-1}x$ is Levi-dominant, because $u$ takes
positive Levi roots to positive ambient roots. Vanishing of
the unramified frequency says that $u^{-1}x$ lies in the real
Levi root span. Unless $x=0$, it gives a nonzero semisimple
Levi translation, on which the strict discrete-series inequality
is $|r(u^{-1}x)|<1$. This is the required strict negativity of
$\kappa_j$. The relevant statements are
\cite[Lemmas 2.20, 2.22 and Proposition 4.20]{Opdam}.
The real-cone assertion follows from the lattice assertion:
the intersection of the dominant cone with the kernel of the
integral frequency map is a rational polyhedral cone. Each
nonzero extreme ray has a lattice multiple, and strict negativity
on its rays implies strict negativity on every nonzero point.

\begin{lemma}[Uniform cone margin]\label{lem:cone-margin}
There is $c>0$, common to all the finitely many terms and charts,
such that
\[
 -\kappa_j(m)+\norm{\nu_j(m)}\geq c|m|_1
       \qquad(m\in\R_{\geq0}^{r_s}).
\]
Consequently bounded frequency forces
$\kappa_j(m)\leq C-c|m|_1$, and on a face where
$\kappa_j=0$ one has $\norm{\nu_j(m)}\geq c|m|_1$.
\end{lemma}

\begin{proof}
On the compact simplex $m\geq0$, $|m|_1=1$, the continuous
function $-\kappa_j(m)+\norm{\nu_j(m)}$ is strictly positive
by \eqref{eq:no-flat-frequency}. Take its minimum, then take
the minimum over the finite set of terms. Homogeneity gives
the assertion.
\end{proof}

\subsection{Surjectivity in Hilbert space}

For the exact measure in \eqref{eq:fourier-measure}, write
\[
 \mathscr H_v=
 \bigoplus_\alpha
 L^2(T_{\alpha,u},m_{\alpha,v}\,dz;
                   \Mat_{d_\alpha}(\C))^{G_\alpha,v}.
\]
The normalized exact Fourier map $\mathcal F_v$, sending $N_w$ to
$v^{-A_\alpha}\pi_{\alpha,v,z}(N_w)$, is unitary from
$\ell^2(W)$ to $\mathscr H_v$.

\begin{lemma}\label{lem:hilbert-onto}
The isometry $\mathcal F_0:\ell^2(W)\longrightarrow\mathscr H_0$
is surjective.
\end{lemma}

\begin{proof}
Start with a Laurent matrix $B$ on one family and average it
under the exact finite conjugation action, obtaining $B_v$.
The uniform limits of the intertwiners and their inverses give
$B_v\to B_0$ uniformly, where $B_0$ is the limiting average.
If $B$ was invariant for the limiting action, $B_0=B$.

Clear the denominators of $B_v$, $m_{\alpha,v}$, and all
$R_j(v,z)^*$ occurring in \eqref{eq:bernstein-expansion}.
Take the product of the finitely many conjugates of this
clearing scalar under $G_\alpha$, so it is invariant.
Normalize its highest $v$-power to obtain an invariant Laurent
polynomial $f_v$ with
\[
 f_v\longrightarrow f_0\ne0
\]
uniformly. A product of nonzero leading Laurent coefficients
is nonzero, so this normalization introduces no cancellation.
By construction $f_v$ clears the exact denominators in the
pairings below.

Put $f_vB_v$ on this family and zero on the others. Its inverse
$x_v=\mathcal F_v^{-1}(f_vB_v)$ has, in a lattice chart, coordinates
that are sums of terms
\begin{equation}\label{eq:exact-inverse-coordinate}
 \overline{P_j(m)\epsilon_j(m)}\,v^{\kappa_j(m)}
 \CT_z\!\left(
 f_v\,\Tr(B_vR_j(v,z)^*)\,m_{\alpha,v}
                              z^{-\nu_j(m)}\right).
\end{equation}
Before the final character $z^{-\nu_j(m)}$, the integrand is
Laurent polynomial with support in a fixed finite set.
Its coefficients lie in a fixed finite set of algebraic
functions of $v$. Lemma~\ref{lem:cone-margin} consequently
gives constants $C,D,N,c>0$ such that
\begin{equation}\label{eq:inverse-tail}
 |(x_v)_{w(s,m)}|
       \leq C(1+|m|_1)^N v^{D-c|m|_1}
\end{equation}
for all sufficiently large $v$.

When $c|m|_1>D$, the right side tends to zero and is dominated
by its value at one fixed $v_*>1$. Its squares are summable:
the number of tuples with a specified value of $|m|_1$ grows
polynomially. There are finitely many charts. On the remaining
finite set of tuples boundedness follows from the norm of
$f_vB_v$. Every fixed coordinate converges, since the exact
pairing converges to
$\langle f_0B_0,\mathcal F_0(N_w)\rangle_{\mathscr H_0}$.
It follows that $x_v\to x$ strongly and that $x$ has finite
support. Taking norms gives
\[
 x=\mathcal F_0^*(f_0B_0),\qquad
 \norm{x}=\norm{f_0B_0}.
\]
For an isometry this equality says that $f_0B_0$ lies in its
closed range. The same proof, with any invariant Laurent
scalar $g$ inserted, gives $gf_0B_0$ in the range.

For $\varepsilon>0$ approximate the continuous invariant
function
\[
 \frac{\overline{f_0}}{|f_0|^2+\varepsilon}
\]
uniformly on the compact torus by invariant Laurent
polynomials. Multiplying by $f_0B_0$ shows that
$|f_0|^2B_0/(|f_0|^2+\varepsilon)$ lies in the closed range.
The zero set of a nonzero Laurent polynomial has Haar measure
zero. Dominated convergence therefore gives $B_0$ in that
range as $\varepsilon\downarrow0$.
Finally Laurent matrices are dense in the ambient matrix
$L^2$-space. Averaging under the limiting finite unitary
action is a bounded projection preserving Laurent matrices,
so their invariant averages are dense in $\mathscr H_0$.
Thus the range is all of $\mathscr H_0$.
\end{proof}

\subsection{The inverse preserves finite support}

\begin{lemma}\label{lem:finite-fourier}
The leading Fourier map induces an isomorphism of vector spaces
\[
 \mathcal F_0:\C^{(W)}\xrightarrow{\ \sim\ }\Bcal.
\]
\end{lemma}

\begin{proof}
Its image is contained in $\Bcal$ by
Lemma~\ref{lem:leading-matrices}. We prove that the inverse
of every Laurent packet has finite support.

In \eqref{eq:bernstein-expansion} the top Puiseux exponent
of each $R_j$ is fixed. Whenever $\kappa_j(e_i)<0$,
there is a cutoff, independent of all other nonnegative
coordinates, beyond which this term cannot contribute to
the exponent-zero coefficient. Partition each lattice chart
into finitely many strata by fixing every such small
coordinate or allowing it to run above a common cutoff.
After translation, the free coordinates run over $\N^r$.
On a stratum every surviving term has $\kappa_j=0$ on
all free directions. Taking the exponent-zero coefficient
therefore gives
\begin{equation}\label{eq:leading-lattice-expansion}
 c_m(z)=\sum_j Q_j(m,z)\chi_j(m,z),\qquad
 \chi_j(m,z)=\epsilon_j(m)z^{\nu_j(m)}.
\end{equation}
Here $Q_j$ is polynomial in the free coordinates with
rational torus coefficients. Its poles are among
\eqref{eq:unitary-divisors}. Terms of positive Puiseux degree,
if present separately, cancel by the bounded limit already
proved; extracting the degree-zero coefficient is thus
legitimate. Combine identical lattice characters.
The remaining characters are distinct for almost every
unitary $z$. Fixed coordinate offsets affect only the fixed
prefactors. For each remaining frequency,
Lemma~\ref{lem:cone-margin} gives
\begin{equation}\label{eq:leading-frequency-proper}
 \norm{\nu_j(m)}\geq c_j|m|_1
\end{equation}
on the free cone.

We first show that each $Q_j$ has polynomial degree zero in
$m$. Suppose the largest degree is $d$, and let $Q_{j,d}$
be its homogeneous part of degree $d$. For a generic fixed
unitary point $z$, consider
\[
 A_M(z)=M^{-r-2d}
       \sum_{0\leq m_i<M}\norm{c_m(z)}_{\mathrm{HS}}^2.
\]
The diagonal terms converge by Riemann sums to
\begin{equation}\label{eq:cesaro-limit}
 \sum_j\int_{[0,1]^r}\norm{Q_{j,d}(x,z)}_{\mathrm{HS}}^2\,dx.
\end{equation}
Every cross term tends to zero. Indeed some coordinate of
the quotient of two distinct characters has phase
$\omega\ne1$. For an integer $h\geq0$, summation by parts
gives
\[
 \sum_{\ell=0}^{M-1}\ell^h\omega^\ell=O_\omega(M^h).
\]
In that coordinate one gains a factor $M^{-1}$ compared
with an ordinary power sum. Expansion into monomials then
shows that the normalized cross term is $O_z(M^{-1})$.

The total leading norm of each $N_{w(s,m)}$ is one.
Its contribution on this family is at most one, whence
\[
 \int A_M(z)m_{\alpha,0}(z)\,dz\leq M^{-2d}.
\]
Apply Fatou's lemma to the nonnegative full expression
$A_M$, after its pointwise limit has been taken. If $d>0$,
\eqref{eq:cesaro-limit} must vanish almost everywhere where
$m_{\alpha,0}>0$. A nonzero nonnegative Laurent density is
positive almost everywhere. Thus every $Q_{j,d}$ vanishes
identically, a contradiction. We have proved $d=0$.
The same argument at $d=0$ gives
\begin{equation}\label{eq:amplitude-L2}
 \sum_j\int\norm{Q_j(z)}_{\mathrm{HS}}^2
                 m_{\alpha,0}(z)\,dz\leq1.
\end{equation}
A zero-dimensional stratum is finite.

Let $q$ be an entry of $Q_j$ with a pole of order $k>0$
on $D=\{1-\omega z^\beta=0\}$. Choose a generic unitary
point of $D$, away from all other divisors and from the
zeros of the leading residue. Such points exist because
the unitary points are Zariski dense in $D$. If
$m_{\alpha,0}$ has vanishing order $s$ on $D$, a real
transverse coordinate $u$ on the compact torus gives a
positive lower bound for $|q|^2m_{\alpha,0}$ by a constant
times $|u|^{s-2k}$. Integrability in
\eqref{eq:amplitude-L2} implies $s-2k>-1$ and hence
$s\geq2k$, because the orders are integers. The involution
on Laurent functions takes the defining binomial of $D$
to an associate of itself. Thus $m_{\alpha,0}q^*$ has
no pole on $D$. All possible poles have this form, so
unique factorization in the Laurent polynomial ring gives
\begin{equation}\label{eq:amplitude-cancellation}
 m_{\alpha,0}Q_j^*\in\Mat_{d_\alpha}(\C[T_\alpha]).
\end{equation}

For a fixed Laurent packet $B$, its pairing with
\eqref{eq:leading-lattice-expansion} is consequently a sum
of constant terms
\[
 \overline{\epsilon_j(m)}
 \CT_z\!\left(
   \Tr(Bm_{\alpha,0}Q_j^*)z^{-\nu_j(m)}\right).
\]
The Laurent coefficient before the final character has
fixed finite support. A nonzero pairing permits only
finitely many frequencies, and
\eqref{eq:leading-frequency-proper} then permits only
finitely many $m$. There are finitely many strata, charts,
and families. Therefore $\mathcal F_0^*B$ has finite support.
Lemma~\ref{lem:hilbert-onto} gives $\mathcal F_0\mathcal F_0^*B=B$,
as required.
\end{proof}

\subsection{An integral analytic projection lemma}

We identify the spectral summands by coordinate subsets of
the original standard basis using norm-convergent integral
projections.

Let $\mathscr E$ be the ring of bounded operators on $\ell^2(W)$
whose matrices in the basis $(N_w)$ have integer entries and
finite support in every row and every column. It is closed
under sums, products, and adjoints. For products, the support
of a row or column lies in a finite union of finite supports.

\begin{lemma}\label{lem:integral-analytic-projection}
Suppose $Y(t)$ is analytic in operator norm near $t=0$, its
Taylor coefficients belong to $\mathscr E$, and $Y(0)$ is
an orthogonal projection. Suppose that for small positive
real $t$, $Y(t)$ is self-adjoint and its spectrum lies
near $0$ and $1$. The spectral projection onto the cluster
near $1$ extends analytically to $t=0$, and every Taylor
coefficient of this projection belongs to $\mathscr E$.
\end{lemma}

\begin{proof}
Use the polynomial $p(y)=3y^2-2y^3$. Direct multiplication gives
\begin{align}
 p(Y)-Y&=-(2Y-1)(Y^2-Y),\label{eq:projection-increment}\\
 p(Y)^2-p(Y)&=(Y^2-Y)^2(4Y^2-4Y-3).
                                      \label{eq:projection-defect}
\end{align}
Shrink a closed complex disk about zero so that initially
$\norm{Y}\leq5/4$ and $\norm{Y^2-Y}\leq1/100$.
As long as $\norm{Y}\leq2$, a defect bound $\delta$ gives
an increment at most $5\delta$ and a new defect at most
$27\delta^2$. Since $\delta\leq1/100$, the defects decrease
at least geometrically with ratio $27/100$. The total
increment is at most
\[
 \frac{5/100}{1-27/100}=\frac5{73}<\frac34.
\]
The iterates thus stay within the norm bound $2$ and
converge uniformly on the disk to an analytic idempotent
$E(t)$. For real $t$, scalar iteration converges to zero
on the spectral cluster near zero and to one on the
cluster near one. Continuous functional calculus
identifies $E(t)$ with the desired exact spectral projection.

The initial defect has a zero at $t=0$.
Equation~\eqref{eq:projection-defect} doubles its order
at each iteration. By \eqref{eq:projection-increment},
each fixed Taylor coefficient of the iterates therefore
stabilizes after finitely many steps. It is obtained by
finitely many ring operations from the coefficients of
$Y$. It belongs to $\mathscr E$, proving the assertion.
\end{proof}

We shall use two immediate facts. First, if an
operator-meromorphic function with a pole of finite order
is bounded for positive real $t\downarrow0$, its negative
Laurent coefficients vanish. Multiply by its highest
possible pole power and take the operator-norm limit,
then proceed successively. Second, an orthogonal
projection with integral matrix entries is a coordinate
projection. Indeed
\[
 0\leq E_{w,w}\leq1,\qquad
 \sum_x|E_{x,w}|^2=E_{w,w}.
\]
The diagonal entry is either zero or one. In the first
case the column is zero, and in the second its diagonal
entry exhausts the squared norm, so the column is $N_w$.

\subsection{Central projections in the original coordinates}

Let $\RR$ be the finite set of real exponent orbits
of the tempered central characters. We write such a
character as
$W_0(s z v^{2R})$, with $R\in Y\otimes\Q$ and
$sz$ unitary. The degree in \eqref{eq:fourier-measure}
will also be denoted $A_R$. Choose a rational
$W_0$-invariant positive definite inner product on
$Y\otimes\R$. We identify its metric dual with
$X\otimes\R$.

\begin{proposition}\label{prop:integral-spectral-projections}
After choosing $t=v^{-1/e}$ with a sufficiently divisible
positive integer $e$, the exact central spectral
projections $E_R(t)$ onto these real exponent orbits
are analytic in operator norm at $t=0$. Their Taylor
coefficients belong to $\mathscr E$. The constant
projections partition the standard basis:
\[
 E_R(0)\ell^2(W)=\ell^2(S_R),\qquad
 W=\coprod_{R\in\RR}S_R.
\]
Under $\mathcal F_0$, this is exactly the partition into Fourier
families with real exponent orbit $R$.
\end{proposition}

\begin{proof}
Order the remaining real exponent orbits by decreasing
norm. For an orbit $R\ne0$ of largest remaining norm,
choose an integral lattice vector $\lambda$ equal to
a positive rational multiple of its metric dual:
$\lambda=cR^\flat$, with $c>0$. Put
$D=2\langle\lambda,R\rangle$ and use the integral
central element
\[
 z_\lambda=\sum_{\mu\in W_0\lambda\ {\rm distinct}}\theta_\mu.
\]
If $R'$ is a remaining orbit, then
\begin{equation}\label{eq:central-orbit-separation}
 2\langle\mu,R'\rangle
  \leq2c\norm{R}\norm{R'}
  \leq2c\norm{R}^2=D .
\end{equation}
Equality forces $R'$ to belong to the orbit of $R$
and $\mu$ to be its metric-dual multiple. There is
exactly one such orbit element in the sum. Thus
$v^{-D}z_\lambda$ has scalar limit of modulus one
on the selected orbit and scalar limit zero on
every other remaining orbit, uniformly in its
unitary phase. Summing over distinct orbit
elements is what makes the top coefficient one.

Identify all regular Hilbert spaces by their
orthonormal standard basis. Write $L_h$ for left multiplication
by $h$. For an integral Laurent Hecke element $h$, this is a finite
Laurent polynomial in $t$ with coefficients in
$\mathscr E$. For a simple generator this follows
directly from its multiplication formula: the
coefficient operators are the simple permutation
of the basis and the diagonal indicator of its
descent set. Finite products give the assertion
for all standard basis elements. Bernstein
elements are integral as well, since
$N_s^{-1}=N_s-(v^{L(s)}-v^{-L(s)})$.
Enlarge $e$ once to clear every exponent required
in the finite construction.

Suppose the sum of already constructed central
projections is $P(t)$. Form
\[
 B(t)=v^{-D}(1-P(t))L_{z_\lambda}.
\]
It is operator-meromorphic with a pole of finite
order, and its Laurent coefficients belong to
$\mathscr E$. On the positive real ray its norm
is bounded by \eqref{eq:central-orbit-separation}
and exact Plancherel. Its negative coefficients
therefore vanish, so $B(t)$ is analytic.

For $B(t)=\sum_{n\geq0}B_nt^n$, set
$B^\sharp(t)=\sum_{n\geq0}B_n^*t^n$ and
$Y(t)=B^\sharp(t)B(t)$. This is analytic with
coefficients in $\mathscr E$ and equals $B(t)^*B(t)$
on the real ray. Its scalar spectral values tend
uniformly to one on the selected orbit and to
zero elsewhere. Hence $\norm{Y^2-Y}\to0$,
and $Y(0)$ is an integral orthogonal projection.
Lemma~\ref{lem:integral-analytic-projection}
constructs the exact selected projection $E_R(t)$.
It vanishes on $P(t)$, and its constant term is
a coordinate projection.

Continue over the finite set $\RR$. If the last
orbit is zero, use $z_\lambda=1$ on the remaining
subspace. The projections are pairwise orthogonal
and sum to the identity for small positive real
$t$; analyticity gives the same identities at
$t=0$. This proves the asserted partition.

For fixed $x,y$, exact Plancherel gives
\[
 \langle E_R(t)N_x,N_y\rangle
  =\sum_{\alpha:R_\alpha\in W_0R}
      \int\Tr(\mathcal F_v(N_x)_\alpha \mathcal F_v(N_y)_\alpha^*)
                                 m_{\alpha,v}\,dz.
\]
Pass to the uniform limit. The result is
\begin{equation}\label{eq:coordinate-cutoff}
 \langle E_R(0)N_x,N_y\rangle
  =\sum_{\alpha:R_\alpha\in W_0R}
      \int\Tr(c_{\alpha,x}c_{\alpha,y}^*)
                                 m_{\alpha,0}\,dz.
\end{equation}
By Lemma~\ref{lem:hilbert-onto}, the right side
is the Fourier projection onto those families.
This proves the final assertion.
\end{proof}

Group the $S_R$ with equal $A_R$ and write their
union as $S_A$. Matrix adjunction preserves a
family cutoff, and
$c_{\alpha,w^{-1}}=c_{\alpha,w}^*$. Therefore
$S_A^{-1}=S_A$. Section~\ref{sec:descent} identifies
the resulting filtration with canonical ideals.

\subsection{Integral multiplication and a finite integral unit}

\begin{proposition}\label{prop:integral-leading-algebra}
There is a unital associative $\Z$-algebra
\[
 J=\bigoplus_{w\in W}\Z t_w
\]
whose complexification is identified with $\Bcal$
by $t_w\mapsto(c_{\alpha,w})_\alpha$. Its
involution is $t_w^*=t_{w^{-1}}$, and its trace
satisfies
\begin{equation}\label{eq:J-orthonormal}
 \tau_J(t_xt_y^*)=\delta_{x,y}.
\end{equation}
The unit has finite integral support.
For each degree $A$, the coordinate span
$J_A=\bigoplus_{w\in S_A}\Z t_w$ is a unital
two-sided summand, and $J=\bigoplus_AJ_A$.
\end{proposition}

\begin{proof}
Define the central operator families
\[
 P_-(v)=\sum_Rv^{-A_R}E_R(v^{-1/e}),\qquad
 P_+(v)=\sum_Rv^{A_R}E_R(v^{-1/e}).
\]
They are meromorphic at $t=0$ with poles of finite
order and Laurent coefficients in $\mathscr E$.
For fixed $x$, the operator $P_-L_{N_x}$ is
bounded on the positive ray: in exact Fourier
coordinates it acts by multiplication by
$v^{-A_\alpha}\pi_{\alpha,v,z}(N_x)$, uniformly
bounded by Lemma~\ref{lem:leading-matrices}.
Consequently its negative Laurent coefficients
vanish. Its constant coefficient applied to
$N_y$ is a finite integer vector.

Pair this constant vector with $N_z$.
The exact Plancherel expression whose limit is
being taken is
\[
 \sum_\alpha\int
 \Tr\!\left(
    (v^{-A_\alpha}\pi_\alpha(N_x))
    (v^{-A_\alpha}\pi_\alpha(N_y))
    (v^{-A_\alpha}\pi_\alpha(N_z))^*
 \right)m_{\alpha,v}\,dz.
\]
It converges to the inner product of the Laurent
packet $(c_{\alpha,x}c_{\alpha,y})_\alpha$ with
$\mathcal F_0(N_z)$. Lemma~\ref{lem:finite-fourier}
identifies the finite constant vector with the
inverse Fourier transform of that packet.
Thus pointwise multiplication in $\Bcal$ has
finite integral structure constants in this
basis. This defines $J$ and proves
associativity.

The meromorphic vector $P_+(v)N_1$ has bounded
norm, since
\[
 \norm{P_+(v)N_1}^2
       =\sum_\alpha d_\alpha
                       \int m_{\alpha,v}(z)\,dz .
\]
Its negative Laurent coefficients vanish and
its constant coefficient is a finite integer
vector. In normalized exact Fourier
coordinates $P_+(v)N_1$ is the identity matrix
on every family. Its constant coefficient
therefore maps under $\mathcal F_0$ to the unit of
$\Bcal$. This supplies the finite integral
unit of $J$.

The involution follows from the corresponding
matrix identity. Define
\[
 \tau_J(b)=\sum_\alpha\int
                   \Tr(b_\alpha(z))m_{\alpha,0}(z)\,dz .
\]
It is a positive trace and
\eqref{eq:J-orthonormal} is
\eqref{eq:leading-orthogonality}.
Finally \eqref{eq:coordinate-cutoff} identifies
each $J_A\otimes\C$ with a direct sum of family
algebras. The coordinate cutoff has integral
entries, so applying it to the finite integral
unit gives a finite integral unit of $J_A$.
Different summands multiply to zero.
\end{proof}

The algebra $J$, its trace, its integral unit, and its spectral
levels use the original indexing set $W$. The next section identifies
its multiplication with the leading coefficients of $C_xC_y$.


\section{Finite sources and the original canonical filtration}
\label{sec:descent}

We now use the finite parabolic hypothesis of
Theorem~\ref{thm:transfer}. The sets $S_A$ and the algebra $J$
constructed in Section~\ref{sec:fourier} are still spectral objects.
This section identifies their multiplication and their filtration
in the original canonical coordinates. Here $W$ is irreducible
affine, so every proper standard parabolic is finite. Direct
products are treated in Section~\ref{sec:extension}.

\subsection{The finite upper bound}

\begin{lemma}\label{lem:finitecap}
If a finite type $\sigma$ of $\HH_I$ occurs in an irreducible
constituent of $\pi_{\alpha,v,z}$ at a unitary point, then
$A_I(\sigma)\leq A_\alpha$.
\end{lemma}
\begin{proof}
We may transport an occurrence at any numerical $v_1>1$ to the
common tail of Lemma~\ref{lem:algebraic-compact-models}.
Choose $v_2>v_1$ on that tail and apply positive scaling from
$q(v_2)$ with exponent $\epsilon=\log v_1/\log v_2$.
This is an equivalence preserving temperedness and discrete series
\cite[Corollary 4.2.2]{Solleveld}. Take its inverse on the specified
constituent. The weight formula $|t|\mapsto|t|^\epsilon$ preserves
both the weak and strict Casselman inequalities in both directions.
Along the analytic scaling family, the finite central idempotents
have constant rank, so finite-type multiplicities are preserved.
The normalized real exponents are unchanged,
so \eqref{eq:general-spectral-degree} preserves the family degree.
It therefore suffices to work on the common tail.

Let $e_{I,\sigma}(v)$ be the central primitive orthogonal idempotent
of the finite algebra. Its trace is
\[
 \tau(e_{I,\sigma}(v))=\frac{\dim\sigma}{s_{I,\sigma}(v)}
       \asymp v^{-2A_I(\sigma)}.
\]
The rank of $\pi_{\alpha,v,z}(e_{I,\sigma}(v))$ is an integer-valued
continuous function of $z$. It is constant on the connected compact
induction torus. Occurrence at the specified point makes this rank
positive throughout that torus. It is also constant on the
connected common tail, where the inducing matrices and finite
idempotents are continuous. Integrate the positive Plancherel trace
over a fixed regular open subset on which $m_{\alpha,0}$ is positive.
For large $v$ this gives
\[
 \frac{\dim\sigma}{s_{I,\sigma}(v)}
       \geq c\,v^{-2A_\alpha}
\]
with $c>0$. Comparing exponents proves the assertion.
This argument applies to a constituent at a singular point because
the integration is over its whole inducing family.
\end{proof}

For a finite parabolic, P1--P15 give its original based cell ideals,
finite asymptotic algebras with signed units, and balanced finite
matrix blocks. Their degree convention can be read directly from
\cite[Theorem 18.9, \S18.10, Propositions 20.6, 20.10,
and Corollary 20.11]{Lusztig}. Let $E$ be a finite Tits label,
put $F=E\otimes\sgn$, and let $\rho_F$ be the associated simple
module for the finite asymptotic algebra $J_I$. Let $\mathfrak c_F$
be its supporting two-sided cell and put $B=a_I(\mathfrak c_F)$.
Lusztig's homomorphism, composed with $N_s\mapsto-N_s^{-1}$,
gives a realization $\sigma_E$ with Tits label $E$ and
\[
 \sigma_E(C_p)=
 \sum_{\substack{z\in\mathfrak c_F,\ d\in\DD_I\\a_I(d)=B}}
 h_{p,d,z}n_d\,\rho_F(t_z),
\]
where $\DD_I$ is the finite distinguished set.
Corollary 20.11 identifies $B$ with the highest Schur half-degree
\eqref{eq:schurdegree}, namely $a_{E\otimes\sgn}$ in Lusztig's
notation. Each coefficient in the sum has degree at most
$a_I(z)=B$. If $B<a_I(p)$, finite P4 forces every coefficient to
vanish, since $h_{p,d,z}\ne0$ implies $z\leLR p$.
Taking the coefficient of $v^B$ and using the finite unit
$\sum_{d\in\DD_I}n_dt_d$ gives
\[
 \lim_{v\to\infty}v^{-B}\sigma_E(C_p)=\rho_F(t_p).
\]
Thus the normalized matrices are bounded, their limits vanish
unless $a_I(p)=B$, and every block of degree below $a_I(p)$
annihilates $C_p$ exactly.

\begin{lemma}\label{lem:parabolic-coordinate}
For $p\in W_I$ with $W_I$ finite, one has $p\in S_{a_I(p)}$.
\end{lemma}
\begin{proof}
Restrict a compact family of degree $A$ to $\HH_I$.
All its simple types have degree at most $A$ by
Lemma~\ref{lem:finitecap}. Blocks of smaller degree disappear after
normalization by $v^{-A}$. In a block of degree $A$, the finite
leading matrix of $C_p$ is zero unless $a_I(p)=A$.
These matrix statements are unchanged by passing to a compact
unitary realization: the squared Hilbert--Schmidt error is the
finite character of the error times its adjoint. Thus the leading
Fourier vector of $p$ is supported only in degree $a_I(p)$.
Its total squared norm is one, proving the claim.
\end{proof}

\subsection{Algebraic generation by finite source units}

Let $\mathfrak c$ be a two-sided cell of a finite parabolic, of
degree $A$, and let $e_{\mathfrak c}$ be the unit of its finite
asymptotic algebra. Its normalized canonical lift is
\[
 v^{-A}\sum_{p\in\mathfrak c}[t_p]e_{\mathfrak c}\,C_p.
\]
In every finite simple block of degree at most $A$, this lift
converges to the identity if the block belongs to $\mathfrak c$,
and to zero otherwise. A smaller-degree block annihilates the
source exactly; in degree $A$, the leading representation sends
the cell unit to its identity or to zero.
Lemma~\ref{lem:finitecap} therefore makes its limit in a compact
family of degree $A$ a Laurent polynomial idempotent
$E_{\mathfrak c}(z)$.
The convergence is in matrix norm. This follows from the finite
balanced model and the character-of-the-square observation in
the preceding proof.

\begin{proposition}\label{prop:fullness}
Assume finite parabolic attainment. In the degree-$A$ Laurent
Fourier algebra, the ordinary two-sided ideals generated by the
$E_{\mathfrak c}$ have sum equal to the whole algebra.
\end{proposition}
\begin{proof}
Write one family algebra as
$B=(\Mat_d\C[T])^G$, where $G$ acts through Laurent
invertible intertwiners. At a unitary point $z$, the exact
stabilizer intertwiners describe the full commutant of the
induced module \cite[Theorem 5.5]{DO}.
Work on a sufficiently large connected tail of the parameter ray,
where the algebraic inducing models and the association data are
fixed. Locally choose $d$th roots of their determinants and divide each
intertwiner by that root. The resulting multiplier takes values
in the finite group of $d$th roots of unity. It is constant along
the parameter ray. The corresponding finite central extension
has isotypic idempotents of constant rank. These commute with
the finite parabolic central idempotents.
For a fixed source cell let $P_{\mathfrak c}(v)$ be the sum of
the exact finite central projectors onto its simple blocks.
In the present degree-$A$ family the normalized source unit differs
from $P_{\mathfrak c}(v)$ by a matrix whose norm tends to zero:
this follows block by block from the finite balanced assertion,
and Lemma~\ref{lem:finitecap} excludes higher finite degrees.
Thus $P_{\mathfrak c}(v)$ converges to
$E_{\mathfrak c}(z)$. Attainment in a specified irreducible
constituent makes the product of one isotypic projector with
some $P_{\mathfrak c}(v)$ have positive rank. Its rank is constant
on the tail and is preserved at the limit. Hence the finite sources
meet every simple stabilizer block at every unitary point.

We next extend this assertion to complex points. For a subgroup
$K\subseteq G$, every component of its fixed torus locus is a
torsion-unitary translate of a subtorus. Points whose exact
stabilizer is $K$ form a relatively open subset, with dense unitary
points when it is nonempty. The determinant of a Laurent
invertible intertwiner is a Laurent unit; its absolute value
is one on the compact torus. Adjoining its $d$th roots therefore
gives a finite torus cover, with dense unitary points on each
component. On the common cover for the elements of $K$, the
normalized cocycle is
constant on each connected component. The corresponding
isotypic projectors are regular. They commute with
$E_{\mathfrak c}$, so their products with it are idempotents.
Their traces are integer-valued regular functions, and are
therefore constant on a connected component. Coverage of a
block at a unitary point gives coverage everywhere on that
component.

Finally $B$ is a finite module over $\C[T]^G$.
At a maximal ideal of this invariant ring the coordinate algebra
of $T$ becomes an Artinian algebra supported on one finite orbit.
Evaluation at that orbit has nilpotent kernel; taking invariants
is exact because $G$ is finite in characteristic zero.
The resulting semisimple quotient of the fiber is the stabilizer
evaluation algebra. If the source-generated ideal were proper,
its quotient would have a nonzero fiber by Nakayama's lemma,
and that fiber would have a simple quotient killed by every
source. This contradicts the block coverage just proved.
\end{proof}

\subsection{Relative canonical source images}

We give the algebraic comparison needed for the descent. An
\emph{original based quotient} means a quotient by a two-sided
ideal spanned by a subset of the original $C_w$. Its remaining
$C_w$ are its specified coordinates.

\begin{lemma}[Relative canonical source image]\label{lem:RC}
Let $Q$ be an original based quotient of $\HH$ in which every
product coefficient has degree at most $A$. Let $\mathfrak c$
be a two-sided cell of a finite standard parabolic $W_I$, of intrinsic degree $A$,
whose strictly lower cell boundary is zero in $Q$.
Write $Q_{\Z,0}$ for the constant integral coordinate lattice
of $Q$. There is a subgroup
$\Lambda_{\mathfrak c}\subseteq Q_{\Z,0}$ generated by
constant integral columns and containing all the surviving
source vectors $C_p$, $p\in\mathfrak c$, and their finite
source unit. Put
$V_{\mathfrak c}=\Q\otimes_\Z\Lambda_{\mathfrak c}$.
Then the following assertions hold.
\begin{enumerate}
\item The natural map $\A\otimes_\Z\Lambda_{\mathfrak c}
      \longrightarrow Q$ is injective, and its image is the
      image of the ordinary two-sided induction map
      \begin{equation}\label{eq:source-image-map}
      \HH\otimes_{\HH_I}(\A\otimes_\Z J_{\mathfrak c})
          \otimes_{\HH_I}\HH\longrightarrow Q,\qquad
      h\otimes t_p\otimes k\longmapsto hC_pk.
      \end{equation}
\item The rational Laurent extension
      $\Q[v,v^{-1}]\otimes_\Q V_{\mathfrak c}$ is the
      rationalization of that ordinary source image and is
      stable under the original left and right actions.
\item On $V_{\mathfrak c}$ these original left and right
      actions commute with independent parameters.
\item Every representation of $Q$ that annihilates the
      source cell annihilates this source image, and the
      corresponding assertion holds after rationalization.
\end{enumerate}
The middle factor in \eqref{eq:source-image-map} carries the
ordinary cell-subquotient actions, with $t_p$ identified as a
vector with $C_p$.
\end{lemma}
\begin{proof}
Let $J_{\mathfrak c}$ be the finite asymptotic cell algebra,
write its multiplication as $\star$, and write $e$ for its unit.
Identify the finite cell quotient with the same symbol space.
Its ordinary multiplication $\mu_v$ commutes, on opposite sides,
with the constant $\star$-actions: this is the leading
coefficient of finite P15. A map of a unital right regular
$J_{\mathfrak c}$-module is left multiplication by its value at
$e$, and the analogous statement holds on the other side.
It follows that
\begin{equation}\label{eq:homotope}
 \mu_v(p,r)=p\star d(v)\star r,\qquad d(v)=\mu_v(e,e).
\end{equation}
The matrix $M(v)$ of right $\star$-multiplication by $d(v)$
is bar invariant and satisfies
\begin{equation}\label{eq:matrix-top}
 \deg M\leq A,\qquad [v^A]M(v)=\Id.
\end{equation}
In particular it is invertible over $\Q(v)$.

Let $X_I$ be the minimal representatives of $W/W_I$, and put
$Y_I=X_I^{-1}$. The leading coefficient of finite P15 also
shows that the ordinary left action of every $h\in\HH_I$
is left $\star$-multiplication by $h\cdot e$; the right
action is right $\star$-multiplication by $e\cdot h$.
Induce the cell module using the standard symbols
$N_x\otimes t_p$, $x\in X_I$. The bar operator is triangular
for the relative Bruhat order. Its negative triangular
correction is obtained recursively from
$f-\overline f=g$: the antisymmetric Laurent polynomial $g$
has a unique strictly negative solution after its prescribed
leading term is fixed. Each recursion has finite support and
integral coefficients. Its left relative canonical column has
the form
\begin{equation}\label{eq:left-relative-column}
 \sum_{x'\in X_I}N_{x'}\otimes
              (a_{x',x}(v)\star t_p),
 \qquad a_{x',x}(v)\in\A\otimes_\Z J_{\mathfrak c}.
\end{equation}
The right construction has correction coefficients
$b_{y,y'}(u)\in\Z[u,u^{-1}]\otimes_\Z J_{\mathfrak c}$
acting by right $\star$-multiplication.
The diagonal correction blocks are the identity and the
off-diagonal blocks have strictly negative coefficients.
Both correction matrices and their triangular inverses
are finite on each input column, since the relevant
Bruhat intervals are finite.
The relative canonical expansion has the precise form
\[
 C_{xp}=N_xC_p+
 \sum_{\substack{x'<x,\ q\leq_{\mathcal L,I}p\\x'q<xp}}
        a_{x'q,xp}\,N_{x'}C_q,\qquad
 a_{x'q,xp}\in v^{-1}\Z[v^{-1}].
\]
It follows by expanding $\overline{N_x}C_p$ in the hybrid basis
$N_{x'}C_q$ and applying the preceding negative triangular
recursion; see \cite[Proposition 3.2, Lemma 3.4, Corollary 3.5]{GeckRelative}.
In the cell quotient a term with $q$ outside $\mathfrak c$
belongs to the strictly lower source boundary.
Consequently multiplication sends \eqref{eq:left-relative-column}
to the original $C_{xp}$ in $Q$. The right-handed expansion
gives $C_{py}$ in the same way.

We justify these forms and the use of independent parameters.
The left bar matrix uses left
$\star$-multiplications on the middle coordinate, so it commutes
with all constant right $\star$-multiplications. Group the
coordinates into coset blocks, each with middle space
$J_{\mathfrak c}$. The bar matrix is lower triangular in these
blocks with identity diagonal. Its strictly negative correction
is unique: a maximal differing coset block in the finite support
of two corrections would be both bar invariant and strictly
negative, hence zero.
Constant right $\star$-multiplication preserves every block and
its integral negative-coefficient lattice. Uniqueness therefore
gives the same commutation for the correction. It is therefore a matrix of left
$\star$-multiplications. The right correction is a matrix of
right $\star$-multiplications. The two corrections commute.
Moreover the right correction commutes with the uncorrected
left ambient action, whose operations on the middle coordinate
are left $\star$-multiplications; the converse is identical.
Thus after both corrections the left matrix depends only on
$v$, and the right matrix only on $u$.
Put $J_{\mathfrak c}(v,u)=\Z[v^{\pm1},u^{\pm1}]\otimes_\Z
J_{\mathfrak c}$, with the ordinary cell actions at parameter $v$
on the left and parameter $u$ on the right.
The underlying two-sided induced module is
\[
 \HH(v)\otimes_{\HH_I(v)}
 J_{\mathfrak c}(v,u)\otimes_{\HH_I(u)}\HH(u).
\]
Finite P15 supplies its commuting middle actions. Hence the
corrected left and right actions commute for independent $u,v$.

For $r\in\A\otimes J_{\mathfrak c}$, let $C_r$ denote the
same linear combination of the original source elements.
The images of the double-corrected columns on the diagonal are
the explicitly defined elements
\begin{equation}\label{eq:Z-explicit}
 Z_{x,p,y}
 =\sum_{\substack{x'\in X_I\\y'\in Y_I}}
 N_{x'}C_{\,a_{x',x}(v)\star t_p\star b_{y,y'}(v)}N_{y'}
 \quad\text{in }Q.
\end{equation}
This formula gives integral Laurent columns. Triangular invertibility of the two corrections
shows that they span the image of \eqref{eq:source-image-map}.
Equation
\eqref{eq:homotope} and one-sided canonical induction give
\begin{equation}\label{eq:RCmatrix}
 C_{xp}C_{e,y}=\sum_r M_{r,p}(v)Z_{x,r,y}.
\end{equation}
Here $C_{e,y}=\sum_{p\in\mathfrak c}[t_p]e\,C_{py}$ in
the quotient; its coefficients in this expression are
constant integers. In particular the left side of
\eqref{eq:RCmatrix} is a constant integral combination of
products of original canonical elements, so the degree
cap applies to it. For each fixed $(x,y)$ all columns in
\eqref{eq:RCmatrix} have finite support.

Suppose that some output coordinate of the vector of
$Z_{x,r,y}$ has largest degree $j>0$.
By \eqref{eq:matrix-top}, its nonzero degree-$j$ vector produces
a nonzero degree-$A+j$ coefficient on the right of
\eqref{eq:RCmatrix}. Lower matrix coefficients cannot cancel it.
The assumed degree cap in $Q$ rules this out.
Invertibility and bar invariance of $M$ show that each $Z$ is
bar invariant. A bar-invariant Laurent vector of degree at
most zero is constant. Thus all these columns are integral
constant columns.

Let $\Lambda_{\mathfrak c}$ be the $\Z$-span of the columns
$Z_{x,p,y}$ in $Q_{\Z,0}$. The triangular inverses of the relative
corrections show that their $\A$-span is precisely the ordinary
source image. Since $\A$ is flat over $\Z$, the inclusion
$\Lambda_{\mathfrak c}\subseteq Q_{\Z,0}$ gives an injection
$\A\otimes_\Z\Lambda_{\mathfrak c}\hookrightarrow Q$ with that image.
Set $V_{\mathfrak c}=\Q\otimes_\Z\Lambda_{\mathfrak c}$.
Let $Z$ denote the constant rational comparison matrix on
finitely supported input vectors. Its constant kernel extends
by scalars to its Laurent kernel, since Laurent polynomial
extension over $\Q$ is flat.
Diagonal equivariance says that $\ker Z$ is preserved by
the left corrected action $L(v)$ and the right corrected
action $R(v)$. For a constant vector in $\ker Z$, compare
the Laurent coefficients of $ZL(v)k=0$. Each coefficient
preserves the constant kernel. The same argument applies
to $R$. Therefore the commuting actions $L(v)$ and $R(u)$
descend for independent parameters to the constant image.
This image is $V_{\mathfrak c}$. With both coset indices equal
to the identity the columns contain the finite source and
its unit. All columns are obtained by multiplication through
that source, proving the annihilation assertion.
\end{proof}

\subsection{Descending through the spectral degrees}

\begin{proposition}\label{prop:descent}
The original canonical basis satisfies
\[
 a(w)=A\quad(w\in S_A).
\]
Its leading multiplication is the product of $J$.
Moreover its threshold spans are two-sided based ideals,
P12 holds, and the independent identity \eqref{eq:P15} holds.
\end{proposition}
\begin{proof}
There are finitely many spectral degrees. Descend through
them. Suppose that the span of original $C_w$ in levels
strictly above $A$ is a two-sided based ideal and is
annihilated exactly by every family of degree at most $A$.
The assertion is vacuous at the largest degree.
Form the original quotient by this ideal.

On the quotient use the positive Plancherel form truncated to
families of degree at most $A$. For any fixed finite set of
surviving original labels, its Gram matrix tends to the
identity. Indeed the limiting Fourier transform is an isometry,
the removed spectral projections have zero constant coordinates
on these labels, and the $N$-to-$C$ transition is strictly
negative triangular on this finite set.
For fixed $x,y$, the matrix product in a family of degree $B$
is $O(v^{2B})$; its squared norm after multiplication by the
measure is $O(v^{2B})$. Summing over $B\leq A$ bounds the
squared truncated norm of $C_xC_y$ by $O(v^{2A})$.
The product has fixed finite original support. The Gram
matrix limit therefore forces every surviving coefficient
to have degree at most $A$.

Dividing by $v^A$ and taking the same finite Gram limit gives
\begin{equation}\label{eq:original-leading}
 [v^A]h_{x,y,z}
 =\sum_{\alpha:A_\alpha=A}\int_{T_{\alpha,u}}
 \Tr(c_{\alpha,x}c_{\alpha,y}c_{\alpha,z}^*)
                           m_{\alpha,0}\,dz
\end{equation}
for surviving $z$. A smaller family has an extra factor
$v^{B-A}$ and contributes zero. The right side is zero
unless $x,y,z$ all belong to $S_A$.

By Lemma~\ref{lem:parabolic-coordinate}, a finite source of
intrinsic degree $A$ lies in $S_A$. Its strictly lower cell
boundary has larger intrinsic degree, by finite P4 and P11,
and has already been removed. Thus the two ambient hypotheses
of Lemma~\ref{lem:RC} have now been proved in the original
quotient. Applying that lemma gives constant source images.
They annihilate every smaller family exactly: all finite
types in such a family have degree below $A$ by
Lemma~\ref{lem:finitecap}. Hence these images have no constant
coordinates in smaller spectral levels and lie in $S_A$.

The source images are stable under the original left and
right actions. Since they are constant subspaces, every
Laurent coefficient of those actions preserves them.
Equation \eqref{eq:original-leading} makes their images
ideals for the leading multiplication. They contain the
finite source units. Proposition~\ref{prop:fullness} now
shows that their sum spans the whole degree-$A$ coordinate
space over $\C$, and consequently over $\Q$.

This rational spanning assertion is enough over the original
integral ring. For each coordinate vector clear the finitely
many denominators in one rational expression in source
columns. A nonzero integral multiple of that vector belongs
to the integral source sum. Every outside coordinate of
its original left or right action is zero. Torsion-freeness
of the original coordinate lattice gives the same assertion
for the vector itself. The identical argument, coefficient
by coefficient in $\Z[u^{\pm1},v^{\pm1}]$, gives the
independent commutation on the whole level.
Exact annihilation by smaller families also passes to each
original $C_w$ in the level. This completes the induction.

For $w\in S_A$, the quotient cap gives $a(w)\leq A$.
The finite integral unit of the degree-$A$ leading algebra
implies that at least one product has nonzero output
coefficient at $w$. By \eqref{eq:original-leading} this
is a degree-$A$ original coefficient. Thus $a(w)\geq A$.
The coordinate ideals give P4, and the independent commuting
actions give P15. Finally Lemma~\ref{lem:parabolic-coordinate}
gives P12 for every proper standard parabolic; the assertion
for $I=S$ is tautological.
\end{proof}


\section{Integral packets and distinguished elements}\label{sec:signed}

The original comparison has established P4, P12, and P15.
We determine the unit of $J$ and recover the remaining properties.
The packet construction below is needed because an individual
inducing character need not be rational.

\subsection{The leading relative density}

Fix $P\subseteq F_0$ and an inducing discrete series $\delta$ of its
semisimple Levi algebra, with unramified torus $T=T^P$. In the relative
$c$-function product, the Levi factors have been removed.
After a common ramification put $t=v^{-1/e}$.
The nonconstant factors have the form
\[
 \abs{1-\zeta t^b z^\chi}^{2\epsilon},\qquad
 \epsilon\in\{1,-1\},\quad b\in\Z,\quad \chi\ne0,
\]
where $\zeta$ is a root of unity. A root whose restriction
to the unramified torus is zero belongs to the Levi span
and has already been removed. After its $t$-order is extracted,
a factor with $b\ne0$ has absolute-square limit one.

\begin{lemma}\label{lem:alternant-density}
There are a reduced crystallographic root system
$\Phi\subseteq X^*(T)$, possibly empty, and a torsion point
$\eta\in T_u$, such that, for a positive system $\Phi^+$, the normalized
relative density is
\begin{equation}\label{eq:relative-density}
 m^P_{\delta,0}(z)=\abs{\Delta_\Phi(\eta^{-1}z)}^2,\qquad
 \Delta_\Phi(u)=\prod_{\alpha\in\Phi^+}(1-u^\alpha).
\end{equation}
The scalar in this relative formula is one. The inducing
formal-degree constant remains a separate factor.
\end{lemma}
\begin{proof}
The stationary factors $b=0$ are unitary binomials.
Factor each nonprimitive character into its connected
cyclotomic factors. At a fixed positive $t$, a nonstationary
factor cannot cancel one of these divisors, since its
modulus is different from one. Regularity of the actual
density excludes negative net multiplicities. The
Plancherel-mirror theorem \cite[Proposition 4.2 and
Theorem 4.3]{DO} supplies an actual reflection in each
mirror and a simple $c$-function pole there. Thus every
nonzero density multiplicity is exactly two.
All its complex prime divisors are these unitary binomials.

Write $T_u=V/\Lambda$ and lift the finite affine monomial
inertia action to $V$. Its linear parts preserve a lattice,
and its translation parts lie in a fixed rational
enlargement of that lattice. Average a positive definite rational inner product over the
finite linear holonomy group. The full lift group is then a
discrete cocompact group of Euclidean isometries. The lifted mirrors form an invariant
locally finite hyperplane arrangement. Each has its affine
reflection: lift the corresponding torus reflection and
adjust by a deck translation so that it fixes a point of
the chosen hyperplane. It then fixes that hyperplane
pointwise.

Let $\mathcal H$ be the lifted mirror arrangement and
$W_{\mathcal H}$ the group generated by its reflections.
It is a product of affine Weyl groups on its essential subspace
\cite[Lemma 7.3]{HLO}. The given arrangement $\mathcal H$ is invariant
under $W_{\mathcal H}$ and consists of its reflection hyperplanes.
Suppose that one conjugacy class of reflections were absent.
In a Coxeter presentation of $W_{\mathcal H}$, assign $-1$ to
simple reflections in that class and $1$ to all other simple
reflections. This defines a character: every odd braid relation
joins conjugate simple reflections, and an even relation places
no restriction on these signs. All reflections generating
$W_{\mathcal H}$ from $\mathcal H$ would have character $1$,
whereas a simple reflection in the missing class would have
character $-1$, a contradiction. Thus $\mathcal H$ meets every
reflection class. Its invariance makes it the full reflection
arrangement.

Choose a special vertex $x_0$ in the essential affine
arrangement. The initial normals and offsets are rational,
so $x_0$ can be chosen rational, including its component in
the fixed subspace. The hyperplanes are
\[
 \alpha(x-x_0)=n,\qquad \alpha\in\Phi,\quad n\in\Z.
\]
Every deck translation preserves all levels in each
parallel direction. Hence $\alpha(\Lambda)\subseteq\Z$,
which puts $\Phi$ in the actual character lattice.
The point $\eta=\exp(2\pi i x_0)$ is torsion.

The two sides of \eqref{eq:relative-density} have the same
complex divisor. In the Laurent unique factorization
domain their quotient is a Laurent unit. More precisely,
factoring all stationary binomials with constant term
one, and orienting them by a fixed regular linear
functional, changes each product only by a
root-of-unity monomial. Nonstationary absolute squares
have limit one. The half-density binomial product therefore differs
from $\Delta_\Phi(\eta^{-1}z)$ only by a monomial of
unit modulus on $T_u$. This proves the equality with
scalar one.
\end{proof}

Put $\rho=\tfrac12\sum_{\alpha\in\Phi^+}\alpha$.
The Weyl denominator identity gives
\begin{equation}\label{eq:alternant}
 \Delta_\Phi(u)=
 \sum_{w\in W(\Phi)}\det(w)\,u^{\rho-w\rho}.
\end{equation}
The exponents are integral and distinct, even when $\rho$
itself is not in the character lattice. Thus the nonzero
coefficients in \eqref{eq:alternant} are $1$ and $-1$.

\subsection{Equal weights on a full Galois packet}

Choose a finite normal extension $K'/\Q(t)$ containing
arithmetic models for all inducing discrete series and
all torsion points used above. A Galois conjugate of an
inducing discrete series remains discrete series on a
sufficiently small positive $t$-tail. Its generalized
Bernstein weights have the same real exponents and
conjugate torsion phases, so the strict Casselman
inequalities are unchanged \cite[Theorem 2.25]{OS}.
Generic simplicity is preserved. Choose finitely many matrix words
spanning the full endomorphism algebra at the generic point. A
nonzero spanning minor stays nonzero on a common ray tail, so all
conjugates remain irreducible there. Each is given its own positive
compact form.

\begin{lemma}\label{lem:galois-weight}
For $\sigma\in\operatorname{Gal}(K'/\Q(t))$,
\[
 \fdeg(\delta^\sigma)=\fdeg(\delta)
\]
as rational parameter functions.
\end{lemma}
\begin{proof}
The finite-face Euler--Poincare formula expresses the
formal degree in terms of finite-facet multiplicities,
orientation characters, and finite formal degrees
\cite[\S4.1, (52)--(59)]{OS}. The finite algebras in that
formula include their finite length-zero stabilizers.
Their individual formal degrees are rational parameter
functions, by \cite[Lemma 4.1]{OS}. Galois permutes the
finite simple types and the restriction multiplicities,
fixes these rational degrees, and fixes the determinant
orientation characters. Applying it to the formula
proves the equality.
\end{proof}

The trace can be written using all discrete-series labels.
Choose one $P$ from each $W_0$-association
class of based Levi subsets, and let $N_P$ be its finite
based normalizer. Then
\begin{equation}\label{eq:all-delta}
 \tau(h)=\sum_{[P]}\frac1{|N_P|}
       \sum_{\delta\in\DD_P}\fdeg(\delta)
       \int_{T^P_u}\Tr(\pi_{\delta,z}(h))
                                  m^P_\delta(z)\,dz,
\end{equation}
where $\DD_P$ is the set of all inequivalent inducing
discrete series. To check this coefficient, in an
association orbit let $K_P$ be the finite twisting group,
$K_\delta$ its stabilizer, and $W(\mathcal O)$ the
normalizer of the twisting orbit. There are
\[
 \frac{|K_P||N_P|}{|K_\delta||W(\mathcal O)|}
\]
component tori at this based $P$. The coefficient of an
association representative in the Plancherel formula is
$\fdeg(\delta)|K_P|/(|K_\delta||W(\mathcal O)|)$
\cite[(4.96)--(4.98)]{Opdam}. Dividing gives
\eqref{eq:all-delta}. Normalized Haar measure on a finite
torus quotient equals normalized Haar integration on its
cover for an invariant scalar trace.
We now index the leading matrices by their inducing labels and
write them as $c_{\delta,w}$.

Lemma~\ref{lem:galois-weight} therefore gives equal
positive leading scalars on every full Galois packet in
\eqref{eq:all-delta}. Under $\sigma$, equation
\eqref{eq:relative-density} uses the torsion shift
$\eta^\sigma$ and the same integer root system $\Phi$.
The changes of variables $z=\eta^\sigma u$ put all packet
members over the same unshifted alternant
\eqref{eq:alternant}. Summing over every automorphism
repeats each distinct inducing label with one common
multiplicity, which is divided out when returning to
\eqref{eq:all-delta}.
If the inducing label is fixed while its chosen torsion
shift changes, the two changes of variables still give
the same scalar norm and trace integrals. The common
real exponents and equal formal degrees also give the
same normalization degree $A$ throughout the packet.

\subsection{Integral coefficient matrices}

\begin{lemma}\label{lem:packet-integral}
For a fixed $w$ and a torus exponent $\nu$, the matrix
\begin{equation}\label{eq:packet}
 D_\nu=\bigoplus_{\sigma\in\operatorname{Gal}(K'/\Q(t))}
 [u^\nu]\bigl(c_{\delta^\sigma,w}(\eta^\sigma u)
                                       \Delta_\Phi(u)\bigr)
\end{equation}
has characteristic polynomial in $\Z[T]$.
\end{lemma}
\begin{proof}
Put $R=\Z[t,t^{-1}]$. Let $\HH_R^P$ be the parabolic
Bernstein algebra and $\HH_{P,R}$ its semisimple quotient-root-datum
algebra. The induction homomorphism is
\begin{equation}\label{eq:integral-induction-map}
 \begin{aligned}
 \HH_R^P&\longrightarrow\HH_{P,R}\otimes_R R[X^*(T^P)],\\
 N_s&\longmapsto N_s,\qquad
 \theta_x\longmapsto\theta_{\bar x}\,z^{x|_{T^P}},
 \end{aligned}
\end{equation}
where $s$ is a finite Levi simple reflection and $\bar x$ is the
natural image in $X_P$;
see \cite[Proposition 4.16, (4.22)]{Opdam}.
For $s=s_\alpha$, $\alpha\in P$, the torus restrictions of
$x$ and $sx$ agree, so this formula preserves the integral
Bernstein relations. Both exponent maps are natural lattice maps,
including when their combined image has finite index.
The ambient algebra is finite free as a right $\HH_R^P$-module,
with the finite Weyl coset basis. Left multiplication by $C_w$
gives a finite matrix over $\HH_R^P$. Applying
\eqref{eq:integral-induction-map} and extracting a torus coefficient
gives a matrix over $\HH_{P,R}$. Thus every fixed torus coefficient
before balancing is the image of an integral Levi matrix.

The residual central character takes invariant values
integral over $\Z[t,t^{-1}]$, after adjoining finitely
many roots of unity. Every Bernstein lattice generator,
and its inverse, satisfies its monic Weyl-orbit
polynomial over that evaluated center. The central
quotient is consequently finite over this integral
ring. The determinant trick makes every matrix over
it integral over $\Z[t,t^{-1}]$. The normalization
power of $t$ and the integral alternant preserve this
property.
More explicitly, enlarge a finite coefficient ring
$R'$ over $R=\Z[t,t^{-1}]$ to contain the finitely many
central values and torsion phases. The quotient is
finite as an $R'$-module, hence as an $R$-module.
Left multiplication on this finite module supplies
the monic annihilating equations. The factor
$v^{-A}=t^{eA}$ is a Laurent unit of $R$, after the
common ramification has also cleared $A$.
Thus every exact coefficient after this normalization
and the substitution $z=\eta u$ remains integral
over $R$.

Take the product of the exact characteristic polynomials
over the full Galois group before taking a limit.
Its coefficients are Galois fixed, hence belong to
$\Q(t)$, and are integral over $\Z[t,t^{-1}]$.
Integral closedness puts them in $\Z[t,t^{-1}]$.
The compact balancing changes are independent of the
unramified torus variable. They conjugate each
coefficient matrix, so leave this product unchanged.
All balanced coefficient matrices have finite limits.
A Laurent polynomial in $t$ with integer coefficients
and a finite limit at zero has an integer limit.
Taking that limit proves the assertion.
\end{proof}

\begin{lemma}\label{lem:integer-matrix}
If a complex matrix $D$ has characteristic polynomial in
$\Z[T]$, then
\[
 \Tr(DD^*)\geq|\Tr D|.
\]
Equality holds precisely when $D=0$ or $D$ is a signed
orthogonal projection.
\end{lemma}
\begin{proof}
Schur triangularization gives
$\Tr(DD^*)\geq\sum_i|\lambda_i|^2$, with equality
exactly when $D$ is normal. Group the nonzero eigenvalues
by complete irreducible factors of the integer
characteristic polynomial, with multiplicity.
For a factor of degree $r$, let $a_i=|\lambda_i|$.
Its nonzero integral constant term gives
$\prod_i a_i\geq1$, so $S=\sum_i a_i\geq r$.
Thus
\[
 \sum_i a_i^2\geq S^2/r\geq S.
\]
Summing and using the triangle inequality proves the
claim. Equality requires normality, unit absolute
values for all nonzero eigenvalues, and a common
phase for them. The trace is an integer, so that
common phase is $1$ or $-1$. This is precisely the
stated equality case.
\end{proof}

\subsection{The signed unit}

Set $c_\sigma(u)=c_{\delta^\sigma,w}(\eta^\sigma u)$
and write $\Delta_\Phi=\sum_{\nu\in S}
\epsilon_\nu u^\nu$, where $\epsilon_\nu\in\{1,-1\}$.
Apply Lemma~\ref{lem:integer-matrix} to
\eqref{eq:packet}. Parseval and the coefficients
$\pm1$ of \eqref{eq:alternant} give
\begin{equation}\label{eq:packet-ineq}
 \sum_\sigma\int
       \Tr(c_\sigma c_\sigma^*)|\Delta_\Phi|^2
 \geq
 \left|\sum_\sigma\int\Tr(c_\sigma)|\Delta_\Phi|^2\right|.
\end{equation}
Indeed the full chain of inequalities is
\[
 \sum_\nu\Tr(D_\nu D_\nu^*)
 \ \geq\ \sum_\nu|\Tr D_\nu|
 \ \geq\ \left|\sum_{\nu\in S}\epsilon_\nu\Tr D_\nu\right|.
\]
The first term and the final term are respectively
the two sides of \eqref{eq:packet-ineq}.
All coefficient sums are finite.

If equality holds, then for $\nu\notin S$ the omitted
absolute trace is zero and equality in the first
inequality gives $\Tr(D_\nu D_\nu^*)=0$. Thus
every coefficient of
$c_\sigma\Delta_\Phi$ outside that support is zero.
For a nonzero Laurent entry $f$ of $c_\sigma$ this implies
\[
 \Newt(f)+\Newt(\Delta_\Phi)\subseteq\Newt(\Delta_\Phi).
\]
Taking support functions in every direction gives
$\Newt(f)=\{0\}$. Thus every $c_\sigma$ is constant.
The equality case of the matrix lemma then makes its
nonzero members orthogonal projections with one common
sign. For example the constant coefficient of the
alternant is $1$, so for constant $c_\sigma$ its
corresponding matrix in \eqref{eq:packet} is
$\bigoplus_\sigma c_\sigma$ itself. Its equality case
gives this common sign directly.

\begin{proposition}\label{prop:signed}
Write the finite integral unit of $J$ as
$e=\sum_w n'_w t_w$. Then $n'_w\in\{0,1,-1\}$.
For $n'_w\ne0$, the elements $p_w=n'_w t_w$ are
pairwise orthogonal selfadjoint idempotents summing
to $e$. Their left and right multiplication operators
are coordinate projections in the basis $(t_w)$.
\end{proposition}
\begin{proof}
Orthonormality and $e^*=e$ give
$n'_w=\tau_J(t_w)\in\Z$.
Sum \eqref{eq:packet-ineq} with the equal positive
packet weights of \eqref{eq:all-delta}. We obtain
\[
 1=\tau_J(t_wt_w^*)\geq|\tau_J(t_w)|=|n'_w|.
\]
If $n'_w\ne0$, equality holds in every positive packet
term and in the final triangle inequality. The preceding
equality analysis says that $p_w$ is an orthogonal
projection in every Laurent Fourier family, and hence
in $J$. The finitely many positive projections $p_w$
sum to $e$, so they are pairwise orthogonal.

Their regular operators are orthogonal projections with integral
entries in the orthonormal basis $(t_w)$, hence coordinate projections
by the integral-projection observation in Section~\ref{sec:fourier}.
\end{proof}

\subsection{Recovering the original trace and cells}

For $w\in S_A$, Proposition~\ref{prop:descent} gives
exact annihilation by all families of degree below $A$.
The trace contribution of a family of degree $B\geq A$
is $O(v^{-B})$, since its matrix is $O(v^B)$ and its
measure is $O(v^{-2B})$. Consequently
\begin{equation}\label{eq:trace-recovery}
 \deg_v\tau(C_w)\leq-A,\qquad
 [v^{-A}]\tau(C_w)=\tau_J(t_w).
\end{equation}
This proves P1. It also identifies the support of the
signed unit with the original set $\DD$, and gives
$n'_d=n_d$ for $d\in\DD$.

The product formula \eqref{eq:original-leading} is cyclic
under the trace, proving P7. On a fixed degree, define
a left multiplication graph by all nonzero coefficients
of $t_x t_y$. Its arrows are reversible, because the
adjoint of left multiplication by $t_x$ is left
multiplication by $t_{x^{-1}}$. Each arrow is an original
left-preorder comparison.
Conversely P15 says that the original left action on
this level commutes with right leading multiplication.
It is therefore left multiplication by its value on
the finite unit. Every same-level original generator
edge occurs in the leading graph. By P4 an original
preorder path between equal-degree endpoints stays
in that degree. This proves P9; its right and
two-sided versions prove P10 and P11.

For $d\in\DD$, selfadjointness of $p_d=n_dt_d$
gives $d=d^{-1}$ and $n_d=\pm1$, proving P6.
Every $t_y$ has a unique right coordinate unit $p_d$.
Orthonormality gives the explicit coefficient formula
\begin{equation}\label{eq:distinguished-coefficient}
 [t_d](t_xt_y)
   =n_d\,\delta_{x,y^{-1}}\,
                \mathbf1_{\{t_yp_d=t_y\}}.
\end{equation}
This proves P2, P3, and P5. Left multiplication preserves
the right unit. The nonzero coefficient of $t_d$ in
$t_{y^{-1}}t_y$ connects $y$ to $d$ in the left graph,
and $t_yt_d=n_dt_y$ gives the reverse connection.
Thus each original left cell contains exactly that
distinguished element, proving P13.

If $\gamma_{x,y,z}\ne0$, the product formula
\eqref{eq:original-leading} puts $x,y,z$ in a common
degree $A$. Moreover $h_{x,y,z^{-1}}\ne0$, so
$z^{-1}\leL y$. Since $a(z^{-1})=a(y)=A$, P9 gives
$y\simL z^{-1}$. Apply the same argument to the
two cyclic permutations supplied by P7. This proves
all three assertions of P8.
Finally $\tau_J(t_wt_{w^{-1}})=1$ shows that a
distinguished coordinate occurs in this product.
It is two-sided below both $w$ and $w^{-1}$ and has
the same degree. P11 gives $w\simLR w^{-1}$,
which is P14.
Together with Proposition~\ref{prop:descent}, this
completes the proof of Theorem~\ref{thm:transfer}.


\section{Finite parabolic attainment in affine types
\texorpdfstring{$B$ and $C$}{B and C}}
\label{sec:bc}

We prove the representation-theoretic input in every rank.
The middle simple weight is first normalized to one.
Write $b>0,c\geq0$ for the two endpoint weights of
$\widetilde C_n$, with $c=0$ used only for the passage to
$\widetilde B_n$. Put
\begin{equation}\label{eq:bc-centers}
 m=\frac{b+c}{2},\qquad d=\frac{b-c}{2}.
\end{equation}
For a positive middle weight $a$, divide $b,c$ and all real
exponents by $a$ in the formulas below and multiply the
resulting degrees by $a$.

\begin{theorem}\label{thm:bc-attainment}
Every specified irreducible tempered representation of
$\widetilde C_n$, with $b>0,c\geq0$, has a finite standard
parabolic constituent of degree equal to its Plancherel
family degree. The same assertion holds for
$\widetilde B_n$ with positive weights.
\end{theorem}

\subsection{Phases, actual scaling, and ordinary restrictions}

For a unitary phase $z=(z_1,\ldots,z_n)$, let
$n_\pm=\#\{i:z_i=\pm1\}$. Choose representatives $\zeta_j\ne\pm1$
of its remaining inversion orbits, and put
$r_j=\#\{i:z_i\in\{\zeta_j,\zeta_j^{-1}\}\}$.
Its Weyl stabilizer $W_z$ has the form
\[
 W_z=W(B_{n_+})\times W(B_{n_-})\times\prod_j\mathfrak S_{r_j}.
\]
The graded parameters on the two signed-permutation factors
are $m,d$, respectively; the other factors have type $A$.
One checks \eqref{eq:bc-centers} directly in the Bernstein
relation. In the parameters of \cite[Definition 1.1]{CK},
put $q=\exp(\eps)$, $q_0=-q^d$, $q_1=q^m$, $q_2=q$.
The endpoint numerator in that orientation is
\[
 (1+q_0q_1)-(q_0+q_1)z_i e^{\eps x_i}
       =-\eps(b+z_ic)+O(\eps^2),\qquad z_i=\pm1.
\]
The middle-root numerator has coefficient $-1$ in the same
orientation. Comparing these coefficients with the denominator
$e^{2\eps x_i}-1$ gives $(b+z_ic)/2$.
Throughout this section, $u$ denotes the parameter of the root
$2e_n$ in the type-$C$ graded presentation of
\cite[Definition 1.13]{CK}; the equivalent type-$B$ presentation
has short-root parameter $2u$.

Phase reduction preserves temperedness
\cite[Theorem 1.10 and Corollary 1.12]{CK}.
The real central direction of a type $A$ factor is zero.
A negative $d$ is changed to positive by the short-sign
automorphism, which exchanges the two finite colors.
For a prescribed irreducible tempered affine module $\pi$,
let $U$ be the actual tensor product of its irreducible
real-central graded factors. For a character $z$ of $X$, let
$\C_z$ be the one-dimensional $X$-module on which $x$ acts by $z(x)$.
The scaling theorem gives
an actual finite-dimensional group representation
\begin{equation}\label{eq:bc-mackey}
 \zeta^*(\pi)=
 \Ind_{X\rtimes W_z}^{X\rtimes W_0}
       \bigl(\C_z\otimes\Res_{W_z}U\bigr);
\end{equation}
see \cite[Theorem 2.3.1(d), Corollary 4.4.3]{Solleveld}.
This assertion concerns the full representation, although
the representation on the right can be reducible.
All positive numerical Hecke labels are allowed, including
the label one at $c=0$.

For a finite standard facet, the central primitive
idempotents vary continuously along scaling, including its
endpoint at the group algebra. Their ranks are integral
and constant. Thus \eqref{eq:bc-mackey} computes the actual
finite-parabolic multiplicities of $\pi$ in the Tits labeling.

The facet with blocks of sizes $k,n-k$ is
\[
 F_k=\{(p_k-wp_k,w):
        w\in W(B_k)\times W(B_{n-k})\},\qquad
 p_k=(\underbrace{\tfrac12,\ldots,\tfrac12}_{k},0,\ldots,0).
\]
Choose permutation representatives distributing each phase
packet between the two blocks. In the first block, a sign
change on a $-1$ phase coordinate contributes $-1$ through
the translation character. This is the left color exchange
on that negative-phase packet. For nonreal phases the
chosen intersections are permutation subgroups, with no
translation factor. These are actual Mackey summands of
\eqref{eq:bc-mackey}; it is enough to use these summands.

The prime $c$-function product gives the degree
$\mathscr A_{b,c}(R)$ in \eqref{bc:energy}, where $R$ is
the list of real Bernstein exponents. This follows by
pairing opposite roots: the pair with short size $u$
contributes $K_u(x)=(u-|x|)_+$ to the half-degree.
The nonreduced endpoint factors give the two terms with
$|m|,|d|$. Thus the degree is independent of the unitary
phase. Lemma~\ref{lem:finitecap}, whose proof only uses
positivity and finite Schur elements, gives the upper
bound for every finite constituent.

\subsection{Generic canonical finite types}

Consider a signed-permutation graded factor with positive
endpoint parameter $u\notin\frac12\Z$. Its discrete-series
real exponents are the boxes $u+j-i$ of a partition.
Its general real-central tempered data add balanced
Steinberg strings
\[
 R_k=((k-1)/2,(k-3)/2,\ldots,-(k-1)/2).
\]
On an open half-integer chamber the residual mass factors
are nonzero. The continuous discrete-series deformation
of \cite{OS}, and constant finite-idempotent ranks,
make the full finite character constant there.
For a repeated string size the signed-block mirror
calculation gives the entire signed-permutation
stabilizer as its reflection subgroup. The analytic
$R$-group is trivial; the full commutant theorem
\cite[Theorem 5.5]{DO} makes the corresponding generic
tempered induction irreducible. Its full finite character
is likewise constant throughout the chamber. This is
the classical mirror calculation described in
\cite[\S3.3.1 and Propositions 3.3.3, 3.3.4, 3.4.2]{Slooten}; it is used only away from the
half-integer parameters.

Every such chamber contains a geometric quarter
parameter. The ordinary generalized Springer
description there gives a canonical finite label
occurring with multiplicity one, and the full character
matrix is nonnegative unitriangular
\cite[Theorems 4.12, 4.15, Algorithm 4.14,
Claim E, Proposition 4.19]{CK}.
We describe the mixed partition/string rule explicitly,
so its use is not restricted to discrete series.

After the common full-sign twist, delete an extreme
row or column of the partition according to its largest
absolute box exponent. Interleave these with deletion
of the balanced strings in order of their radii.
A string of length $k$ at center $u$ contributes rows
of lengths
\begin{equation}\label{eq:string-capacity}
 C(k,u)=\max\!\left(0,\min\!\left(k,
       \left\lfloor\frac{k+1}{2}-u\right\rfloor\right)\right),
 \qquad k-C(k,u).
\end{equation}
To verify the string part at a quarter parameter, the
cuspidal $\mathfrak{sl}_2$ blocks in
\cite[\S2.13(e)]{LusztigCuspidalI} assign the four
weights $\pm(4r+1),\pm(4r-1)$ to a real exponent $r$.
Across $R_k$ these give two even Jordan blocks of size
$2k$. They have defect zero and do not change the
odd-deletion rule. For $u=h+\tfrac14$ the upper row is
$\lfloor k/2\rfloor-h$; for $u=h+\tfrac34$ it is
$\lceil k/2\rceil-h-1$, with clipping to $[0,k]$.
Both are \eqref{eq:string-capacity}. The real-central
tempered criterion \cite[Theorem 1.21]{LusztigCuspidalIII}
identifies the exponents with the middle element of
this $\mathfrak{sl}_2$ triple.

The cuspidal deletion causes no extra row. The surviving
cuspidal odd part is at most $4u-2$, whereas a nonempty
discrete-series remainder supplies an odd part at least
$4u+2$. Thus a cuspidal deletion occurs only when that
remainder is empty. If a string remains below it, then
$2k<4u-2$, so its clipped upper row is zero both at $u$
and at $u-1$. The deletion records a zero and leaves
every nonzero string row unchanged.
Between half-integers none of these comparisons or
capacities changes. Chamber constancy therefore proves
that this canonical finite label occurs for every
generic parameter; see also \cite[Corollary 4.20]{CK}. The identity
$C(k,-u)=k-C(k,u)$ off the walls supplies the
short-sign color exchange.

\subsection{Each prescribed constituent at a critical parameter}

\begin{lemma}\label{lem:positive-triangular}
Let $U,V$ be nonnegative integral square matrices on
the same finite label set, each unitriangular in some
simultaneous row and column ordering. If $U=TV$ with
$T$ nonnegative integral, then $T_{ii}=1$ for every $i$.
\end{lemma}
\begin{proof}
Use the ordering in which $U$ is upper triangular.
For $i>j$,
$0=U_{ij}=\sum_kT_{ik}V_{kj}\geq T_{ij}V_{jj}=T_{ij}$.
Thus $T$ is upper triangular in that ordering.
Simultaneous permutations preserve determinants;
$\det T=\det U/\det V=1$.
Its nonnegative integral diagonal entries multiply
to one, so each is one.
\end{proof}

At a positive half-integer $u$, the generalized Springer
description gives a canonical label for each
irreducible real-central tempered module. After the
same full-sign twist, the full character matrix $V$
is nonnegative and unitriangular: its own label
occurs once, another label on the same orbit does not
occur, and all remaining labels lie on strictly
larger orbit closures. The parameter normalization
and these support assertions are
\cite[Theorems 3.1, 3.5 and the proof of Theorem 4.12]{Kato}.

Choose an adjacent generic chamber, with full character
matrix $U$. Realize its modules in an affine algebra
at a fixed positive numerical base, with both endpoints
equal to the varying endpoint parameter. In an orthonormal
realization the simple generator matrices are
selfadjoint, with two uniformly bounded eigenvalues
bounded away from zero. A subsequence of the finite
matrix tuple converges. It is a unitary representation
at the critical parameter; Bernstein elements and
their inverses also converge. The tempered
inequalities and real center persist.
Complete reducibility gives a nonnegative integral
multiplicity matrix $T$, and constant finite-idempotent
ranks give $U=TV$.
Lemma~\ref{lem:positive-triangular} says that the
generic label $i$ has the \emph{specified} critical
module $i$ in its limit. Each central Bernstein element
is scalar in the generic module, so the limiting
central character of that module is exactly that of
the prescribed constituent.

The parameter zero is also included. In rank $r\geq2$
the graded algebra is
$\HH(D_r,1)\rtimes C_2$. Its extra sign-change reflection exchanges the two fork
reflections. The type-$D$ ordinary Springer matrix has the same
unitriangular property. The Springer correspondence is equivariant
for this fork involution, so a tempered module is fixed exactly
when its canonical finite label is fixed.
For two exchanged modules, induction gives one
extended simple and induces its canonical finite
label with multiplicity one. For a fixed module, rescale its intertwiner so that its square
is one. Its multiplicity-one canonical isotypic space then selects
one finite extension; twisting by the quotient sign
gives the other. All remaining finite types are
strictly later in the orbit order. Thus the resulting
type-$B$ matrix is again unitriangular with every
label, including the exchanged very-even pair.
In rank one the two real-central tempered simples of
$\C[x]\rtimes C_2$ have $x=0$ and the two one-dimensional
finite labels. Rank zero is immediate.
The lemma therefore applies at zero from the positive
side; the short-sign twist handles the negative side.

\subsection{The two-endpoint splitting lemma}

We normalize the middle parameter to one.  In this subsection the endpoint
parameters $b,c$ may be real: intermediate deletions can change their signs.
Use $m,d$ from \eqref{eq:bc-centers} and put
$K_u(x)=(u-|x|)_+$ for $u\geq0$.
For a finite list $R=(R_1,\ldots,R_N)$ define
\begin{equation}\label{bc:energy}
 \mathscr A_{b,c}(R)=\sum_{i<j}\bigl(K_1(R_i-R_j)+K_1(R_i+R_j)\bigr)
 +\sum_i\bigl(K_{|m|}(R_i)+K_{|d|}(R_i)\bigr).
\end{equation}
For partitions $\alpha,\beta$ with zero tails, set
\begin{equation}\label{bc:symbol}
 \begin{aligned}
 a_t(\alpha,\beta)&=n(\alpha)+n(\beta)\\
 &\quad+\sum_{i,j\geq1}\left(
 \min(\alpha_i-i+t,\beta_j-j)-\min(-i+t,-j)\right),\\
 n(\alpha)&=\sum_i(i-1)\alpha_i.
 \end{aligned}
\end{equation}
Only finitely many terms of the difference are nonzero.  For $t\geq0$
this is minus one half of the lowest exponent in the finite type-$B$
Schur element, by \cite[Theorem 3.2(2)]{CJ} with
$q=v^2$, $Q_0=v^{2t}$, and $Q_1=-1$. Consequently it is the highest
Schur half-degree of the full-sign twist of the indicated bipartition.  Formula \eqref{bc:symbol}
also defines $a_t$ for signed $t$, and directly gives
\[
 a_{-t}(\beta,\alpha)=a_t(\alpha,\beta).
\]

The input consists of two partitions $\lambda,\mu$, whose box exponents
are $m+j-i$ and $d+j-i$, together with an arbitrary finite list of balanced
strings
\[
 R_k=\left(\frac{k-1}{2},\frac{k-3}{2},\ldots,-\frac{k-1}{2}\right),
 \qquad k\geq1.
\]
Let $R$ be the concatenation of these exponent lists.  We first assume
\begin{equation}\label{bc:generic}
 b,c,b+c,b-c\notin\mathbb Z.
\end{equation}
At each step choose the largest among the following candidates:
for a nonempty partition of center $u$, width $w$, and height $h$,
the row candidate $u+w-1$ and the column candidate $h-1-u$;
for a string of length $k$, its radius $(k-1)/2$.
Delete the first row, the first column, or the entire string,
respectively. Thus the chosen candidate is the largest absolute
box exponent or string radius. Delete equal strings in any order.
Condition \eqref{bc:generic} excludes all ties
between a strip and a string and between strips in different partitions.

Call each deletion an event.  A strip has a pair of signs, in left-right
order,
\[
\begin{array}{c|cccc}
 \text{strip}&\lambda\text{ row}&\lambda\text{ column}&
                   \mu\text{ row}&\mu\text{ column}\\ \hline
 (s,t)&(+,+)&(-,-)&(-,+)&(+,-).
\end{array}
\]
After deleting a strip of signs $(s,t)$ replace $(c,b)$ by $(c-s,b-t)$.
Reindexing the surviving boxes leaves their exponents unchanged.  A
string leaves the parameters unchanged.  The genericity condition is
preserved by all these updates.

We allocate a strip of length $g$ as two entries, of lengths $x$ and
$g-x$, in its designated colors at the left and right endpoints.  At the
current parameters its standalone restrictions are
\begin{equation}\label{bc:stripbounds}
 x\geq\min(g,\max(0,\lceil-sc\rceil)),\qquad
 g-x\geq\min(g,\max(0,\lceil-tb\rceil)).
\end{equation}
For a string of length $k$, at its current centers put
\begin{equation}\label{bc:capacities}
 e=C(k,m),\quad f=k-e,\quad E=C(k,d),\quad F=k-E,
\end{equation}
where $C(k,u)$ is defined in \eqref{eq:string-capacity}.
Its left upper and lower entries are $x,y$ and its right upper and lower
entries are $e-x,f-y$, where
\begin{equation}\label{bc:stringbounds}
 0\leq x\leq e,\qquad0\leq y\leq f,\qquad x-y=e-E.
\end{equation}
Thus the four color-pair totals, in the order upper--upper,
lower--lower, lower--upper, upper--lower, are $e,f,E,F$.
In particular a string assigned to the negative
phase is accommodated by exchanging the two left colors.

Number events in deletion order.  At one endpoint of initial weight $u$
let $r(i,s)$ be the index, beginning at one, of the color-$s$ entry at
event $i$.  Include entries of length zero in this count; a string has
one entry of each color.  Write $z(i,s)$ for the entry length.  For
$i<j$ define
\begin{equation}\label{bc:shift}
 \delta((i,s),(j,t))=
 \begin{cases}
 0,&s=t,\\
 \left\lceil r(i,s)-r(j,t)-u(\mathbf1_{s=+}-\mathbf1_{t=+})\right\rceil,
       &s\ne t.
 \end{cases}
\end{equation}
The ordering conditions are
\begin{equation}\label{bc:ordering}
 z(i,s)\geq z(j,t)+\delta((i,s),(j,t))
 \qquad(i<j,\ z(j,t)>0).
\end{equation}
They say that entries of one color form a partition and that each new
symbol entry dominates all positive entries of the opposite color in
the remaining suffix.  Zero entries are harmless: after any zero in a
color all later entries of that color must be zero.

\begin{lemma}[Two-endpoint extension]\label{bc:extension}
Every allocation on a suffix of the deletion list satisfying
\eqref{bc:stripbounds}, \eqref{bc:stringbounds}, and
\eqref{bc:ordering} extends through the preceding event.  Consequently
there are endpoint bipartitions
$(\alpha_L,\beta_L)$ and $(\alpha_R,\beta_R)$ with total size $N$ and
\begin{equation}\label{bc:degreeequality}
 a_c(\alpha_L,\beta_L)+a_b(\alpha_R,\beta_R)
       =\mathscr A_{b,c}(R).
\end{equation}
The rows of each input phase's canonical deletion label are split
rowwise between the two endpoint labels, with the left color exchange
for the negative phase.
\end{lemma}

\begin{proof}
We prove the extension assertion first.  At an endpoint only the first
positive row of each color can give a strongest requirement on a new
entry.  Later rows are shorter, and their opposite-color shifts are
smaller.  Each of these first rows occurs no later than the first string,
since a string contributes both colors.  Thus if two retained
requirements come from different events, the earlier event is a strip.
At current endpoint weight $u$, a new color-$s$ strip entry is bounded
below by zero, the first same-color length, and the first opposite-color
length plus $\lceil-su\rceil$.  For a string entry the last shift is
$\lceil-su-1\rceil$.  These formulas follow by counting indices in
\eqref{bc:shift}; the string has also prepended an opposite-color entry.

We shall use the following elementary triangle inequality.  If $i<j<k$
and $k$ is the first entry after $i$ having its color, then
\begin{equation}\label{bc:triangle}
 \delta(i,k)\leq\delta(i,j)+\delta(j,k).
\end{equation}
If two successive signs agree, the needed index comparison is immediate.
In the alternating case $i,k$ have the same color and consecutive indices.
Because $u$ is nonintegral, the two opposite-color ceilings sum to
$r(i,s)-r(k,s)+1=0$.  This proves \eqref{bc:triangle} also in that case.

Independent changes of endpoint signs, accompanied by exchanges of the
corresponding endpoint colors, preserve all constraints.  To see this
on the input data, let the sign changes be $l,r\in\{\pm1\}$ on the left
and right.  Multiply phase labels by $lr$, transpose both residual
partitions if $r=-1$, and multiply all box exponents by $r$.  The four
signed centers $(tb+sc)/2$ and the four capacities are permuted.  Exchanging
the endpoints and transposing $\mu$ is another symmetry.  We can therefore
treat a current strip as a row of $\lambda$ of signs $(+,+)$; and, for a
current string, it is enough to prove the upper-upper capacity inequality.

\smallskip\noindent\emph{A current strip.}
Let its length be $g$, let $h$ be the height of $\lambda$, and write
$K=\lceil-c\rceil$, $J=\lceil-b\rceil$.  Its radius is
$M=m+g-1$.  The bound on the lower-left exponent of $\lambda$ gives
$h\leq g+\lfloor b+c\rfloor$.  The width and height of $\mu$, if
nonempty, are at most $g-K$ and $g-J$.  Accordingly, later strips of
signs $(+,+),(-,+),(+,-),(-,-)$ have lengths at most
\[
 g,\quad g-K,\quad g-J,\quad g+\lfloor b+c\rfloor-1,
\]
and the sums of their shifts from the current left and right entries
are at most $0,K,J,K+J$.  In every case length plus both shifts is at
most $g$, since
$\lfloor b+c\rfloor-\lfloor b\rfloor-\lfloor c\rfloor\leq1$.

Take a positive tail requirement at each endpoint.  If their source events
differ, suppose the first is on the left, at a strip $j$.  Applying
\eqref{bc:ordering} at the right endpoint and then
\eqref{bc:triangle} bounds the right requirement by the right row of
$j$ plus its shift from the current event.  The sum is therefore bounded
by the length of $j$ plus its two shifts, hence by $g$.  The same reasoning
works with left and right exchanged, or when both requirements come from
one strip.

If both arise from a string of size $k'$ with selected colors $(s,t)$,
all intervening strips have signs $(-s,-t)$.  Let $p$ be their number and
let $M'=(k'-1)/2<M$.  The selected capacity is the clipping to $[0,k']$
of the floor of
\[
 M'+1-\frac{tb+sc}{2}+\frac{s+t}{2}-p.
\]
In the four sign cases this floor is at most, respectively,
\[
 g-p,\quad g-K-p,\quad g-J-p,
                 \quad g+\lfloor b+c\rfloor-1-p.
\]
The selected capacity is positive, so clipping cannot increase these
bounds.  Adding the opposite-color shifts again bounds the sum by $g$.

We must also compare tail requirements with the standalone bound at the
other endpoint.  Every retained right requirement $B$ satisfies
\begin{equation}\label{bc:unary}
 B\leq g-\max(0,K).
\end{equation}
Here are the complete strip cases.  If the right sign of the source is
$+$, count preceding strips of signs $(-,-),(+,-)$ by $p,q$; its current
left weight is $c-1+p-q$.  If the right sign is $-$, count preceding
$(+,+),(-,+)$ strips by $p,q$; its left weight is $c-1-p+q$, and its right
shift is $J$.  The source lengths, lower bounds for the companion left
row, and the resulting two bounds for $B$ are
\[
\begin{array}{c|c|c|cc}
 \text{source}&\text{length bound}&\text{left companion bound}
                         &\multicolumn{2}{c}{\text{bounds for }B}\\ \hline
 (+,+)&g-p&K+1-p+q&g-p&g-K-1-q\\
 (-,+)&g-K-q&-K+p-q&g-K-q&g-p\\
 (+,-)&g-J-q&K+1+p-q&g-q&g-K-1-p\\
 (-,-)&h-1-p&-K-p+q&g-K-p&g-q.
\end{array}
\]
For the last line use $h-1+K+J\leq g$.  A negative companion bound
causes no difficulty.  Clipping at the full strip length would force
the retained right row to be zero, which has been excluded.  If $K\geq0$
one displayed bound is at most $g-K$; if $K\leq0$ one is at most $g$.
This proves \eqref{bc:unary} in all four cases.

For a string source with right upper row, use the same counts $p,q$ for
$(-,-),(+,-)$ strips.  Its centers are $m-1+p,d+q$, so the row is bounded
by both $C(k',m-1+p)$ and $C(k',d+q)$.  Since $M'<M$, the corresponding
unclipped floors are at most $g-p,g-K-q$.  For a right lower row, count
$(+,+),(-,+)$ strips.  The centers are $m-1-p,d-q$ and the relevant
capacities are $C(k',-m+1+p)$ and $C(k',-d+q)$.  Their floors are at most
$g+\lfloor b+c\rfloor-1-p,g-J-q$.  Adding the right shift $J$ gives
bounds $g-K-p,g-q$.  These rows are positive, so clipping only decreases
the floors.  Equation \eqref{bc:unary} follows again.  Endpoint exchange
gives the corresponding left bound.

Finally the two standalone bounds are compatible.  If $K,J>0$, the
inequalities $h\geq1$ and $h-1+K+J\leq g$ give $K+J\leq g$.
If one is nonpositive its standalone bound is zero, and the other is
at most $g$ by clipping.  The unary estimates handle every pair with one
tail and one standalone bound, and the preceding two-target argument
handles every pair of tail bounds.  Their maxima are thus two
nonnegative integers with sum at most $g$, and give the required split.

\smallskip\noindent\emph{A current string.}
Let its length be $k$, and retain the notation $e,f,E,F$ from
\eqref{bc:capacities}.  Let $l_+,l_-,r_+,r_-$ be the nonnegative integer
requirements supplied by the suffix.  Under $x-y=e-E$, the feasible
integers $x$ are precisely those in
\[
 \left[\max(l_+,l_-+e-E),\
       \min(e-r_+,f-r_-+e-E)\right].
\]
The interval is nonempty exactly when
\begin{equation}\label{bc:fourcuts}
 l_++r_+\leq e,\quad l_-+r_-\leq f,\quad
 l_-+r_+\leq E,\quad l_++r_-\leq F.
\end{equation}
The endpoint sign symmetries reduce these four inequalities to the first.

Suppose first that $0<e<k$.  Since the string has largest radius, the
width and height of $\lambda$ are bounded by $e,f$, and those of $\mu$
by $E,F$.  Indeed, for a nonempty partition of center $u$, its first
box bounds $|u|$ by $(k-1)/2$, and its two extreme boxes give the
unclipped width and height bounds
$\lfloor(k+1)/2-u\rfloor,\lfloor(k+1)/2+u\rfloor$; these are already
in $[0,k]$.  Empty partitions satisfy the clipped bounds as well.
Writing
\[
 E'=\left\lfloor\frac{k+1}{2}-d\right\rfloor,
 \quad F'=\left\lfloor\frac{k+1}{2}+d\right\rfloor,
 \quad K=\lceil-c\rceil,\quad J=\lceil-b\rceil,
\]
we have
\[
 e-E'\in\{K-1,K\},\qquad
 e-F'\in\{J-1,J\},\qquad E'+F'=k.
\]
Thus $E+K-1\leq e$ if $E>0$, $F+J-1\leq e$ if $F>0$, and
$f+K+J-2\leq e$.  The four strip lengths are at most $e,E,F,f$ and
their two shifts at most $0,K-1,J-1,K+J-2$.  Hence their sum is at
most $e$.  Two positive retained requirements coming from different
events, or from the same strip, are now handled by the preceding
triangle-inequality argument.  If both come from a later string, every
intervening strip has both colors opposite to the selected colors.
Its selected signed center has therefore increased by the number of
those strips, while its length has weakly decreased.  The function
$C(k,u)$ increases with $k$ and decreases with $u$; the same inequalities
give a total at most $e$.

A single retained left requirement is also at most
$e$, even when the right requirement vanishes.  For a left upper source,
count preceding $(-,+),(-,-)$ strips by $p,q$.  Its centers are
$m+q,d-p$, and its right endpoint weight is $b-p+q$.  A $(+,+)$ strip
has length at most $e-q$.  A $(+,-)$ strip has length at most $F-p$,
but its positive left row forces a right companion at least
$\lceil b-p+q\rceil=1-J-p+q$, leaving at most $F+J-1-q\leq e$.
A string upper row is bounded by $C(k',m+q)\leq e$.  For a left lower
source, count $(+,+),(+,-)$ strips by $p,q$; the centers are
$m-p,d+q$, with left shift $K-1$.  A $(-,+)$ strip gives at most
$E-q+K-1\leq e$.  A $(-,-)$ strip has length at most $f-p$ and a
right companion at least $1-J-p+q$, giving
$f+K+J-2-q\leq e$.  A string lower row is bounded by
$C(k',d+q)+K-1\leq E+K-1\leq e$.  Endpoint exchange proves the
right version.  This completes the first cut when $0<e<k$.

If $e=0$, then $m>(k-1)/2$ and $\lambda$ is empty.  Its center remains
fixed during all later deletions.  A later row of $\mu$, of length $g$
at center $d'$, satisfies $d'+g-1\leq(k-1)/2<m$.  Its standalone left
lower bound is therefore $g$, forcing its right upper row to vanish.
A later column similarly has zero left upper row; a later string has
zero upper-upper capacity.  A first positive left lower row can only be
preceded by columns of $\mu$.  After $q$ such columns its center is
$d+q$ and its length is at most $\lceil c\rceil-q$, for strips by the
radius bound and for strings by the unclipped capacity.  Its requirement
on the current upper row is at most
$\lceil c\rceil+\lceil-c-1\rceil=0$.  The right upper requirement is
zero by endpoint exchange.  Hence $l_++r_+=0=e$.

If $e=k$, simultaneous sign and color reversal gives that $\lambda$ is
empty and every lower tail row vanishes.  The first positive left upper
row can only be preceded by rows of $\mu$.  After $p$ such rows a column
source has length at most $F-p$; a string source has length at most
$C(k',-d+p)\leq F$, since its right lower row is zero.  Thus
$l_+\leq F$, and endpoint exchange gives $r_+\leq E$.  Their sum is at
most $F+E=k$.  This exhausts the clipped cases and proves all four cuts.

\smallskip\noindent\emph{The degree equality.}
Construct the allocation backwards from the empty suffix.  Conditions
\eqref{bc:ordering} give the endpoint partitions and the dominance
conditions for the following recursions.
If an upper row of length $x$ is prepended to $(\alpha,\beta)$ and
\[
 x\geq\alpha_1,\qquad x+t-1\geq\beta_j-j
                   \quad\text{whenever }\beta_j>0,
\]
then direct telescoping in \eqref{bc:symbol} gives
\begin{equation}\label{bc:rowrecursion}
 a_t((x,\alpha),\beta)
 =a_{t-1}(\alpha,\beta)+|\alpha|+|\beta|
                      +\sum_{j=0}^{x-1}(-t-j)_+.
\end{equation}
The same formula applies with $x=0$ under its stated inequalities.
For a current $(+,+)$ strip of length $g$, the largest-radius condition
and the identity
\[
 H(m-t)+H(m+t)+K_{|m|}(t)-K_{|m-1|}(t)=1,
 \qquad H(x)=(1-x)_+-(-x)_+,
\]
show that deleting the strip lowers the root degree by the length of
the remaining list plus
$\sum_{j=0}^{g-1}((-b-j)_++(-c-j)_+)$.  One way to verify the identity
is to use
$(x-t)_++(x+t)_+=x+\max(|x|,|t|)$; it is valid for every real $m,t$.
For the standalone contribution write $r_j=m+j$ and
$\Psi(u)=\sum_{j\geq0}(u-j)_+$.  Difference-root contributions vanish,
and
\[
 (-r_j-d)_++(-r_j+d)_+=K_{|d|}(r_j)+2(-r_j)_+.
\]
For $m\geq0$ the remaining sum-root and $|m|$-potential terms are zero.
For $m=-t<0$, the radius hypothesis gives $g-1\geq2t$.  The
$|m|$-potential is $\Psi(2t)-2\Psi(t)$.  If $t=h+\theta$, with
$h\in\mathbb Z_{\geq0}$ and $0\leq\theta<1$, the sum-root terms are
$h+2\theta$ for $\theta\leq1/2$ and $h+1$ for $\theta\geq1/2$:
only pairs $j<l$ with $j+l=\lfloor2t\rfloor$ or
$\lfloor2t\rfloor+1$ contribute, and there are
$\lfloor(q+1)/2\rfloor$ pairs with sum $q$.  This is
$4\Psi(t)-\Psi(2t)$.  The two terms therefore sum to $2\Psi(t)$, as
required.  Since $r_j+d=b+j$ and $r_j-d=c+j$, the stated standalone
formula follows.
The two standalone bounds \eqref{bc:stripbounds} retain exactly all
positive terms of those progression sums after splitting $g$.
Thus \eqref{bc:rowrecursion} gives precisely the same change at the
endpoints.  Sign and color symmetries handle the other three strips.

For a string, every allocation \eqref{bc:stringbounds} satisfies
\begin{equation}\label{bc:stringdegree}
 a_c((x),(y))+a_b((e-x),(f-y))
 =\left\lfloor\frac{k}{2}\right\rfloor
        +\sum_{r\in R_k}\bigl(K_{|m|}(r)+K_{|d|}(r)\bigr).
\end{equation}
Here zero parts are omitted.  An elementary verification is as follows.
By the sign and endpoint symmetries take $b\geq c\geq0$, so
$0\leq e\leq E\leq\lfloor k/2\rfloor$.  Put
$P(u)=\{u\}(1-\{u\})$, where $\{u\}=u-\lfloor u\rfloor$.
For $t\geq0$ and $0\leq z\leq w$,
\[
 a_t((z),(w))=z+\Psi(t)-\Psi(t-w-1)-(t-w+z)_+.
\]
Use $2\Psi(u)=u^2+u+P(u)$ for $u\geq-1$, and
\[
 \tfrac12\bigl(P(U+V)+P(U-V)\bigr)
       =\max(|U|,|V|)-U^2-V^2\quad(|U|,|V|\leq\tfrac12).
\]
With $M=m+e-k/2$ and $D=d+E-k/2$, if $e>0$ then
$|M|,|D|<1/2$.  The two $\Psi(t-w-1)$ terms vanish, and the sum reduces to
\[
 e+\Psi(b)+\Psi(c)-(M+D)_+-(M-D)_+
       =k/2+m^2-M^2+d^2-D^2.
\]
If $e=0<E$, the allocation is $x=0,y=E$, and the sum is
\[
 \Psi(c)+\Psi(b)-\Psi(M-D)-\Psi(M+D)
       =k/2+m^2-M^2+d^2-D^2.
\]
Here $M>-1/2$, $|D|<1/2$, $c=M-D+E$, and $b=M+D+k-E$;
periodicity of $P$ proves the equality.  If $e=E=0$, the sum is
$\Psi(b)-\Psi(b-k)=kb-k(k-1)/2$.  To check the root side directly,
let $\epsilon$ be the parity of $k$.  For $u\geq(k-1)/2$,
\[
 \sum_{r\in R_k}K_u(r)=ku-(k^2-\epsilon)/4.
\]
For $0\leq u\leq(k+1)/2$ the same sum is
$(2j+1)u-j(j+1)$ when $k$ is odd and $j=\lfloor u\rfloor$, and
$2ju-j^2$ when $k$ is even and $j=\lfloor u+1/2\rfloor$.
These formulas follow by pairing entries $r,-r$; a missing term at the
upper endpoint has coefficient zero.  Substitution gives precisely the
three displayed expressions.  This proves \eqref{bc:stringdegree},
including both clipped cases.

The difference-root terms within a balanced string vanish, and its
distinct opposite pairs supply $\lfloor k/2\rfloor$ sum-root terms.
Against each remaining exponent, its two root sums are both one, because
that exponent and its negative lie between the extreme string entries.
The total cross increment is therefore twice the remaining length.
On an endpoint, prepending both colors increases each within-color sum
and the new cross sums in \eqref{bc:symbol} by the sizes of the appropriate
tails; the two endpoints give exactly twice that remaining length.
Equation \eqref{bc:stringdegree} supplies the standalone contribution.
Starting from the empty list proves \eqref{bc:degreeequality}.

Finally, in the $+1$ phase the allocated upper and lower rows add rowwise
to its canonical deletion label.  In the $-1$ phase the left color
exchange changes the row totals to $E,F$, which are precisely its
canonical row totals.  This proves the last assertion.
\end{proof}


\subsection{Occurrence and passage to every wall}

Apply Lemma~\ref{bc:extension} to the two signed phase
partitions and all balanced strings of the prescribed
generic tempered module. The allocated rows in each
phase add rowwise to its canonical bipartition, with
the left color exchange in the negative phase.
The rowwise-sum Littlewood--Richardson coefficient
is one. A type-$A$ Steinberg string becomes trivial
after the full-sign twist, and each allocated
two-row bipartition contains the required trivial
symmetric-group type. At an endpoint, sorted union
of the allocated rows is a Littlewood--Richardson
constituent, by transposing the Cartan constituent.
The ordering inequalities in the lemma make these
precisely the constructed endpoint partitions.
The Mackey summands of \eqref{eq:bc-mackey} therefore
place the corresponding finite type in the actual
affine representation.

The highest finite Schur half-degree of that type is
the left side of \eqref{bc:degreeequality}, since the
canonical finite labels were full-sign twisted.
The right side is the family degree. This proves
attainment at generic parameters.

For $b,c>0$, perturb the two centers independently
inside $m>|d|$, avoiding the integer hyperplanes
$b,c,b+c,b-c\in\Z$. At a critical center fix the
canonical label of the specified target factor
and use Lemma~\ref{lem:positive-triangular} to choose
that same label in an adjacent chamber. At zero use
the type-$D$ extension argument. For fixed rank there
are only finitely many endpoint labels and branching
choices; pass to a subsequence making them constant.
The canonical finite label occurs in the prescribed
target itself, so the same Littlewood--Richardson
construction gives actual occurrence there.
Both the charged-symbol degree and the root energy
are continuous. Equality of degrees therefore passes
to the wall.

At $c=0$ and critical $b/2$, choose
$b_\eps=b+\eps/2$, $c_\eps=\eps$. Then
$m_\eps=b/2+3\eps/4$ and $d_\eps=b/2-\eps/4$,
so the two prescribed factors are approached from
the required opposite chambers. When $b/2$ is
noncritical both remain in its chamber. Finite
restrictions stay semisimple at the label-one
endpoint. This proves the $\widetilde C_n$
assertion of Theorem~\ref{thm:bc-attainment}.

\subsection{The zero endpoint and affine \texorpdfstring{$B$}{B}}

Let $U$ be the zero-weight endpoint generator of
$\widetilde C_n$ and write $s_1$ for its neighbor.
The positive fork generators
$t_0=Us_1U$, $t_i=s_i$ give the affine $B_n$
system, and
\begin{equation}\label{eq:zeroC}
 \HH_C^0=\HH_B\rtimes\langle U\rangle,\qquad U^2=1.
\end{equation}
This is an identification in the standard bases.
One direct verification uses galleries: a reduced
$B$ gallery crosses each positive-weight $B$
wall once; expanding a fork letter adds only the
zero-weight $C$ walls. Coxeter deletion in its
$C$ expression can therefore remove only pairs
of zero-weight letters. The quadratic relation
for such a letter is $N_U^2=1$, so deletion
preserves the standard element. Products and
the coefficient-of-identity trace are the
ones in \eqref{eq:zeroC}.

Let $\rho$ be a prescribed irreducible tempered
$\HH_B$-module. Choose an irreducible module $\pi$
above it in \eqref{eq:zeroC}. Induction and
restriction across this finite crossed product
preserve temperedness. The restriction of $\pi$
is either $\rho$ or $\rho\oplus\gamma\rho$,
where $\gamma$ interchanges the fork nodes.
The Bernstein lattice for $B$ is the even-sum
sublattice of $\Z^n$. Its central invariant
algebra is contained in the larger center,
and the two lifts of a torus character differ
by simultaneous sign. Their real exponents
are identical. The endpoint identity
\[
 K_b(2r)=2K_{b/2}(r)
\]
gives identical family degrees in $B$ and
zero-endpoint $C$.

Intersect an attaining $C$ facet with $B$.
For block size $k=0$ this is a fork facet;
for $k=1$ it is $B_{n-1}$; for $k\geq2$ it is
the standard $D_k\times B_{n-k}$ facet. For $k=0$ the finite
algebra is unchanged, so the Schur elements agree directly.
For $k\geq1$ the $C$-facet algebra is the index-two extension
of its intersection with $B$. For a simple finite type $\sigma$
above a constituent $\eta$, finite Clifford theory and the
restricted trace give
\begin{equation}\label{eq:clifford-schur}
 s_\sigma=
 \begin{cases}
 s_\eta,&\eta\not\simeq\gamma\eta,\\
 2s_\eta,&\eta\simeq\gamma\eta .
 \end{cases}
\end{equation}
In the second case the two extensions have
equal Schur elements because the quotient-sign
automorphism preserves the trace. In both
cases the degree is unchanged.
An attaining constituent lies in $\rho$ or
$\gamma\rho$. In the latter case conjugate
its type and its finite subgroup by $\gamma$.
This preserves the standard facet, or sends
one fork facet to the other, and puts the
attaining type in the prescribed $\rho$.
This proves Theorem~\ref{thm:bc-attainment}.
The fork argument is used for $n\geq3$;
the rank-two overlap is $\widetilde C_2$,
and rank one is infinite dihedral.

\subsection{The finite input and the affine conclusion}

The finite-type assertion used here is the following
precise input from \cite[Theorem 4.1]{TangBC}:
the original P1--P15 hold for $B_r$ for every
$r\geq1$ and every positive integer weight, with
the independent-parameter interpretation of P15.
Finite $A$ and $D$ factors are equal-parameter
cases of \cite[\S15]{Lusztig}. Every proper
standard parabolic of affine $C$ is a product
of finite $A/B$ factors; in affine $B$, finite
$D$ factors can also occur. Tensor products
give their finite properties.

Thus all finite hypotheses of
Theorem~\ref{thm:transfer} hold for these
affine types. Theorem~\ref{thm:bc-attainment}
supplies its remaining hypothesis and proves
P1--P15 for positive integer weights in
$\widetilde B_n$ and $\widetilde C_n$.


\section{Tempered attainment in affine type \texorpdfstring{$F_4$}{F4}}
\label{sec:f4}

Number the affine simple generators by $0,1,2,3,4$, with
\[
 m_{01}=m_{12}=m_{34}=3,\qquad m_{23}=4,
\]
and all other off-diagonal Coxeter exponents equal to $2$.
Thus
\[
 L(s_0)=L(s_1)=L(s_2)=b,\qquad L(s_3)=L(s_4)=a,\qquad a,b>0.
\]
Let $J_i=S\setminus\{s_i\}$, $0\leq i\leq4$. The subgroups $W_{J_i}$
are the five maximal finite standard parabolics. Throughout this section the
parameters may lie on any fixed positive real ray; the
integer-weight hypothesis enters the integral transfer theorem.

\begin{theorem}\label{thm:f4attainment}
Every irreducible tempered representation of the affine $F_4$
Hecke algebra contains, on restriction to some $\HH_{J_i}$, a
simple finite type $\sigma$ satisfying
\[
 A_{J_i}(\sigma)=A_\alpha,
\]
where $\alpha$ is any tempered inducing family containing the
representation. This holds at all positive parameter values and
for each constituent at a reducibility point.
\end{theorem}

We prove the theorem by reducing a specified irreducible
representation to one with a nonzero elliptic character in its
phase centralizer. The required separation of this character
from finite types of smaller degree is the exact finite
calculation in Section~\ref{sec:certificates}.

\subsection{Root coordinates and the spectral degree}

Let $e_1,\ldots,e_4$ be the standard orthonormal basis of $\R^4$.
Use the following simple roots for the reduced Bernstein root system:
\[
 \alpha_1=e_2-e_3,\quad \alpha_2=e_3-e_4,\quad
 \alpha_3=e_4,\quad
 \alpha_4=\tfrac12(e_1-e_2-e_3-e_4).
\]
The roots are
\[
 R_0=\{\pm e_i\}\ \cup\
      \{\pm e_i\pm e_j:i<j\}\ \cup\
      \{\tfrac12(\pm e_1\pm e_2\pm e_3\pm e_4)\}.
\]
All $16$ choices of signs occur in the last set. This is the
root convention of the residual tables in \cite{CO}.
Its long-root parameter is $a$ and its short-root parameter is
$b$. The relation with the displayed affine Coxeter numbering is
duality followed by reversal of the four finite nodes.
We denote the corresponding root parameter by $k_\alpha$.
Write a central character in the form
\[
 W_0(sv^{2\lambda}),\qquad s\text{ unitary},\quad\lambda\text{ real},
\]
where $\alpha(v^{2\lambda})=v^{2\lambda(\alpha)}$.

\begin{lemma}\label{lem:f4energy}
The spectral degree of every tempered inducing family with real
central exponent $\lambda$ is
\begin{equation}\label{eq:f4energy}
 A(\lambda)=\sum_{\alpha\in R_0^+}
                    \max\{k_\alpha-\abs{\lambda(\alpha)},0\}.
\end{equation}
In particular it depends only on the real Weyl orbit, and is
unchanged by varying the unitary phase.
\end{lemma}
\begin{proof}
For this reduced root datum the rank-one factor is
\[
 c_\alpha(t)=
 \frac{1-v^{-2k_\alpha}\alpha(t)^{-1}}
      {1-\alpha(t)^{-1}}.
\]
For induction from a discrete series of a Levi $P$, the relative
Plancherel product has the prefactor
$v^{-2(L(w_0)-L(w_P))}$. Multiplying by the actual Levi
formal-degree product gives the full root product with prefactor
$v^{-2L(w_0)}$; see \cite[Proposition 3.27 and
Theorems 4.43 and 5.6]{Opdam} and
\cite[(40), Theorem 4.6 and (62)]{OS}.
The residual scalar is constant along the ray, and the finite
association factor is positive and independent of $v$. Identically zero residual factors are removed before
evaluating the product.

Put $x=\lambda(\alpha)$. At a generic unitary point the pair
$\alpha,-\alpha$, including its share of the prefactor, has
degree
\[
 -2k_\alpha+2|x|
 -\max\{-2k_\alpha-2x,0\}
 -\max\{-2k_\alpha+2x,0\}
 =-2\max\{k_\alpha-|x|,0\}.
\]
An identically zero numerator has $x=0$; an identically zero
denominator has $x=\pm k_\alpha$.
Each identically vanishing binomial has exponent zero in the
corresponding numerator or denominator. Removing that factor
therefore changes none of the degree contributions displayed
above. Summing proves \eqref{eq:f4energy}.
The normalized density has a nonzero positive leading
coefficient on a regular compact subset of positive measure.
This calculation uses the measure of the entire inducing
family, and therefore remains valid when a particular point of
that family is reducible.
\end{proof}

By Lemma~\ref{lem:finitecap}, every finite type occurring in a
tempered constituent with real exponent $\lambda$ satisfies
\begin{equation}\label{eq:f4cap}
 A_{J_i}(\sigma)\leq A(\lambda).
\end{equation}
This includes the facets containing the affine generator.

\subsection{Compact phases and actual finite restrictions}

For a compact phase $s$ put
\[
 R_s=\{\alpha\in R_0:\alpha(s)=1\},\qquad W_s=\operatorname{Stab}_{W_0}(s).
\]
In $F_4$ the root and weight lattices agree. The semisimple
centralizers are connected, so $W_s=W(R_s)$. This equality can
also be checked directly in the root model just given, for all
faces of the phase alcove, as in Section~\ref{sec:certificates}.
The highest long root is
\[
 \theta=2\alpha_1+3\alpha_2+4\alpha_3+2\alpha_4.
\]
The proper subsets of $\{-\theta,\alpha_1,\alpha_2,\alpha_3,\alpha_4\}$
describe the $31$ open faces of the compact phase alcove.
The full-rank possibilities are
\begin{equation}\label{eq:f4phasetypes}
 F_4,\quad B_4,\quad C_3\times A_1,\quad
 A_2\times A_2,\quad A_3\times A_1.
\end{equation}
Every other phase subsystem has rank at most three.

The phase alcove and the affine Coxeter alcove have different
roles. In the present Bernstein coordinates the translation
part of the actual affine generator uses the highest short
root, whose coordinates are $(1,2,3,2)$. The long-root marks
$(2,3,4,2)$ classify phases. Both are retained in the finite
Mackey calculation below.

Let $V$ be an ordinary $W_s$-module. Its associated affine
group representation is
\begin{equation}\label{eq:f4mackey}
 \mathcal M(s,V)=
 \Ind_{X\rtimes W_s}^{X\rtimes W_0}(\C_s\otimes V).
\end{equation}
For a fixed open phase face and a fixed $V$, the multiplicity
of each irreducible type of any finite facet in
$\mathcal M(s,V)$ is constant as $s$ varies in that face.
Indeed its character matrices vary continuously, while each
finite multiplicity is an integer. The face is connected.
Thus it suffices to compute these multiplicities at one exact
rational interior point of each face.

The use of \eqref{eq:f4mackey} is at the level of actual
representations. For a tempered affine module, the analytic
scaling theorem identifies the representation at scaling
parameter zero with \eqref{eq:f4mackey}, where $V$ is the actual
ordinary restriction of the graded module obtained by phase
reduction \cite[Theorem 2.3.1(d) and Corollary 4.4.3]{Solleveld}.
Finite Hecke central idempotents vary continuously throughout
this scaling, including the zero endpoint. Their ranks are
constant. Consequently every finite facet character, with
its nonnegative multiplicities, is preserved.

\subsection{Temperedness under local phase reduction}

Fix a numerical value $v_0>1$. The analytic versions of the
first and second reduction theorems give a matrix algebra
equivalence on a neighborhood of $W_0sv_0^{2\lambda}$,
followed by a logarithmic equivalence with the graded Hecke
algebra of $R_s$ \cite[Theorems 2.1.2 and 2.1.4]{Solleveld}.
Put $c_0=2\log v_0$. The logarithmic algebra initially has
parameters $c_0k_\alpha$ and central character $W_s(c_0\lambda)$.
Divide the polynomial action by $c_0$ to obtain the normalized
algebra $\HH_s=\HH(R_s,k|_{R_s})$ with central character $W_s\lambda$.
Explicitly, for $E_s=\R R_s$, this algebra is generated by
$\C[W_s]$ and $S(E_s\otimes\C)$, with cross-relations
\[
 x s_\alpha-s_\alpha s_\alpha(x)
       =k_\alpha\langle x,\alpha^\vee\rangle
 \qquad(x\in E_s\otimes\C).
\]
We use the Euclidean pairing to identify dual spaces and specialize
the polynomial algebra on $E_s^\perp$ at zero. All graded parameters
and centers below refer to this normalization. The reduction
isomorphisms are defined on neighborhoods and therefore carry
analytic families of finite-dimensional modules.

\begin{lemma}\label{lem:f4firsttempered}
The graded module obtained from a tempered affine module by
phase reduction is tempered for $R_s$. Its real central
component perpendicular to $\R R_s$ is zero.
\end{lemma}
\begin{proof}
Let $R_s^+=R_s\cap R_0^+$ and consider its dominant chamber
$\mathscr C_s$, retaining both directions of its central subspace.
It is convex and contains the ambient dominant chamber.
The ambient chambers contained in $\mathscr C_s$ are connected by
galleries in $\mathscr C_s$. All walls crossed in such a gallery
belong to roots outside $R_s$.

Take a generalized weight $s\exp\mu$, with $\mu$ real, in the
first-reduction corner. At a wall belonging to $\beta\notin R_s$ one has
$\beta(s)\ne1$. The rank-one normalized intertwiner and its
inverse are regular and invertible on that generalized
weight space: in this reduced positive-parameter datum the
possible zeros and poles have positive real root value.
Following the gallery supplies all the Weyl-translated
weights required by those ambient chambers. Temperedness
of the original module therefore gives
$\langle\mu,x\rangle\leq0$ for every $x$ in their union,
hence for every $x\in\mathscr C_s$ by continuity. The polar of
$\mathscr C_s$ is the negative cone generated by its positive
coroots. This is the graded tempered criterion, and
both directions in every central line force the central component to
vanish.
\end{proof}

\begin{lemma}\label{lem:f4fixedabsolute}
At fixed numerical Hecke parameters, let $M_t$ be an analytic
finite-dimensional family whose central character is
$W_0(s_t c)$, where $s_t$ is unitary and $c$ is fixed positive
real. Then the multiplicity of every absolute generalized
Bernstein weight is locally constant. Temperedness and all
finite parabolic multiplicities are locally constant.
\end{lemma}
\begin{proof}
The Bernstein algebra is finite over its invariant center,
so all generalized weights belong to $W_0(s_t c)$.
Their absolute characters lie in the fixed finite set
$W_0c$. Choose an integral character $x$ separating these
positive characters. The eigenvalues of $M_t(\theta_x)$
then lie on finitely many distinct fixed circles.
Riesz projections onto disjoint annuli around these circles
vary analytically and have constant rank. These are exactly
the sums of generalized joint weight spaces with a specified
absolute character. This argument permits nilpotent parts.
The tempered inequalities depend only on those absolute
weights. For a finite parabolic, use instead its primitive
central idempotents, whose ranks are again continuous
integers.
\end{proof}

An analytic graded family whose central characters stay in
the reduction neighborhood extends to the analytic
localization by functional calculus on its generalized
weight spaces. The inverse matrix algebra equivalence
therefore gives an actual affine family.
Lemma~\ref{lem:f4fixedabsolute} proves temperedness of this family
from its absolute Bernstein weights. Positive-ray scaling then
applies to each fiber. The reduction neighborhood is chosen at
the fixed numerical value $v_0$.

\subsection{Preserving a prescribed irreducible constituent}

Work in the normalized essential algebra $\HH_s$. A real-central
tempered irreducible is a constituent of induction from
$\xi=(P,\delta,0)$, where $P$ is a subset of the chosen simple roots
of $R_s$ and $\delta$ is a discrete series of its semisimple graded
Levi quotient. Put
\[
 V=E_s\cap(\R P)^\perp.
\]
Write $\lambda_\delta$ for the real central exponent of $\delta$ and
$I(P,\delta,i\nu)$ for normalized graded parabolic induction with
real parameter $\nu\in V$. A graded discrete series has real center,
and $W_s(\lambda_\delta+i\nu)$ is real only when $\nu=0$
\cite[Theorems 7.2 and 7.5]{SolleveldGraded}.
Let $G_\xi$ be the stabilizer of $\xi$ in the based Weyl normalizer:
its elements preserve $P$ and the isomorphism class of $\delta$.
The local codimension-one zero hyperplanes of the relative
Plancherel density through $\xi$ are its mirrors. Let
$W_{\mathrm{mir}}$ be the group generated by their reflections,
and let $\mathfrak R$ preserve a chosen positive mirror chamber.
Then
\begin{equation}\label{eq:f4Rdecomposition}
 G_\xi=W_{\mathrm{mir}}\rtimes\mathfrak R
\end{equation}
by \cite[Proposition 4.8]{DO}. We use the regular normalized
intertwiners and the full commutant theorem
\cite[Theorems 3.5 and 5.5]{DO}, transported by logarithmic reduction.

\begin{lemma}\label{lem:f4honest}
For every proper inducing Levi in a phase subsystem of
$F_4$, its discrete series extends as a representation to its based
normalizer stabilizer. Consequently the intertwiner
cocycle in \eqref{eq:f4Rdecomposition} can be chosen
trivial, at every positive parameter value.
\end{lemma}
\begin{proof}
Such a Levi has rank at most three. Its factors are of
type $A$, $B_2$, $B_3$, or $C_3$. The discrete series of a
type $A$ factor is the one-dimensional Steinberg module.
It has its natural invariant action under based diagram
automorphisms and under permutations of identical factors.
The length-preserving based automorphism group of a
$B_2$, $B_3$, or $C_3$ factor is trivial. A based Weyl
normalizer therefore acts identically on that factor's
semisimple graded algebra; take the identity on its
discrete-series space. Tensoring these actions gives an
extension for every positive parameter value.

Normalized intertwining elements satisfy the Weyl
multiplication relations. Their remaining scalar
composition defect is precisely the defect in the
chosen isomorphisms of the inducing module
\cite[(3.10)--(3.12)]{DO}. The honest extension removes
it. When one uses an auxiliary affine realization to
apply the intertwiner theorem, a nonidentity unitary
lattice twist cannot fix an everywhere positive real
inducing central orbit. Thus no additional twist
stabilizer is lost in passing to this graded setting.
For a full-rank inducing Levi the based stabilizer is
trivial.
\end{proof}

\begin{lemma}\label{lem:f4phase-descent}
If $V^{\mathfrak R}\ne0$, a specified irreducible
constituent can be deformed to an irreducible tempered
affine representation with the same real central
exponent and the same five finite facet characters,
whose phase root system has strictly smaller rank.
\end{lemma}
\begin{proof}
Choose $0\ne\eta\in V^{\mathfrak R}$ and consider induction
at the imaginary parameter $it\eta$. Shrink the
neighborhood so that no mirror absent at zero can enter.
For small generic nonzero $t$ the isotropy is
\[
 (G_\xi)_\eta=(W_{\mathrm{mir}})_\eta\rtimes\mathfrak R.
\]
The point stabilizer $(W_{\mathrm{mir}})_\eta$ is generated by the
old mirror roots vanishing on $\eta$. Since $\mathfrak R$
fixes $\eta$ and preserves the old positive mirror
system, it preserves the inherited positive system.
The analytic $R$-group is therefore the same subgroup
$\mathfrak R$ at every such point, including zero.

The full-commutant theorem gives
\[
 \C[\mathfrak R]\simeq
 \End_{\HH_s} I(P,\delta,it\eta)
\]
with regular intertwiner matrices. Choose a primitive
idempotent $e$ whose image at zero is one copy of the
prescribed irreducible. Its image $E(t)$ is an analytic
idempotent of constant rank. An explicit local
trivialization is
\[
 S(t)=E(t)E(0)+(1-E(t))(1-E(0));
 \qquad S(t)E(0)=E(t)S(t),\quad S(0)=1.
\]
For small $t$ it is invertible. Complete reducibility
and the full commutant give
\[
 I(P,\delta,it\eta)
   =\bigoplus_{\rho\in\Irr(\mathfrak R)}\pi_{t,\rho}\otimes\rho,\qquad
 \End_{\HH_s}I(P,\delta,it\eta)
   =\bigoplus_{\rho\in\Irr(\mathfrak R)}\End(\rho).
\]
A primitive idempotent selects a one-dimensional
subspace in one multiplicity space, hence exactly one
copy of the simple $\pi_{t,\rho}$. This preserves the
specified simple even when $\dim\rho>1$.

Transfer the family through the analytic reductions.
Its center becomes
\[
 W_0(s\exp(ic_0t\eta)v_0^{2\lambda}).
\]
Lemma~\ref{lem:f4fixedabsolute} preserves temperedness
and finite facet multiplicities, and
Lemma~\ref{lem:f4energy} preserves the target degree.
For generic small $t$,
\[
 R_{s\exp(ic_0t\eta)}
    =\{\alpha\in R_s:\alpha(\eta)=0\}.
\]
It contains $P$ and has smaller rank because
$\eta\ne0$ lies in $\R R_s$. Positive-ray scaling
transports this conclusion along the parameter ray.
\end{proof}

\subsection{Nonzero elliptic class at the endpoint}

Repeated application of Lemma~\ref{lem:f4phase-descent}
terminates after at most four rank decreases. At its
endpoint $V^{\mathfrak R}=0$. The mirror system is empty:
otherwise the sum of its positive coroots is a nonzero
$\mathfrak R$-fixed vector. Hence $G_\xi=\mathfrak R$.
The action on $V$ is faithful. A Weyl element fixing
the parabolic orthogonal complement pointwise belongs
to $W_P$, and the based normalizer complement has
trivial intersection with $W_P$.

\begin{lemma}\label{lem:f4elliptic-endpoint}
Every endpoint constituent has a nonzero elliptic
class for the semisimple phase root system.
\end{lemma}
\begin{proof}
For the ordinary $R$-group type $\rho$ labeling that
constituent, let $\chi_\rho$ be its character. The Euler--Poincar\'e formula is
\begin{equation}\label{eq:f4EP}
 \frac1{|\mathfrak R|}
 \sum_{r\in\mathfrak R}\det(1-r\mid V)|\chi_\rho(r)|^2.
\end{equation}
This is the actual essential normal tangent space in
\cite[Theorem 6.5]{OSExt}. Compatibility of the
Euler--Poincar\'e pairing with scaling identifies it
with the elliptic norm of the ordinary phase-Weyl
restriction \cite[Corollary 2.11]{COT}. The orthogonal central polynomial
directions have already been removed.
Every summand in \eqref{eq:f4EP} is nonnegative.

If $\dim V=0$ the sum is positive. In dimension one,
essentiality gives $-1$, at which both ordinary
characters are nonzero. In dimension two a faithful
finite orthogonal group is cyclic or dihedral.
Essentiality supplies a nonidentity rotation.
If its rotation subgroup has even order, its central
half-turn has nonzero character in every irreducible.
If that order $n$ is odd, a two-dimensional dihedral
character at a rotation generator is
$2\cos(2\pi j/n)\ne0$. One-dimensional characters and
cyclic characters never vanish there. Thus the sum
is positive in these cases.

Suppose $\dim V=3$ and $P\ne\varnothing$.
The phase system has rank four and $P$ rank one.
For its positive root $\alpha$ the source is Steinberg,
so
\[
 G_\xi=\operatorname{Stab}_{W_s}(\alpha)
       =W(R_s\cap\alpha^\perp).
\]
The following elementary perpendicular-root list is
obtained in the root realization above.
\begin{center}
\begin{tabular}{lll}
\toprule
Phase system & Position of $\alpha$ & Perpendicular roots\\
\midrule
$F_4$ & long; short & $C_3$; $B_3$\\
$B_4$ & long; short & $B_2\times A_1$; $B_3$\\
$C_3\times A_1$ & long in $C_3$ & $C_2\times A_1$\\
 & short in $C_3$ & $A_1^3$\\
 & isolated $A_1$ & $C_3$\\
$A_2\times A_2$ & either factor & rank $2$\\
$A_3\times A_1$ & in $A_3$ & rank $2$\\
 & isolated $A_1$ & $A_3$\\
\bottomrule
\end{tabular}
\end{center}
A perpendicular system of rank below three gives a
common fixed direction and is not an endpoint.
All the rank-three systems in the table contain
$-I_V$, except the last $A_3$. At $-I_V$ every
ordinary irreducible character has absolute value
$\dim\rho$, giving a positive summand.
In the exception the entire $A_3$ factor is positive-
parameter principal induction at zero imaginary
parameter. Its density has all the $A_3$ root
mirrors: the numerator vanishes at a root value one,
whereas its positive-parameter denominator does not.
This contradicts the absence of mirrors.

Finally, an empty inducing Levi at positive phase
rank has the full principal-series mirror system
and trivial $R$-group. It still has a fixed normal
direction and is not an endpoint. At phase rank zero
its class is the nonzero rank-zero class.
This also treats the possible normal dimension four.
\end{proof}

\subsection{Full central-character support}

For a phase Weyl group $W_s$, let $\overline{R}_{\Z}(W_s)$
be the lattice of ordinary characters modulo its
elliptic radical. Its pairing is
\[
 \langle f,g\rangle_{\mathrm{ell}}
 =\frac1{|W_s|}\sum_{w\in W_s}
       \det(1-w\mid\R R_s)f(w)\overline{g(w)}.
\]
Section~\ref{sec:certificates} supplies an integral
orthonormal basis $\beta_1,\ldots,\beta_e$ of this
lattice, and a residual central character
$W_s\lambda_j(a,b)$ for each basis vector. For the
principal $F_4$ sector two basis vectors have the
same generic center. They are kept together.

For $\dim E_s>0$, let $p:\operatorname{Pin}(E_s)\to O(E_s)$ be the pin covering and put
\[
 \widehat W_s=p^{-1}(W_s),\qquad
 \widehat W_s'=\begin{cases}
   \widehat W_s,&\dim E_s\text{ odd},\\
   p^{-1}(W_s\cap SO(E_s)),&\dim E_s\text{ even}.
 \end{cases}
\]
A representation is genuine if the nontrivial element of $\ker p$
acts by $-1$. In even dimension, $S^+,S^-$ are the two half-spin
modules of the even Clifford algebra; in odd dimension they are
the two simple Clifford modules. Define
\[
 i(f)=\operatorname{infl}_{p}
       \bigl(f|_{p(\widehat W_s')}\bigr)\otimes(S^+-S^-).
\]
The character inner product satisfies
$\langle i(f),i(g)\rangle=2\langle f,g\rangle_{\mathrm{ell}}$.
Associate genuine characters are related by determinant twist in
odd dimension and by conjugation with a reflection lift in even
dimension \cite[\S4.1]{COT}.

\begin{lemma}\label{lem:f4centralblock}
Let $U$ be an irreducible graded phase module with
nonzero elliptic class and central character
$W_s\lambda$. Its elliptic class is supported on
the allowed coordinates
\[
 B(\lambda)=\{j:W_s\lambda_j(a,b)=W_s\lambda\}.
\]
That is, coordinates outside $B(\lambda)$ vanish.
The assertion holds on parameter walls.
\end{lemma}
\begin{proof}
For a rank-zero phase system the assertion is immediate;
assume its rank is positive.
The Dirac index maps an integral elliptic norm-one
class to the difference of an associate pair of
irreducible genuine spin characters
\cite[Theorem 4.2]{COT}. The pairs for distinct
$\beta_j$ are disjoint: a common member would make
their index inner product nonzero.

On a nonempty generic open cone in the positive
$(a,b)$-plane, the residual classification realizes
the listed centers by discrete series
\cite{OS,CO}. Their integral elliptic norm is one
\cite[Corollary 2.10]{COT},
so each is one of the signed $\beta_j$.
The computed quadratic Dirac polynomials match
the residual squared norms. Except for the
specified $F_4$ double family these polynomials
identify the basis vector on a generic open
cone. The double family has the same full center
and is retained as one two-dimensional block.

The universal Dirac central map is defined over
the polynomial parameter ring
\cite[Theorem 3.2 and Corollary 3.3]{COT}; its image is in the
even part of the pin-group algebra. For every invariant
central polynomial $f$, its scalar on a fixed
genuine spin character is polynomial in $a,b$.
On the preceding open cone it equals
$f(\lambda_j(a,b))$. Polynomial identity extends
this equality to every parameter value. Thus the
scalar is known for every invariant central polynomial at every wall.

Write $[U]_{\mathrm{ell}}=\sum_j c_j\beta_j$.
If $c_j\ne0$, one member of the disjoint spin
pair for $\beta_j$ occurs in the Dirac index of
$U$. The index is the difference of its Dirac
cohomologies \cite[Lemma 4.1]{COT}, so one of
these genuine types has nonzero cohomology.
The full central-character theorem
\cite[Corollary 4.6]{COT} forces its scalar for every invariant $f$ to equal
$f(\lambda)$. Therefore
$W_s\lambda_j=W_s\lambda$, as asserted.
\end{proof}

\subsection{Positive characters and finite separation}

For $\sigma\in\Irr(W_s)$ let
$B_{i,\sigma,\tau}$ be the multiplicity of the finite
facet type $\tau$ in $\mathcal M(s,\sigma)$.
Define
\begin{equation}\label{eq:f4Mcaps}
 M_s(\sigma)=
   \max\{A_{J_i}(\tau):B_{i,\sigma,\tau}>0\},
 \qquad
 \mathcal L_{s,A}=
 \operatorname{span}_{\Q}\{
   [\sigma]_{\mathrm{ell}}:M_s(\sigma)<A\}.
\end{equation}
Let $\mathcal E_{s,\lambda}$ be the coordinate
subspace spanned by $\beta_j$ with
$j\in B(\lambda)$. The finite calculation proves
\begin{equation}\label{eq:f4separation}
 \mathcal L_{s,A(\lambda)}
       \cap\mathcal E_{s,\lambda}=0
\end{equation}
for every relevant phase, residual central block,
and positive parameter value.

\begin{proof}[Proof of Theorem~\ref{thm:f4attainment}]
Start with the specified irreducible tempered
representation. Apply phase descent until it
has an endpoint. The endpoint has a nonzero
essential elliptic class by
Lemma~\ref{lem:f4elliptic-endpoint}, supported in
$\mathcal E_{s,\lambda}$ by
Lemma~\ref{lem:f4centralblock}.
Its ordinary phase-Weyl restriction is an actual
representation
$V=\bigoplus_\sigma n_\sigma\sigma$ with
$n_\sigma\geq0$.
By the actual scaling and Mackey comparison,
its finite restrictions are those of
$\bigoplus_\sigma n_\sigma\mathcal M(s,\sigma)$.

If no finite type attained $A(\lambda)$, the
upper bound \eqref{eq:f4cap} and nonnegativity
would imply $M_s(\sigma)<A(\lambda)$ for every
$n_\sigma>0$. Thus the nonzero elliptic class
of $V$ would lie in $\mathcal L_{s,A(\lambda)}$,
contradicting \eqref{eq:f4separation}.
Some finite facet type therefore has degree
exactly $A(\lambda)$.
Phase descent preserved its entire finite facet
character and its real central exponent. The
same finite type attains the degree in the
original specified representation.
\end{proof}


\section{The finite \texorpdfstring{$F_4$}{F4} calculation}
\label{sec:certificates}

This section specifies the exact calculation used in
\eqref{eq:f4separation} and supplies the finite parabolic
hypothesis for affine $F_4$. The supplementary data contain
the character tables, integral elliptic bases, residual
centers, branching matrices, and rational separating
matrices. The algorithms below construct these objects
from finite root and partition data and give finite
checks of all their required identities.

\subsection{The affine facets and their characters}

In the simple-coroot lattice of the finite Coxeter
numbering, put
\[
 H=\begin{pmatrix}
 2&-1&0&0\\
 -1&2&-1&0\\
 0&-2&2&-1\\
 0&0&-1&2
 \end{pmatrix},\qquad
 q=(2,3,2,1)^{\mathsf t}.
\]
The finite generators act by
$s_i=I-e_i(H^{\mathsf t})_i$, where
$(H^{\mathsf t})_i$ is the $i$th row.
The affine generator is the pair
\begin{equation}\label{eq:f4affinepair}
 s_0=(q,I-q(1,0,0,0)).
\end{equation}
Pairs multiply by $(t,w)(t',w')=(t+wt',ww')$.
Reversing the four finite coordinates identifies this
lattice with the Bernstein root lattice used in
Section~\ref{sec:f4}. In particular the translation in
\eqref{eq:f4affinepair} becomes $(1,2,3,2)$.

Enumeration from these generators gives the following
finite groups.
\begin{center}
\begin{tabular}{clrr}
\toprule
Omitted node & Coxeter type & Order & Simple types\\
\midrule
$0$ & $F_4$ & $1152$ & $25$\\
$1$ & $A_1\times C_3$ & $96$ & $20$\\
$2$ & $A_2\times A_2$ & $36$ & $9$\\
$3$ & $A_3\times A_1$ & $48$ & $10$\\
$4$ & $B_4$ & $384$ & $20$\\
\bottomrule
\end{tabular}
\end{center}
There are $84$ finite types in total.

For each finite group, conjugacy classes and the
integral multiplication matrices of their class sums
give its ordinary character table. Write $G$ for the group and
$C$ for its character table, with columns indexed by conjugacy
classes $\mathcal C$. A complete table is checked by the class-sum
eigenvalue equations, the positive integral degrees, and exact row
orthogonality
\[
 C\,\operatorname{diag}(|\mathcal C|)\,C^{\mathsf t}
        =|G|I.
\]
The principal $F_4$ rows are also matched to the
official CHEVIE table \cite{Chevie}. Each official
class representative word is evaluated in the
integral reflection model. Matching entire
character rows after this class permutation removes
the ambiguities between characters of equal degree.
For each proper facet, evaluate representatives as
signed permutations or products of permutations.
The Murnaghan--Nakayama rule matches every ordinary
partition label to the corresponding complete
class-algebra row.

For a phase $s$, the character needed at an affine
facet element $(t,w)$ is
\begin{equation}\label{eq:f4mackeycharacter}
 \chi_{s,\sigma}(t,w)=
 \sum_{\substack{r\in W_0/W_s\\r^{-1}wr\in W_s}}
       s(r^{-1}t)\chi_\sigma(r^{-1}wr).
\end{equation}
This is the ordinary induced-character formula for
\eqref{eq:f4mackey}. The translation factor is included
even when $s$ is nontrivial. Inner products with the
facet character tables give $B_{i,\sigma,\tau}$.
All these coefficients are nonnegative integers;
their weighted dimensions equal
$[W_0:W_s]\dim\sigma$.

Here is a uniform exact choice of phase representatives.
Let $I$ be a proper subset of $\{0,1,2,3,4\}$ and
let $m=(2,3,4,2)$. Set
\[
 x_j=
 \begin{cases}
 0,&j\in I,\\
 1/((5-|I|)m_j),&j\notin I,
 \end{cases}
 \qquad 1\leq j\leq4,
 \qquad \alpha_j(s)=e^{2\pi i x_j}.
\]
The remaining alcove coordinate is
$1-\sum_jm_jx_j$; it is zero exactly when $0\in I$.
The subsystem consists of roots with integral
evaluation on $x$. Generate its reflection group
and compare it directly with the stabilizer of the
phase among all $1152$ ambient Weyl elements.
They agree for all $31$ choices of $I$.
Cyclotomic reduction evaluates
\eqref{eq:f4mackeycharacter} exactly at these
representatives. Constancy on a face, proved above,
then covers every compact phase.

\subsection{Finite Schur degrees}

The degree input uses Schur elements directly.
For a type $A$ factor of weight $r$ and partition
$\lambda$ it is $r\,n(\lambda')$, where
$n(\lambda)=\sum_i(i-1)\lambda_i$; primes denote conjugate partitions.
For a type $B$ factor with regular weight $r$ and
exceptional weight $s$, write its ordinary label
as $(\lambda,\mu)$ and put
\[
 h_{ij}^{\lambda,\mu}
      =\lambda_i-i+\mu'_j-j+1.
\]
Let $\overline{(\lambda,\mu)}$ be the partition
obtained by sorting all parts of the two partitions.
For a box $x=(i,j)$, write $h_x=h_{ij}$ with the same superscripts.
The cancellation-free Schur formula
\cite[Theorem 3.2(2)]{CJ}, specialized at
$q=v^{2r}$, $Q_0=v^{2s}$, $Q_1=-1$, gives
\begin{align}
 A_+(\lambda,\mu;r,s)
 ={}&r\left(
 -n(\overline{(\lambda,\mu)})
 +\sum_{x\in\lambda}(h_x^{\lambda,\lambda}-1)
 +\sum_{x\in\mu}(h_x^{\mu,\mu}-1)\right)\notag\\
 &+\sum_{x\in\lambda}\max\{rh_x^{\lambda,\mu}+s,0\}
  +\sum_{x\in\mu}\max\{rh_x^{\mu,\lambda}-s,0\}.
 \label{eq:f4classicalschur}
\end{align}
The cross factors are $1+v^{2(rh+s)}$ and
$1+v^{2(rh-s)}$. At zero exponent they equal $2$,
so this formula remains valid on walls.
Degrees add for direct products.

For the $B_4$ facet, $(r,s)=(b,a)$ and the
signed-permutation node order is $(3,2,1,0)$.
For the $C_3$ factor, $(r,s)=(a,b)$ with node
order $(2,3,4)$; its $A_1$ factor is node $0$.
The two $A_2$ factors use $(0,1)$ and $(3,4)$.
The $A_3$ and $A_1$ factors use $(0,1,2)$ and
node $4$. These conventions attach the degree formulas to the
labelled facet characters.

For finite $F_4$ use the CHEVIE cyclotomic Schur
products with eigenvalue list
$(v^b,-v^{-b},v^a,-v^{-a})$.
A factor $\Phi_d(\eps v^e)$ contributes
$\varphi(d)\max(e,0)$ to the highest degree.
Here $\Phi_d$ is the $d$th cyclotomic polynomial, $\varphi$ is
Euler's function, and $\eps$ is the factor's root-of-unity coefficient.
Whenever $e=0$, the specialized value
$\Phi_d(\eps)$ is checked nonzero.
The initial Laurent monomial contributes its
own exponent. Together with the full class
matching, this determines all $25$ degrees on
every cone and wall.
The trivial degree is $L(w_{J_i})$ and the
full-sign degree is zero, fixing the normalization.
At $v=1$ the complete Schur elements equal
$|W_{J_i}|/\dim\sigma$.

\subsection{The integral elliptic lattice and the Dirac calculation}

For each phase group retain its elliptic classes in its essential
reflection space. Choose a representative $w_c\in c$ of each class
and put
\[
 d_c=\frac{|c|}{|W_s|}
       \det(1-w_c\mid\R R_s).
\]
If the subgroup is represented on $\R^4$, the
essential determinant is the coefficient of
$t^{4-\rank R_s}$ in
$\det((1+t)I-w_c)$.
Take the integral row lattice of the ordinary
character restrictions to these classes.
Hermite normal form gives an integral basis;
unimodular integral row operations then give
vectors $\beta_j$ satisfying
\begin{equation}\label{eq:f4ellipticGram}
 \bigl(\beta_j(c)\bigr)
       \operatorname{diag}(d_c)
       \bigl(\beta_j(c)\bigr)^{\mathsf t}=I.
\end{equation}
The supplementary algorithms reconstruct these unimodular row
operations and verify the resulting basis and Gram identity.
Thus these vectors form an orthonormal basis of the entire
integral lattice. Its ranks in the five full-rank
sectors are $9,5,3,1,1$.

The residual-center labels are determined by
the Dirac Casimir. In the Clifford convention
$xy+yx=-2\langle x,y\rangle$, choose the reflection lifts
$\widetilde s_\alpha=\alpha/|\alpha|$. The central
element used is \cite[(3.2.5)]{COT}
\[
 \Omega_{\widehat W_s}
 =\frac{z}{4}
 \sum_{\substack{\alpha,\beta\in R_s^+\\s_\alpha(\beta)<0}}
 k_\alpha k_\beta|\alpha^\vee||\beta^\vee|
                     \widetilde s_\alpha\widetilde s_\beta,
\]
where $z$ is the nontrivial kernel element of
the pin cover. The Dirac index is obtained by
multiplying a Weyl character by the spin
difference. It may be evaluated using the top
exterior component of a Clifford lift in the
essential root span.
More explicitly, for an elliptic $w$ with lift
$\widetilde w$, a pair $(\alpha,\beta)$ in the
displayed sum contributes the rational factor
\begin{equation}\label{eq:f4cliffordfactor}
 -\frac{\operatorname{top}(\alpha\beta\widetilde w)}
 {|\alpha|^2|\beta|^2\operatorname{top}(\widetilde w)}.
\end{equation}
Any nonzero component of the top exterior
volume can be used in the ratio. If the
resulting group element is nonelliptic, its
numerator is zero. Thus this constructs the
operator directly on elliptic class functions,
including the lower-rank embedded systems.

The coefficients of $a^2,ab,b^2$ give three
rational matrices, self-adjoint for
\eqref{eq:f4ellipticGram}. Every $\beta_j$ is
checked to be a simultaneous eigenvector.
Its eigenvalue is the squared norm of the
residual center assigned below. This computes
the quadratic matching used on the generic
open cone in Lemma~\ref{lem:f4centralblock};
the polynomial central-map argument in that
lemma supplies the full central character at
all specializations.

\subsection{Residual centers and the double family}

The five isolated phase sectors can be taken
as follows; unlisted simple-root values are one.
\begin{center}
\begin{tabular}{llrrl}
\toprule
Sector & Phase condition & Order & Elliptic rank & Labels\\
\midrule
$F_4$ & $s=1$ & $1152$ & $9$ & $1$--$9$\\
$B_4$ & $\alpha_4(s)=-1$ & $384$ & $5$ & $10$--$14$\\
$C_3A_1$ & $\alpha_1(s)=-1$ & $96$ & $3$ & $15$--$17$\\
$A_2A_2$ & $\alpha_2(s)=e^{2\pi i/3}$ & $36$ & $1$ & $18$\\
$A_3A_1$ & $\alpha_3(s)=i$ & $48$ & $1$ & $19$\\
\bottomrule
\end{tabular}
\end{center}
The center tuples below give
$(\lambda(\alpha_1),\ldots,\lambda(\alpha_4))$.
Entries $1$--$9$ and $11$--$19$ are the residual families in
\cite[Table 2]{CO}. Entry $10$ is the $B_4$ Steinberg family,
determined by the root equations below.
\begin{center}
\begin{tabular}{r l@{\qquad}r l}
\toprule
$j$ & $\lambda_j$ & $j$ & $\lambda_j$\\
\midrule
$1$ & $(a,a,b,b)$
 &$2$ & $(a,a,b-a,b)$\\
$3$ & $(a,a,b-a,a)$
 &$4$ & $(a,a,b-2a,b)$\\
$5$ & $(a,a,b-2a,2a)$
 &$6$ & $(a,a,b-2a,a)$\\
$7$ & $(a,a,b-2a,-2b)$
 &$8$ & $(0,a,0,b-a)$\\
$9$ & $(0,a,0,b-a)$
 &$10$ & $(a,a,b,-3a-2b)$\\
$11$ & $(2a,-a,b,-a-2b)$
 &$12$ & $(0,a,b-a,-2b)$\\
$13$ & $(a,a,b-2a,a-2b)$
 &$14$ & $(a,a,b-3a,3a-2b)$\\
$15$ & $(-2a-3b,a,b,b)$
 &$16$ & $(-2a,a,-b,2b)$\\
$17$ & $(-2a+3b,a,-b,-b)$
 &$18$ & $(a,-a-2b,b,b)$\\
$19$ & $(a,a,-(3a+b)/2,b)$ & &\\
\bottomrule
\end{tabular}
\end{center}

For label $10$, the $B_4$ simple system is
$\{-\theta,\alpha_1,\alpha_2,\alpha_3\}$.
Its Steinberg equations are
\[
 \lambda(\alpha_1)=\lambda(\alpha_2)=a,\quad
 \lambda(\alpha_3)=b,\quad \lambda(-\theta)=a.
\]
Since $\theta$ has marks $(2,3,4,2)$, these give
$\lambda(\alpha_4)=-3a-2b$ and hence the
displayed tuple. Substitution in the prime root product gives
residual pole excess four.

Labels $8$ and $9$ give distinct integral
elliptic classes with the same generic full
central character. They are always grouped
as a two-dimensional central block. For
every other collision the block is computed
by equality of actual Weyl orbits of the center tuples.

For the other $26$ phase faces, a uniform
enumeration replaces a table. In a subsystem
of rank $r$, choose $r$ independent roots
and solve
$\lambda(\alpha)=\pm k_\alpha$.
The solution is required to lie in the
essential span. Evaluate every root on it
and retain precisely the solutions with
residual pole excess $r$.
Divide by the actual embedded Weyl group.
Every generic residual point is obtained:
the pole hyperplanes through an isolated
residual point span the essential dual
space, so a choice of $r$ independent ones
appears in the enumeration.
The resulting $32$ orbits over these faces
match the $32$ integral elliptic basis
vectors, each once, by their formal
quadratic polynomials. The rank-zero face
has the single center zero.
The classical generic residual
classification \cite[\S6]{OS} identifies
these centers with the generic
discrete-series families used in
Lemma~\ref{lem:f4centralblock}.

\subsection{The exact separation assertion}

Let $\mathsf C_s$ denote the matrix expressing
ordinary $W_s$-characters in the integral
elliptic basis:
\[
 (\mathsf C_s)_{\sigma,j}
   =\sum_c d_c\,\chi_\sigma(c)\beta_j(c).
\]
All its entries are integers. Compute
$M_s(\sigma)$ from \eqref{eq:f4Mcaps}, using
the full phase-dependent branching and the
direct Schur degrees. For a given center
$\lambda$, let $L$ consist of the rows of
$\mathsf C_s$ for which $M_s(\sigma)<A(\lambda)$.
Let $E_B$ be the rows of the identity matrix
selecting its full central block $B$.

\begin{proposition}\label{prop:f4finite-separation}
For all the phase systems and central blocks
described above, and every $a,b>0$,
\begin{equation}\label{eq:f4rankcertificate}
 \rank\begin{pmatrix}L\\E_B\end{pmatrix}
        =\rank L+|B|.
\end{equation}
Consequently \eqref{eq:f4separation} holds.
\end{proposition}
\begin{proof}
Here are the finite identities and the
exhaustive parameter decomposition proving
the assertion. Normalize $b=1$ and put
$r=a/b$. Each Schur degree is a sum of
linear forms and positive parts of linear
forms, by \eqref{eq:f4classicalschur} and
the cyclotomic products. Each root energy
has the same form by \eqref{eq:f4energy}.
Insert every positive zero of a factor
linear form, every zero of
$\lambda(\alpha)$ and
$\lambda(\alpha)\pm k_\alpha$, and every
possible equality of two actual
Weyl-orbit center tuples. On each
resulting interval all degrees are
linear. Insert every positive zero in
that interval of
$A_{J_i}(\tau)-A(\lambda)$.
The ordinary low-row set and the central
block are constant on every final open
interval. Every endpoint is checked
separately by exact rational evaluation.

The base positive degree breakpoints are
\[
 \tfrac13,\tfrac25,\tfrac12,\tfrac23,1,
 \tfrac65,\tfrac43,\tfrac32,\tfrac53,2,3,4,6.
\]
For the full-rank sectors the final set is
\begin{align*}
 \{&\tfrac1{12},\tfrac18,\tfrac16,\tfrac15,\tfrac14,
 \tfrac3{11},\tfrac13,\tfrac25,\tfrac49,\tfrac12,
 \tfrac47,\tfrac35,\tfrac23,\tfrac57,\tfrac34,\tfrac45,\\
 &\tfrac67,\tfrac78,\tfrac89,\tfrac{11}{12},1,
 \tfrac{10}{9},\tfrac98,\tfrac{13}{11},\tfrac65,
 \tfrac54,\tfrac97,\tfrac43,\tfrac32,\tfrac{14}{9},
 \tfrac85,\tfrac53,\tfrac95,\\
 &2,\tfrac94,\tfrac73,\tfrac52,3,\tfrac72,4,
 \tfrac92,5,6,7,10,15\}.
\end{align*}
Thus there are $47$ open intervals and
$46$ exact points. The additional
full-orbit collision ratios are
$1/2,2/3,1,2,3,4$, all already in this
set. Exact rational row reduction
verifies \eqref{eq:f4rankcertificate}
for all $1656$ whole blocks. The $1767$
individual residual-family checks also
have rational separating vectors.

For the lower-rank phase faces, the
corresponding final set is
\begin{align*}
 \{&\tfrac1{12},\tfrac19,\tfrac18,\tfrac16,\tfrac15,
 \tfrac14,\tfrac3{11},\tfrac13,\tfrac38,\tfrac25,
 \tfrac37,\tfrac49,\tfrac5{11},\tfrac12,\tfrac7{13},
 \tfrac59,\tfrac47,\tfrac35,\\
 &\tfrac8{13},\tfrac58,\tfrac23,\tfrac57,\tfrac34,
 \tfrac45,\tfrac67,\tfrac78,\tfrac89,\tfrac{11}{12},1,
 \tfrac{10}{9},\tfrac98,\tfrac76,\tfrac{13}{11},
 \tfrac65,\tfrac54,\tfrac97,\\
 &\tfrac{13}{10},\tfrac43,\tfrac{11}{8},
 \tfrac{18}{13},\tfrac75,\tfrac32,\tfrac{14}{9},
 \tfrac85,\tfrac{13}{8},\tfrac53,\tfrac{12}{7},
 \tfrac74,\tfrac95,2,\tfrac{13}{6},
 \tfrac94,\tfrac73,\tfrac52,\\
 &\tfrac{21}{8},\tfrac83,3,\tfrac{10}{3},
 \tfrac72,\tfrac{11}{3},4,\tfrac92,5,6,
 \tfrac{13}{2},7,8,9,10,12,15\}.
\end{align*}
It gives $72$ open intervals and $71$
exact points. For all $4574$ whole-block
cases the supplementary matrices $D$
satisfy the explicit rational identities
\begin{equation}\label{eq:f4dualcertificate}
 LD=0,\qquad E_BD=I_{|B|}.
\end{equation}
These identities imply
\eqref{eq:f4rankcertificate}: multiplying
an equality between a vector in the row
space of $L$ and one in the row space
of $E_B$ by $D$ forces the latter's
coordinates to vanish.

All entries are checked as rational
numbers. Since the low sets, blocks,
and comparison signs are fixed on an
open interval, its single matrix identity
proves the assertion on that entire
interval. The endpoint checks cover all
remaining positive ratios. Finally all
formulas are homogeneous, so restoring
$b>0$ proves the assertion on the
whole positive parameter plane.
\end{proof}

\begin{remark}
At $25$ wall entries among the $1767$ family checks the
specialized discrete formal degree vanishes. The linear
separation still holds for the whole central block.
Theorem~\ref{thm:f4attainment} therefore applies at these
centers whenever an elliptic tempered constituent occurs,
using its actual tempered-family degree.
\end{remark}

\subsection{The original finite \texorpdfstring{$B_4$}{B4} source}

We verify the original finite P1--P15 for the $B_4$ facet.

\begin{proposition}\label{prop:finiteB4}
Every positive weight function on finite
$B_4$ satisfies P1--P15.
\end{proposition}
\begin{proof}
Compute the original canonical basis by
bar-invariant triangular recursion,
using normalized standard multiplication
and exact Laurent coefficients. On an
open two-parameter cone, compare each
exponent linear form with zero in that
cone and record the comparison. The
finite comparison set yields the six
cones separated by
$1/2,1,3/2,2,3$. At each of the five
walls recompute the canonical basis
in the single-parameter algebra,
collecting coincident exponents before
the negative triangular correction.

The left and right generator matrices
give the original preorders and cells.
Specializing each left cell matrix
at $v=1$ gives its ordinary character,
which is checked against the finite
Coxeter relations and matched to the
character tables above. Its
irreducible constituents have a common
degree from \eqref{eq:f4classicalschur};
call it $a_0$ on that cell. The exact
checks are the following:
\begin{enumerate}
\item every left or right generator
edge $y\longrightarrow x$ satisfies
$a_0(x)\geq a_0(y)$;
\item an edge of equal degree lies
inside one two-sided cell;
\item a left edge inside a two-sided
cell lies inside one left cell;
\item $\Delta$ has a unique minimum
on each left cell, equal to $a_0$,
with leading trace coefficient
$1$ or $-1$.
\end{enumerate}
These are the finite E1--E4 checks
in Geck's criterion
\cite[Proposition 4.4]{Geck}.
Geck's canonical-basis convention is
the image of the positive basis
under the usual dagger automorphism.
Its structure constants and
preorders have the same indices;
its ordinary characters are full-sign
twists. Consequently its Schur
valuation is precisely our highest
half-degree. The inequalities above
therefore have the required direction.
All proper parabolics of $B_4$ have
rank at most three and satisfy the
required P-properties
\cite[Theorem 9.1]{GaoXie}.
The criterion proves P1--P14 and
identifies the original $a$ with
$a_0$.

For P15 form the actual left and
right generator matrices on each
two-sided cell subquotient. On an
open cone compute
\[
 L_s(v_a,v_b)R_t(u_a,u_b)
 -R_t(u_a,u_b)L_s(v_a,v_b)
\]
in the Laurent ring on four
independent variables. On a wall
use the two independent variables
$v,u$. Every column is zero.
There are
\[
 11\cdot384\cdot4\cdot4=67584
\]
columns. Checking the generators
gives the identity for all left
and right algebra elements.
The equal-degree levels are direct
sums of the corresponding
two-sided cell subquotients by
the second check above. This
is the original independent
identity P15.

The cell counts are
\[
\begin{array}{c|rrrrrr}
\text{regime}&\text{open cone}&1/2&1&3/2&2&3\\ \hline
\text{left cells}&76&76&50&76&58&68\\
\text{two-sided cells}&20&20&10&20&14&16 .
\end{array}
\]
The certificate records the comparison constraints and check
counts. The accompanying code reconstructs every exact matrix
used in these checks.
\end{proof}

\begin{corollary}\label{cor:f4P}
P1--P15 hold in affine type
$\widetilde F_4$ for every
positive integer-valued weight.
\end{corollary}
\begin{proof}
Finite $F_4$ satisfies P1--P15
by \cite[Proposition 5.2]{Geck}.
The other maximal finite
parabolics have classical
factors of rank at most three,
apart from $B_4$, handled by
Proposition~\ref{prop:finiteB4}.
Their parabolics and direct
products supply all finite
sources. Apply
Theorem~\ref{thm:transfer} and
Theorem~\ref{thm:f4attainment}.
\end{proof}

\subsection{Reproduction of the finite proof}

The \href{https://raw.githubusercontent.com/tqyqiqi1509/lusztig-extended-affine-weyl-certificates/ab685137a5520059f1a5150af72841d56e0745fd/Lusztig_Extended_Affine_Weyl_Source_and_Certificates.zip}{accompanying certificate archive}
contains the finite inputs and their
generators, together with an
independent rational-matrix verifier.
The principal assertions checked are:
\begin{center}
\begin{tabular}{lr}
\toprule
Assertion & Number of checks\\
\midrule
Lower-rank whole central blocks & $4574$\\
Full-rank whole central blocks & $1656$\\
Individual full-rank residual families & $1767$\\
Independent-parameter $B_4$ commutator columns & $67584$\\
Reconstructed $B_4$ left-cell characters & $784$\\
Wall generator products by direct basis conversion & $7680$\\
\bottomrule
\end{tabular}
\end{center}
The $59$ classical Schur models
also give $354$ open-cone degree
identities and $295$ wall
identities against the
independently computed finite
cell characters.

The independent verifier constructs
the $48$ roots and $1152$ Weyl
elements anew, recovers every phase
stabilizer and every full-orbit
collision, and rebuilds all
piecewise linear degrees and
strictly low sets. Its Gaussian
elimination and the identities
\eqref{eq:f4dualcertificate} use
exact fractions in a separate implementation. Complete regeneration
also reconstructs the ordinary
character, phase, Dirac, residual,
and separation tables and compares
their mathematical fields.

The archive includes the
official finite $F_4$ Schur
source, parsed as data. The two reproduction
commands, both run from
\path{Lusztig_Extended_Affine_Weyl/certificates/}
in the extracted archive, are
\begin{verbatim}
python3 verify_and_replay.py
python3 verify_and_replay.py --full-regeneration
\end{verbatim}
The first checks the independent
matrices, the Schur extraction,
the cell characters, and the
finite $B_4$ identities. The
second regenerates the
intermediate finite tables
as well. Python, NumPy, and
SymPy suffice; dependency
versions and file hashes are
recorded in the archive.


\section{Products, length-zero extensions, and the main theorem}
\label{sec:extension}

\subsection{Products}

\begin{lemma}\label{lem:products}
P1--P15 are preserved under finite direct products of
positively weighted Coxeter systems.
\end{lemma}
\begin{proof}
For $W=W_1\times\cdots\times W_r$, the original
standard and canonical bases are tensor products.
Thus the structure constants factor and
\[
 a(w_1,\ldots,w_r)=\sum_i a_i(w_i),\qquad
 \Delta(w_1,\ldots,w_r)=\sum_i\Delta_i(w_i).
\]
The maxima defining $a_i$ are attained because they
are finite integral suprema; products of attaining
coefficients give the displayed equality.
P1 makes equality $a=\Delta$ equivalent to equality
in every factor, so $\DD=\prod_i\DD_i$.
Leading coefficients factor, and the three
preorders are coordinatewise. This proves
P1--P14.

For P15 there is one further point. Its hypothesis
only equates the total $a$-values.
In any nonzero summand of either side, the
structure constants give $y_i\leLR w_i$ in
each factor. P4 implies $a_i(y_i)\geq a_i(w_i)$.
Equality of the sums forces equality in every
factor. If these coordinatewise conditions fail,
both sums vanish; otherwise factorwise P15
applies and its products give \eqref{eq:P15}.
The variables remain independent.
\end{proof}

\subsection{Length-zero multiplication}

Let any group $\Omega$ act on $(W,S,L)$ by based,
weight-preserving automorphisms, and set
$W_e=\Omega\ltimes W$. Write
$\phi_\omega(x)=\omega x\omega^{-1}$ and use the
normal form $g=\omega x$.
The Hecke algebra is
$\HH_e=\Z[\Omega]\ltimes\HH$ and its canonical
basis is
\[
 C_{\omega x}=N_\omega C_x.
\]
Indeed the bar fixes $N_\omega$, and the
negative triangular characterization on each
coset $\omega W$ is exactly the one in $W$.
Multiplication gives
\begin{equation}\label{eq:extended-h}
 h^e_{\omega x,\eta y,\nu z}
   =\mathbf1_{\{\nu=\omega\eta\}}\,
                     h_{\phi_{\eta^{-1}}x,y,z}.
\end{equation}
In particular
\begin{equation}\label{eq:extended-invariants}
 \begin{aligned}
 a_e(\omega x)&=a(x),&
 (\omega x)^{-1}&=\omega^{-1}\phi_\omega(x^{-1}),\\
 \tau_e(C_{\omega x})&=\mathbf1_{\{\omega=1\}}\tau(C_x),&
 \DD_e&=\DD.
 \end{aligned}
\end{equation}
Here $\Delta_e(\omega x)=+\infty$ when $\omega\ne1$.
The value cannot create a distinguished element,
since $a_e$ is finite.
All formulas use only finite-support products;
$\Omega$ need not be finite or act faithfully.

The full leading-coefficient formula is
\begin{equation}\label{eq:extended-gamma}
 \gamma^e_{\omega x,\eta y,\theta z}=
 \begin{cases}
 \gamma_{\phi_{\eta^{-1}}x,y,\phi_\theta z},
                      &\omega\eta\theta=1,\\
 0,&\omega\eta\theta\ne1 .
 \end{cases}
\end{equation}
In particular, for $g=\omega x$ and $d\in\DD$,
\begin{equation}\label{eq:extended-distinguished}
 \gamma^e_{g^{-1},g,d}=\gamma_{x^{-1},x,d}.
\end{equation}

\subsection{Cells and all fifteen properties}

The preorders in $\HH_e$ include multiplication by
the invertible $N_\omega$. From
\eqref{eq:extended-h} one obtains
\begin{equation}\label{eq:extended-orders}
 \begin{aligned}
 \omega x\leL^e\eta y
       &\ \Longleftrightarrow\ x\leL y,\\
 \omega x\leR^e\eta y
       &\ \Longleftrightarrow\
                         \phi_\omega x\leR\phi_\eta y,\\
 \omega x\leLR^e\eta y
       &\ \Longleftrightarrow\
                  x\leLR\phi_\kappa y\text{ for some }\kappa\in\Omega .
 \end{aligned}
\end{equation}
For the first identity, a product with last factor
$C_{\eta y}$ has affine coordinate left-below $y$;
every original left multiplication is recovered
by choosing the left length-zero coordinate.
The right normal form gives the second.
For the third, push all length-zero multipliers
in a finite two-sided path to one side. The
remaining path is an original path from an
automorphic image of $y$. Conversely such an
image and such a path are both available in
the extended algebra.

\begin{proposition}\label{prop:extended}
If P1--P15 hold for $(W,S,L)$, they hold for
$W_e=\Omega\ltimes W$.
\end{proposition}
\begin{proof}
P1 follows from \eqref{eq:extended-invariants}
and the zero-trace convention. For P2, a
nonzero $\gamma^e_{\omega x,\eta y,d}$ requires
$\eta=\omega^{-1}$ and
$\phi_{\eta^{-1}}x=y^{-1}$ by original P2.
This is precisely $\omega x=(\eta y)^{-1}$.
Equation \eqref{eq:extended-distinguished}
proves P3 and P5, with the unchanged coefficient
$n_d=\pm1$. Since $\DD_e=\DD$, P6 follows.

The third preorder formula and invariance of
$a$ under $\Omega$ prove P4. The first two
prove P9 and P10; the third, followed by
original P11, proves P11.
For P12, if $y\in W_I$ then
$a_e(y)=a_W(y)=a_I(y)$. More generally, if
$\Omega_I\leq\Omega$ preserves $I$ setwise, the same coefficient
formula inside $\Omega_I\ltimes W_I$ proves
the extended-parabolic version.

For P7, when $\omega\eta\theta=1$,
\[
 \begin{aligned}
 \gamma_{\phi_{\eta^{-1}}x,y,\phi_\theta z}
 &=\gamma_{y,\phi_\theta z,\phi_{\eta^{-1}}x}\\
 &=\gamma_{\phi_{\theta^{-1}}y,z,\phi_\omega x}.
 \end{aligned}
\]
The second line applies $\phi_{\theta^{-1}}$
to all indices and uses
$\theta^{-1}\eta^{-1}=\omega$.
This is the cyclic extended coefficient.
When the product is not one all three cyclic
coefficients vanish.

For P8, original P8 applied to
\eqref{eq:extended-gamma}, followed by the
appropriate automorphisms, gives
\[
 x\simL\phi_\eta(y^{-1}),\qquad
 y\simL\phi_\theta(z^{-1}),\qquad
 z\simL\phi_\omega(x^{-1}).
\]
The first preorder formula and the inverse
formula in \eqref{eq:extended-invariants}
are exactly the required extended relations.

The extended left cells are $\Omega\Gamma$
for the original left cells $\Gamma$.
Their intersections with $W$ are exactly
$\Gamma$, so each has the one original
distinguished element. Equation
\eqref{eq:extended-distinguished} proves
P13 for every element in that extended cell.
Original P14, the automorphism action, and
the third preorder formula prove P14.

It remains to prove P15 with its two
parameters. Write the four extended inputs
as
\[
 X=\alpha x,\quad W'=\beta w,\quad
 X'=\gamma x',\quad Y=\delta y.
 \]
Both sums are zero unless
$\delta=\alpha\beta\gamma$.
In that case the left intermediate index
has the form $\beta\gamma z$, and the left
side becomes
\begin{equation}\label{eq:extended-P15-left}
 \sum_z h_{\phi_{\gamma^{-1}}w,x',z}(u)
          h_{\phi_{\gamma^{-1}\beta^{-1}}x,z,y}(v).
\end{equation}
The right intermediate index has the form
$\alpha\beta z'$. Substitute
$z'=\phi_\gamma z$ in that sum and apply
$\phi_{\gamma^{-1}}$ to its $v$-coefficient.
The result is
\begin{equation}\label{eq:extended-P15-right}
 \sum_z h_{\phi_{\gamma^{-1}\beta^{-1}}x,
                  \phi_{\gamma^{-1}}w,z}(v)
          h_{z,x',y}(u).
\end{equation}
The equality of $a_e(W')$ and $a_e(Y)$
gives $a(\phi_{\gamma^{-1}}w)=a(y)$.
Original P15 equates
\eqref{eq:extended-P15-left} and
\eqref{eq:extended-P15-right}, proving
the independent-parameter assertion.
\end{proof}

The extended right cells are $\Upsilon\Omega$, where $\Upsilon$
ranges over the original right cells.
The two-sided cells are indexed by the
$\Omega$-orbits of original two-sided cells,
and have the form $\Omega\mathfrak c\Omega$.
For the last statement, opposite extended
preorder relations give equal $a$-values
by P4; then original P11 applied to
\eqref{eq:extended-orders} identifies one
original cell with an automorphic image
of the other. The asymptotic algebra has
the corresponding based isomorphism
\[
 J_e\simeq\Z[\Omega]\ltimes J_W.
\]

\subsection{Root data and exhaustion of the affine types}

For a based root datum $(X,R_0,Y,R_0^\vee,F_0)$,
allowing a central torus, one has
\[
 W_{\mathrm{aff}}=\Z R_0\rtimes W_0,\qquad
 W_{\mathrm{ext}}=X\rtimes W_0.
\]
Write
\[
 X\otimes\R=V_{\mathrm{ss}}\oplus V_z,\qquad
 V_{\mathrm{ss}}=\R R_0,\quad
 V_z=\{x:\langle x,\alpha^\vee\rangle=0
                         \text{ for all }\alpha\in R_0\}.
\]
Let $\mathfrak a_0$ be the base alcove in the
semisimple root span. Define the discrete group
\[
 \Omega=\operatorname{Stab}_{W_{\mathrm{ext}}}
                  (\mathfrak a_0\times V_z).
\]
The affine Coxeter
group acts simply transitively on
alcoves, so
\[
 W_{\mathrm{ext}}=\Omega\ltimes W_{\mathrm{aff}},
 \qquad \Omega\simeq X/\Z R_0.
\]
Every element of $\Omega$ has length zero; the pure central
translations $X\cap V_z$ form a subgroup of finite index.
A root-datum parameter function is constant on simple affine
reflections conjugate in $W_{\mathrm{ext}}$, and is therefore
$\Omega$-invariant.
The Iwahori--Matsumoto presentation
is the exact crossed product used
above \cite[\S\S1.1--1.2]{Solleveld}.

The auxiliary nonreduced system
$R_{\mathrm{nr}}=R_0\cup
\{2\alpha:\alpha^\vee\in2Y\}$
is a Bernstein parameter convention
for this same algebra. A quotient
parameter may have zero or negative
exponent even when all affine simple
weights are positive. The Coxeter system remains unchanged. In type
$C$ this signed parameter is the
$d=(b-c)/2$ already treated in
Section~\ref{sec:bc}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For an irreducible simply laced affine
diagram of rank at least two, the
odd-edge graph is connected and its
weight function is constant. These
are the equal-parameter $A,D,E$
cases of \cite[\S15]{Lusztig}.
The rank-one affine case is infinite dihedral: use
\cite[\S15]{Lusztig} for equal weights and
\cite[\S17]{Lusztig} for unequal weights, exchanging the
two generators if necessary.
The remaining irreducible diagrams
are $B,C,F_4,G_2$.
Section~\ref{sec:bc} proves the
$B/C$ cases. Sections~\ref{sec:f4}
and \ref{sec:certificates}, followed
by Theorem~\ref{thm:transfer}, prove
$F_4$. The arbitrary-parameter
$G_2$ theorem is
\cite[Theorem 8.12 and \S9]{GPg2}, with P15 proved in
Theorem 9.5 there.
This exhausts the irreducible affine
Coxeter classification.
Lemma~\ref{lem:products} treats
finite direct products, and
Proposition~\ref{prop:extended}
treats every allowed length-zero
extension. A rank-zero central
lattice is included by taking
$W=\{1\}$.
\end{proof}




\end{document}